\documentclass[11pt,a4paper,oneside,reqno]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\DeclareFontFamily{U}{rsfs}{}
\DeclareFontShape{U}{rsfs}{m}{n}{<-6> rsfs5 <6-8> rsfs7 <8-> rsfs10}{}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage[margin=28mm,top=29mm,bottom=30mm,headheight=15pt]{geometry}
\usepackage{xcolor,array,booktabs,enumitem,titlesec,fancyhdr}
\usepackage[unicode,bookmarksnumbered,linktoc=all]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{173846}
\definecolor{ocean}{HTML}{06645F}
\hypersetup{colorlinks=true,linkcolor=ocean,citecolor=ocean,urlcolor=ocean,
pdfauthor={Dongzhe Zheng},
pdftitle={On the Kimura--O'Sullivan, Hodge and Voisin conjectures for Dwork hypersurfaces}}
\renewcommand{\sectionmark}[1]{\markright{\S\thesection}}
\setlist{leftmargin=1.65em,topsep=3pt,itemsep=2pt}

\titleformat{\section}{\color{ink}\large\bfseries}{\thesection.}{.5em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{13pt plus 4pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 3pt minus 2pt}{3pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\newtheorem{thm}[prop]{Theorem}
\theoremstyle{definition}
\newtheorem{rem}[prop]{Remark}
\newtheorem{defn}[prop]{Definition}
\newtheorem{ex}[prop]{Example}
\newcommand\Q{\mathbb Q}
\newcommand\C{\mathbb C}
\newcommand\Z{\mathbb Z}
\newcommand\A{\mathbb A}
\newcommand\PP{\mathbb P}

\newcommand\LL{\mathbb L}
\newcommand\OO{\mathcal O}

\newcommand\half{\tfrac12}
\newcommand\GL{\mathrm{GL}}
\newcommand\SL{\mathrm{SL}}
\newcommand\SO{\mathrm{SO}}
\newcommand\Sp{\mathrm{Sp}}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\CH}{CH}

\newcommand{\Gm}{\mathbf G_m}

\newcommand{\lev}{\operatorname{lev}}

\newcommand{\Mc}{M^{c}}
\newcommand{\cat}{\mathcal D}
\newcommand{\Km}{\mathcal K}
\newcommand{\one}{\mathbf 1}

\newcommand{\sgn}{\operatorname{sgn}}
\title{On the Kimura--O'Sullivan, Hodge and Voisin conjectures\\ for Dwork hypersurfaces}
\author{Dongzhe Zheng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove the Kimura--O'Sullivan conjecture for every smooth Dwork hypersurface in every dimension. This answers the finite-dimensionality question of Bini, Laterveer and Pacienza for the Dwork pencil of quintic threefolds. In dimensions at least three, the very general member has a finite-dimensional Chow motive outside the category of abelian type.

At very general parameters, we prove the rational Hodge conjecture for all finite products of Dwork hypersurfaces and their toroidal mirrors. If every original hypersurface factor has degree three through six, we prove both the ordinary and generalized Hodge conjectures without the general Hodge theorem for CM abelian varieties. The toroidal mirror factors may have any degree.

We prove Voisin's conjecture on products of degree-zero zero-cycles with integral coefficients for every smooth Dwork hypersurface and any smooth projective model of its mirror quotient.

The proof specializes chains of elementary modifications on a projective line. For the invariant motive, shorter chains give supports at the predicted coniveau, a chain of length equal to the rank gives a determinant cycle, and one further modification gives a vanishing in Chow motives. This construction gives divisorial support for the rank-five primitive exterior square on the square of every smooth Dwork quintic. It also gives a codimension-ten cycle representing the determinant of the invariant primitive cohomology on the fifth power of every smooth Dwork sextic fourfold.
\end{abstract}

\section{Introduction}

Kimura and O'Sullivan conjectured that the Chow motive of every smooth projective variety is finite-dimensional \cite{Kimura,AndreFinite}. Such a motive is the direct sum of an even part with a vanishing exterior power and an odd part with a vanishing symmetric power. These are relations modulo rational equivalence. They imply nilpotence of numerically trivial endomorphisms.

A Chow motive is of \emph{abelian type} if it belongs to the rigid tensor subcategory generated by the motives of curves and closed under direct summands. Kimura's theorem gives finite-dimensionality in this subcategory. The surveys of Bini, Laterveer and Pacienza \cite[Remark~2.5]{BLP} and of Bolognesi and Laterveer \cite[Remark~2.3]{BolognesiLaterveer} record that the known examples at the time were of abelian type.

For the Dwork pencil of quintics, the Fermat fibre is of abelian type by Shioda and Katsura \cite{SK}. The same holds for smooth Delsarte quintics via Fermat covers \cite[Corollary~3.2]{BiniDelsarte}. Bini, Laterveer and Pacienza asked whether finite-dimensionality could be proved for the Dwork pencil away from the Fermat fibre \cite[Question~6.2]{BLP}. We prove it at every smooth parameter and in all dimensions.

Let
\[
 X_{n,\psi}=\left\{x_1^n+\cdots+x_n^n=n\psi x_1\cdots x_n\right\}
                \subset\PP^{n-1},\qquad n\geq3.
\]
The smooth locus in the affine parameter line is given by \(\psi^n\ne1\).

\begin{mainthm}[Finite-dimensionality]\label{headline:a}
Every smooth \(X_{n,\psi}\) has a finite-dimensional Chow motive. In dimensions at least three, the rational Betti cohomology of a very general member lies outside the tensor category of Hodge structures generated by curves. Its Chow motive therefore lies outside the subcategory of abelian type.
\end{mainthm}

\paragraph{The mirror periods and the obstruction to abelian type.}
Dwork used deformations of Fermat hypersurfaces to study zeta functions over finite fields \cite{DworkDeformation,Katz}. The group
\[
 G_n=\ker\bigl(\mu_n^n\xrightarrow{\prod}\mu_n\bigr)/\mu_n^{\mathrm{diag}}
\]
acts diagonally on \(X_{n,\psi}\). In degree five its quotient gives the Greene--Plesser mirror \cite{GreenePlesser}. In 1991 Candelas, de la Ossa, Green and Parkes used the mirror periods to recover the classical count of \(2875\) lines and predict the genus-zero series of a general quintic \cite[\S\S2--5]{COGP}. Givental and Lian--Liu--Yau subsequently established the mirror formula in Gromov--Witten theory \cite{GiventalMirror,MirrorPrinciple}.

The periods come from the rank-four invariant part \(V_{5,\psi}\) of the original quintic's middle cohomology. That same part detects the obstruction to abelian type. At a very general parameter its symplectic Lie algebra has a Hodge component of type \((3,-3)\). The Mumford--Tate Lie algebras of Hodge structures generated by curves have first indices in \(\{-1,0,1\}\) \cite[\S7.3]{DeligneK3} (Corollary~\ref{c:kc:nonab}). Finite-dimensionality in Theorem~\ref{headline:a} concerns the entire Chow motive, including this rank-four part and the two hundred non-invariant middle dimensions. In the latter part, Candelas, de la Ossa and Rodriguez-Villegas observed two genus-four curve factors in the zeta function, and Goutet proved the factorization \cite{CORV,GoutetQuintic}. Katz identified the invariant variation and its monodromy in hypergeometric terms \cite[Theorems~8.4 and 8.6]{Katz}. Bini, van Geemen and Kelly gave algebraic correspondences comparing the common rank-four variation across six quintic pencils \cite[Theorem~2.6]{BiniGeemenKelly}. Section~\ref{q:section} recalls the period equation and relates the Picard--Lefschetz transvection of the mirror to the \(125\) nodes of the original singular fibre.

\paragraph{Specializing elementary modifications.}
Start with a rank-\(s\) bundle on a projective line. At each of \(k\) distinct points make an elementary modification, enlarging the bundle by a quotient of length one. Permuting the steps leaves their composite unchanged and gives correspondences between the chains. As the points coalesce at \(x\), the alternating sum cancels in top dimension where \(z-x\) acts nontrivially on the quotient. The surviving correspondence factors through the locus of quotients killed by \(z-x\), parametrized by \(\operatorname{Gr}(k,s)\), with the finite character cover of Theorem~\ref{c:kt:short}. For the invariant motive of a Dwork hypersurface, \(s=n-1\), this gives the following three cases.

\begin{center}
\begin{tabular}{@{}l l >{\raggedright\arraybackslash}p{.47\linewidth}@{}}
\toprule
Length & Locus after alternation & Consequence \\
\midrule
\(1\leq k<s\) & \(\dim\operatorname{Gr}(k,s)=k(s-k)\) & A source of dimension equal to the Hodge level of the exterior power \\[2pt]
\(k=s\) & A point & A cycle generating the determinant line \\[2pt]
\(k=s+1\) & Empty & Vanishing of the signed power in Chow motives \\
\bottomrule
\end{tabular}
\end{center}

For the quintic the first positive coniveau occurs at \(\operatorname{Gr}(2,4)\). Its dimension is four, and the Tate twist by \((-1)\) gives coniveau one on the six-dimensional square. At length five the locus of quotients killed by \(z-x\) is empty. The cohomology of the rank-four motive is in odd degree, so the vanished Chow power is its fifth \emph{symmetric} power. For the rank-two motive \(h^1(E)\) of a Legendre elliptic curve, the empty length-three locus recovers Kimura's relation \(\operatorname{Sym}^3 h^1(E)=0\) \cite[Theorem~4.2]{Kimura}. See Example~\ref{c:kx:legendre}.

The passage from the hypergeometric invariant motive to the entire hypersurface uses localization on the coordinate boundary. On the torus the defining monomials have a single affine relation. This is also the condition behind Proposition~\ref{c:kp:sparse}, which gives finite-dimensionality for smooth hypersurfaces with at most one such relation. Kadir and Yui discuss the limits of the Fermat product construction under this deformation \cite[Remark~4.3]{KadirYui}. Monomial deformations of Delsarte hypersurfaces have also been studied through their periods and zeta functions \cite{KloostermanDelsarte,DoranAlternate}. For a smooth Delsarte quintic itself, one can resolve the rational map from the Fermat threefold by blowing up smooth curves and points. The blow-up formula keeps the resolved source of abelian type, and its generically finite morphism splits off the quintic motive by pullback and normalized pushforward.

The support condition is restrictive in full quintic moduli. A quintic in five variables has \(126\) possible monomials in fixed coordinates, while a support with at most one affine relation has at most six. The projective changes of coordinates of all such supports occupy a locus of dimension at most \(24+5\) in the \(125\)-dimensional space of quintic equations.

In dimensions one and two Theorem~\ref{headline:a} recovers the curve case and the case of K3 surfaces of Picard number at least nineteen. For the Dwork quartic the rank-three invariant primitive part contains \(H^{2,0}\), and the eighteen non-invariant directions and the polarization are of type \((1,1)\) \cite[Theorem~2]{PedriniK3}. Abelian-type results also include varieties accessed by correspondences, such as the Fano surface of a cubic threefold, whose motive D\'iaz splits off from that of its Albanese variety \cite{DiazFano}, and the families of cubic fourfolds in \cite{ABLP}.

\paragraph{Zero-cycles.}
A \emph{mirror model} is a smooth projective model of \(X_{n,\psi}/G_n\). For cohomology we use the particular toroidal models \(Y_{n,\psi}\) of Proposition~\ref{r:prop:dworkmirror}. The next theorem concerns zero-cycles on both the original hypersurface and its mirror models.

\begin{mainthm}[Integral zero-cycles]\label{headline:b}
Let \(X\) be a smooth \(X_{n,\psi}\) or a smooth projective model of its mirror quotient. Put \(d=n-2\). For all integral zero-cycles \(a,b\) of degree zero,
\[
                 a\times b=(-1)^d b\times a
                    \qquad\text{in }\CH_0(X\times X).
\]
\end{mainthm}

Voisin's relation on the square of a Calabi--Yau variety predicts that two degree-zero zero-cycles commute in even dimension and anticommute in odd dimension \cite{Voisin,VoisinGenHodge,BLP}. For the Fermat quintic and its mirror, Bini, Laterveer and Pacienza obtained a four-factor alternating relation \cite[Theorem~4.12 and Proposition~5.5]{BLP}. Pineda Montoya proves the integral two-factor relation at the Fermat point and the generalized Hodge conjecture for mixed powers of that quintic and its mirror \cite[Theorem~A]{PinedaZero}.

Theorem~\ref{headline:b} gives the two-factor relation at every smooth point of the Dwork pencil in each dimension. The rational relation follows from the action of the invariant projector on degree-zero cycles \cite[Lemma~2.2]{Chatz} and a Chow representative of its alternating square supported over a proper subset. Roitman's theorem gives the integral relation because the difference has zero Albanese image. This applies to the original hypersurface and to any smooth projective model of its mirror quotient.

\paragraph{Hodge classes and their supports.}
Arapura's symplectic invariant criterion gives the ordinary Hodge conjecture on all powers of a very general quintic in the full moduli space \cite[Theorem~3.15 and Corollary~3.20]{Arapura}. On the Dwork pencil the diagonal group gives extra Hodge endomorphisms. The ordinary conjecture asks for algebraic representatives of the resulting Hodge classes. The generalized conjecture also asks for supports in the codimensions predicted by the Hodge types.

\begin{mainthm}[Hodge classes on products]\label{headline:c}
For a common very general \(\psi\), every finite product of original Dwork hypersurfaces and their toroidal mirror models \(Y_{n,\psi}\), in arbitrary degrees and with repetitions, satisfies the rational Hodge conjecture. If the original hypersurface factors all have degrees between three and six, the product satisfies both the ordinary and the generalized Hodge conjecture independently of the general Hodge theorem for CM abelian varieties. The mirror factors in this assertion can have any degree.

Both statements hold also at a very general point of a finite product of parameter curves, allowing repetitions at each chosen parameter.
\end{mainthm}

Each row below allows arbitrary powers and finite mixed products. The factors in the last two rows may occur in a single product.
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.47\linewidth}>{\raggedright\arraybackslash}p{.44\linewidth}@{}}
\toprule
Factors & Conjectures at very general parameters \\
\midrule
Original Dwork hypersurfaces of any degree & Rational Hodge conjecture \\[2pt]
Original Dwork hypersurfaces of degrees \(3\) through \(6\) & Ordinary and generalized Hodge conjectures, independent of the general CM theorem \\[2pt]
Toroidal Dwork mirror models of any degree & Ordinary and generalized Hodge conjectures, independent of the general CM theorem \\
\bottomrule
\end{tabular}
\end{center}

\begin{ex}[The quintic and the sextic]\label{ex:quintic-sextic}
The non-invariant middle cohomology of the quintic admits a comparison with curves by relative line correspondences, due to Pineda Montoya \cite[Proposition~1.2]{PinedaZero}. Let \(V_{5,\psi}\) be the four-dimensional invariant part on which the mirror periods vary. The primitive exterior square is the rank-five kernel of the contraction \(\bigwedge^2V_{5,\psi}\to\Q(-3)\) induced by the intersection pairing. Its types range from \((5,1)\) to \((1,5)\), so the predicted support in \(X_{5,\psi}^2\) is a divisor. Pineda Montoya isolates this support as a geometric condition in the generalized Hodge conjecture for repeated parameters \cite[Theorem~5.4]{PinedaZero}. At a smooth nonzero parameter two elementary modifications give a correspondence from a smooth projective compactification of a finite cover of an open subset of \(\operatorname{Gr}(2,4)\). Its degree-four cohomology, twisted by \((-1)\), maps onto the rank-five space. Specialization gives the support at the Fermat point as well (Proposition~\ref{c:kp:flagsupport}).

For the Dwork sextic fourfold, the connected monodromy of the rank-five invariant primitive part is special orthogonal. Its volume tensor changes sign under an orthogonal reflection, while all pairing tensors are fixed by the full orthogonal group. The complete-flag correspondence gives the volume class in codimension ten on the fifth power of every smooth member. This determinant belongs to the middle cohomology of a fourfold with a nonzero invariant \(H^{4,0}\).
\end{ex}

For arbitrary degrees the varying factors of the ordinary Hodge theorem are treated in a common hypergeometric setting (Theorem~\ref{r:thm:hgmain}). The proof for the full cohomology of original hypersurfaces uses the general Hodge theorem for CM abelian varieties on the constant Fermat factors \cite{OpenAICM,vHS}. In the degree-three through degree-six calculation the constant factors that remain after the algebraic comparisons come from Tate motives and the characters of a single elliptic curve.

\paragraph{Rational equivalence on powers of the quintic.}
For every smooth quintic, Laterveer proved that the subalgebra generated
by the hyperplane classes and the pairwise diagonals injects into
cohomology on powers \(X^m\) with \(m\leq205\). He showed that injectivity
on all powers is equivalent to finite-dimensionality of \(h(X)\)
\cite[Corollary~2.21]{Laterveer}. The exponent \(205\) comes from the
\(204\)-dimensional middle cohomology. For every smooth Dwork quintic,
the corresponding symmetric power of the middle Chow motive vanishes.

\begin{mainthm}[Consequences for the quintic]\label{headline:d}
For a very general Dwork quintic \(X\), the Grothendieck standard conjectures hold on every power \(X^m\) for rational Betti cohomology. The Betti Tannaka group of the numerical motives generated by \(h(X)\) and the Tate motive is the Mumford--Tate group of the corresponding Hodge structures. Every finite rational Hodge direct-sum decomposition of the cohomology of a power lifts to a decomposition by mutually orthogonal Chow projectors.

For every smooth Dwork quintic \(X\) and every \(m\), the cycle class map is injective on the subalgebra of \(\CH^*(X^m)_{\Q}\) generated by the pullbacks of the hyperplane class and of the diagonal of \(X\).
\end{mainthm}

The first two assertions follow from ordinary Hodge on the powers. Thus Arapura's result also gives those assertions for very general quintics in the full moduli space. For the Chow projectors and the all-powers injectivity on the Dwork pencil we use finite-dimensionality, through nilpotence and through Laterveer's criterion, respectively. The Tannaka group in the statement belongs to the category with Betti realization over \(\C\).

Together Theorems~\ref{headline:a} and \ref{headline:c} also determine
isomorphism classes of summands of powers of a very general Dwork quintic.
Two such rational Chow motives are isomorphic if and only if their
graded rational Betti Hodge structures are isomorphic. In fact each
Hodge isomorphism lifts to a Chow isomorphism
(Corollary~\ref{c:cor:chow-isom}).

\paragraph{The construction.}
An \emph{elementary modification} at \(x\in\PP^1_z\) is an inclusion
of bundles whose quotient has length one and is supported at \(x\).
We use bundles of rank \(s\), with full flags at \(0\) and \(\infty\)
and a nonzero covector at \(1\). The flags and the covector are
transported through a modification away from these three points.
In the tame hypergeometric bundle coordinates of Kamgarpour and Yi
\cite{KY}, the fibre at \(x\) has an open part described by
\begin{equation}\label{c:ke:product}
 u_i\in\Gm\setminus\{1\},\qquad
 \prod_{i=1}^{s}u_i=x,\qquad
 \prod_{i=1}^{s}[u_i]^{\rho_i}[1-u_i]^{\sigma_i-\rho_i}.
\end{equation}
Here \(\mathcal B=\PP^1\setminus\{0,1,\infty\}\) is the parameter space for
\(x\). The two lists \(\rho=(\rho_i)\) and \(\sigma=(\sigma_i)\) consist
of rational exponents and have no common entry in \(\Q/\Z\).
The last expression specifies the character on the finite cover
obtained by taking roots of the indicated functions. The notation
\([v]^a\) is fixed below. The corresponding character summand of
the smooth projective model has Betti rank \(s\) and lies in degree
\(s-1\).

Kamgarpour and Yi construct the Hecke eigensheaves for
hypergeometric local systems and give the tame modification coordinates
used here \cite{KY}. The passage from distinct points to a common point
is the geometry of Drinfeld's fusion construction in the affine
Grassmannian \cite[\S5]{MirkovicVilonen}.
After dualizing the lattices to use dominant coweights, the locus
of final quotients killed by \(z-x\), for \(k\leq s\), is the minuscule
Schubert variety for the \(k\)-th exterior power of the standard
representation of \(\GL_s\). The chains above it form the full flag
bundle of the tautological \(k\)-plane. Richarz and Scholbach establish
motivic Satake for equivariant stratified Tate motives
\cite[Theorem~6.8]{RicharzScholbach}. In our construction, finite character
covers of the modification spaces give hypergeometric Chow summands.
The cancellation of exchange graphs and the resulting factorization
are proved by relative cycles and specialization modulo rational equivalence.

\paragraph{Organization.}
Part~I constructs the Chow correspondences from modifications. Part~II passes from the torus to the projective hypersurface and proves the finite-dimensionality and zero-cycle statements. Part~III treats Hodge classes, starting with the five moving systems of the quintic. It then treats arbitrary degrees for the ordinary conjecture and constructs the supports needed for the generalized conjecture. Part~IV deduces the consequences for the quintic. The appendix establishes the algebraic comparisons of convolution fibres used in Part~III.

\subsection{Conventions}\label{sec:conventions}

We work over \(\C\). Betti cohomology, Chow groups and motives have rational coefficients unless a different coefficient ring is given. We write \(h(X)\) for the contravariant Chow motive of a smooth projective variety. The Lefschetz motive \(\LL\) realizes to \(\Q(-1)\), of weight two. In Part~II the motive with compact support \(M^c\) is covariant for proper maps. For a smooth projective variety its realization is related to that of \(h(X)\) by Poincaré duality. For the Dwork pencil, \(n\) is the hypersurface degree and \(d=n-2\) its dimension. The normalized parameter is \(t=\psi^{-n}\) when \(\psi\ne0\).

For a unit \(v\) on an open variety and \(a\in\Q/\Z\), write \([v]^a\) for the Kummer character of the cover \(y^N=v\), with \(N\) any denominator of \(a\). For \(g:y\mapsto\zeta y\) the character is \(\zeta^{Na}\) for the action by \((g^{-1})^*\). Thus positive local monodromy at a simple zero of \(v\) is \(\exp(2\pi i a)\). Products of these symbols denote tensor products of the character local systems, or the corresponding character on a common cover. We use additive exponents and a cyclotomic coefficient field \(K\) containing the character values when taking eigensummands.

\begin{defn}\label{def:coniveau}
Let \(U\subset H^j(Y,\Q)\) be a nonzero rational sub-Hodge structure of a smooth projective variety. Its \emph{level} is \(\max\{|p-q|:U^{p,q}\ne0\}\). Its \emph{geometric coniveau} is the largest \(c\) for which \(U\) restricts to zero off a closed algebraic subset of codimension at least \(c\). The generalized Hodge conjecture asserts equality with the \emph{Hodge coniveau}, which is \((j-\lev U)/2\).
\end{defn}

A smooth projective \emph{source} for \(U\) in coniveau \(c\) is a variety \(S\) with a correspondence of codimension \(\dim S+c\) on \(S\times Y\) whose cohomological image from \(H^{j-2c}(S)(-c)\) contains \(U\). The projection of the correspondence to \(Y\) has codimension at least \(c\). When \(\dim S=j-2c\), the source gives \(U\) from its middle cohomology. An \emph{algebraic comparison} of cohomological summands is a correspondence inducing the indicated isomorphism on those summands, with a Tate twist when required. When an inverse or a Chow isomorphism is used, it is stated separately.

A very general point lies outside a countable union of proper closed algebraic subsets of the parameter space. For a common parameter we pull all families back to the same open of the parameter curve. For independent parameters we use the product of the corresponding open curves. Repetition of a parameter means repetition of the same fibre.

\begin{lem}\label{lem:very-general-monodromy}
Let \(\mathcal U\) be a polarizable rational variation of Hodge
structure with an integral lattice on a smooth connected complex
algebraic variety. At a very general point, rational Hodge tensors
in its tensor constructions are fixed by connected algebraic
monodromy. Every rational sub-Hodge structure of a tensor
construction at such a point is preserved by this group.
\end{lem}
\begin{proof}
After a Tate twist, a Hodge tensor has type \((0,0)\). By
the algebraicity of Hodge loci \cite{CDK}, outside the images of
the nondominant components every such tensor is of type \((0,0)\)
under all parallel transports. The span of its monodromy orbit
is therefore of type \((0,0)\). Its polarization is positive
definite, and the orbit, after clearing denominators, lies in a
lattice and has constant norm. It is finite. Connected algebraic
monodromy fixes the tensor. The orthogonal projector onto a
rational sub-Hodge structure is a Hodge tensor in the endomorphism
variation, which gives the last assertion.
\end{proof}
\clearpage
\setcounter{tocdepth}{1}\tableofcontents

\part{Modification chains in the Chow category}
\section{Chow groups of the Kummer covers}
\label{c:ks:open}

Work over $\C$ and choose a cyclotomic coefficient field $K$
containing the values of the characters in use. Chow motives in
this part are contravariant. The Lefschetz motive $\LL=h^2(\PP^1)$
has Betti realization $K(-1)$ with these coefficients. A relative
degree-zero correspondence from $h(X)$ to $h(Y)$, for smooth
projective families over the same base, has codimension equal to
the relative dimension of $X$ in their fibre product.

A Chow group in a specified character means the image of the
corresponding group idempotent, with the Kummer convention from the
introduction. On a common root cover, the product of the prescribed
powers of the roots is a root of the corresponding monomial. Its
other choices differ by a constant root of unity. Taking the
character projector on this finite set leaves a single line.
Normalized finite trace and pullback therefore compare the
character summands for these presentations. This works in families
as well, with roots taken on the open where the units are defined.

\begin{lem}\label{c:kl:van}
The following tests apply to ordinary Chow groups in all dimensions,
also after product with any auxiliary variety.
\begin{enumerate}
\item On a product with $\Gm$ with coordinate $v$, a character
with nonzero exponent on $v$ and other factors independent of $v$
has zero Chow groups. It remains true on any deck-invariant open of the cover.
\item Suppose a finite abelian deck group acts over a scheme $D$.
If on each geometric fibre some deck element with nontrivial
character acts through a connected torus, the indicated character
Chow groups vanish.
\end{enumerate}
\end{lem}
\begin{proof}
A split torus acts trivially on Chow groups. For a one-parameter
subgroup compare the fibres at two points of $\Gm$ of the closure
of a translated cycle over $\PP^1$. In (1) the nontrivial character
summand on the product vanishes, and localization gives
the same vanishing on the open. In (2) apply the torus argument on
each geometric generic fibre over a closed subvariety of the base.
The finitely many rational equivalences used for each cycle descend
to a finite extension of the corresponding function field.
Normalized trace gives the vanishing over the generic point.
Spread each equivalence to a dense open and use localization and
induction on its closed complement.
\end{proof}

\subsection{Projective model}
On the torus $\prod u_i=x$ use the fan of coordinate orthants
restricted to the cocharacter lattice
\(\{\nu\in\Z^s:\sum_i\nu_i=0\}\). Its rays are generated by
$e_i-e_j$, for $i\ne j$. There is a smooth projective subdivision
with the same rays.
A small generic perturbation of the facet constants in a
polytope with this normal fan makes the fan simplicial without
adding rays. The original fan is polytopal by projecting a cube.
A linearly independent set of rays corresponds to a forest on
$\{1,\ldots,s\}$ and extends to a lattice basis by extending the
forest to a tree. On the orbit of a nonzero cone, a coordinate can
equal one only if its order is zero on every ray of the cone.
These are the coordinates outside the vertices of the forest.
They give part of a coordinate basis on the orbit. Pair
them with the images of $e_i-e_j$, where $i$ runs over the
unused vertices and $j$ is fixed among the vertices of the forest.
On the dense torus any proper subset of the coordinate equations
$u_i=1$ is transverse, and the full set is empty for $x\ne1$.
Thus the toric boundary together with the closures of $u_i=1$
is a relative simple normal crossings divisor.

Normalize this compactification after adjoining $N$-th roots of
$u_i$ and $1-u_i$. It is smooth and projective over $\mathcal B$,
possibly disconnected. In an \'etale chart the units admit the
required roots, the torus roots extract roots of the toric boundary
parameters, and the other roots are roots of transverse parameters.
On the divisor for $e_i-e_j$ the orders of $u_i,u_j$ are $1,-1$.
The order of $1-u_j$ there is $-1$, giving inertia exponent
$\rho_i-\sigma_j$. Along $u_i=1$ the exponent is $\sigma_i-\rho_i$.
Both are nonzero by disjointness. On each boundary stratum a deck
element from this inertia fixes the stratum and acts nontrivially
in the prescribed character. Lemma~\ref{c:kl:van} and localization
therefore identify the projected Chow groups of the projective
model and its open, also after taking the product with any auxiliary
variety.

Write $M_{\rho,\sigma}(x)$ for the image in Chow motives of
the character projector on this projective model. Its Betti
cohomology is concentrated in degree $s-1$ and has dimension $s$.
The nontrivial local inertia gives equality of compactly supported
and ordinary cohomology in the character. Affine vanishing and
duality then give concentration, and inclusion--exclusion on the
coordinate divisors gives Euler characteristic $(-1)^{s-1}s$.
The same statements hold for the inverse character.

In what follows, the \emph{universal restriction isomorphism} means the
preceding assertion including auxiliary factors. Suppose two such
projective models have isomorphic opens after identifying their
characters. The closures of the graph and its inverse induce
inverse Chow isomorphisms. The graph is proper over the target
open and computes the change of coordinates there. If the two
presentations use extra roots, finite normalized trace gives the
same identity on the projected groups. The restriction isomorphism
then tests the compositions on the projected diagonals. The same
argument applies on a common smaller open when the character Chow
groups of the additional boundary vanish.

\subsection{Endomorphisms over independent parameters}
\begin{prop}\label{c:kp:scalar}
Take one copy of \eqref{c:ke:product} in each of $a$ independent
coordinates of $\mathcal B^a$, with arbitrary disjoint lists in each
copy. Over any nonempty open of $\mathcal B^a$ the endomorphism algebra
of the external product in relative Chow motives is $K$.
\end{prop}
\begin{proof}
Use the restriction isomorphism on the source and target factors.
For one coordinate the total open in the relative square satisfies
$\prod t_i=\prod s_i$, with the common value free in the base.
Project on reciprocal characters on the two sides. Write $r_i=t_i/s_i$.
Whenever $r_i\ne1$, the coefficient from this pair is
\[
 [r_i]^{\rho_i}
 \left[\frac{1-r_i s_i}{1-s_i}\right]^{\sigma_i-\rho_i}.
\]

Fix the ratios, subject to $\prod r_i=1$. For any index with
$r_i\ne1$, the displayed fractional linear function is an open
coordinate on a multiplicative line. The restrictions on the
common value in the base impose further open conditions. The
exponent $\sigma_i-\rho_i$ is nonzero, so the projected Chow
group on this stratum vanishes by Lemma~\ref{c:kl:van}.
Stratify by the first index with $r_i\ne1$ in the ordered set
of all coordinates. On the remaining simultaneous diagonal the
characters cancel. If the external product has relative dimension
$e$, the correspondence dimension is $e+a$, the dimension of
this irreducible diagonal. Its top Chow group has dimension one
over $K$. This bounds the endomorphism space by one dimension,
and the identity acts nontrivially in Betti realization.
\end{proof}

\subsection{The lines used to compare presentations}
For $a,b,a+b\ne0$ in $\Q/\Z$, let $J(a,b)$ be the character
motive on a projective model of the cover of
$\PP^1\setminus\{0,1,\infty\}$ in the character $[v]^a[1-v]^b$.
One may use the Fermat curve obtained by adjoining roots of $v$
and $1-v$. Then
\[
                 J(a,b)\otimes J(-a,-b)\simeq\LL .
\]
The nontrivial boundary inertia gives the restriction isomorphism
for each character. On the product of the two opens use the
fractional linear coordinate argument of
Proposition~\ref{c:kp:scalar} away from the diagonal, now without
a product constraint. On the diagonal the characters cancel.
Chow groups of its product with any auxiliary variety are generated
by pullback from that variety, since the diagonal is a punctured
affine line. Pushing from the diagonal therefore gives a surjection
from the auxiliary Chow groups, with one Tate shift. The projected
diagonal has a left inverse by the intersection pairing. Its Betti
action is nonzero because the character space has dimension one
in degree one, and the endomorphisms of $\LL$ are scalars.
Surjectivity with auxiliary factors proves the isomorphism. In
particular $J(a,b)$ is invertible with inverse
$J(-a,-b)\otimes\LL^{-1}$.

\begin{thm}\label{c:kt:schur}
For all $x\in \mathcal B$ the following Schur powers vanish modulo rational
equivalence:
\[
 \begin{cases}
  \bigwedge^{s+1} M_{\rho,\sigma}(x)=0 & (s\text{ odd}),\\
  \Sym^{s+1} M_{\rho,\sigma}(x)=0 & (s\text{ even}).
 \end{cases}
\]
The indicated exponents are minimal.
\end{thm}

\section{Elementary modifications}
\label{c:ks:mod}
\begin{defn}\label{c:kd:marked-bundle}
A marked rank-$s$ bundle on $\PP^1_z$ has full flags in the fibres
at $0$ and $\infty$ and a nonzero covector in the dual fibre at
$1$. A positive elementary modification at $x\in\mathcal B$ is
an inclusion of such bundles with quotient of length one supported
at $x$. The inclusion identifies the fibres at the marked points,
and the flags and covector are transported by these identifications.
\end{defn}

Take $s\ge2$, and write $e_{i+s}=ze_i$. For each degree $l$,
the model $B_l$ has frames $(e_1,\ldots,e_s)$ about zero and
$(e_{l+1},\ldots,e_{l+s})$ about infinity. At zero its flag is
spanned successively by the last $j$ frame vectors for $1\le j\le s$.
At infinity it is spanned by the first $j$ frame vectors. The
covector at one is the sum of the frame coordinates. The $i$-th
graded frame at zero is assigned exponent $\rho_i$ and the $j$-th
at infinity exponent $-\sigma_j$, with indices in the displayed
frame orders. A marked bundle of degree $l$ is \emph{standard}
if it is isomorphic to $B_l$ as a marked bundle.

\begin{lem}\label{c:kl:good}
The standard locus is open, with trivial stabilizer. A nonstandard
marked bundle has an automorphism torus that scales one graded
coordinate of each flag with weight one and fixes the others.
\end{lem}
\begin{proof}
By Birkhoff--Grothendieck, split the bundle into lines. The
filtration by degree induces two flags in each multiplicity space.
Choose a basis compatible with the two induced flags there.
The remaining choices of lifts are effected by block-unipotent
changes of basis from lower to higher degree. Evaluations of the
corresponding sections of $\OO(d)$ at zero and infinity are
independent for $d\ge1$. Thus the two flags can simultaneously be
made coordinate flags in a splitting.
If the covector vanishes on a line, scale that line. Otherwise, suppose
a nonzero map $h_{ab}$ from line $b$ into a different line $a$
respects the flags. Its only required zeros are at zero and infinity,
so choose it with value one at $1$. With covector entries $c_i$
the endomorphism
\[
           J=E_{bb}-(c_b/c_a)h_{ab}
\]
is an idempotent with image killed by the covector. Thus
$1+(v-1)J$ gives the required torus for $v\in\Gm$. The off-diagonal
term induces zero on the associated gradeds, and the projection
$E_{bb}$ supplies the one scaled coordinate in each flag.

In the absence of these possibilities the degrees differ by at
most one. Equal-degree lines have opposite flag orders. A map
of degree difference one must be forced to vanish at both flag
points, so the lower-degree lines come first in both flags in
increasing order of subspace dimension. This gives $B_l$ after
normalizing the covector entries to one. Its only marked
automorphism is the identity. To see openness, consider the sheaf
of flag-preserving maps from $B_l$ annihilated by the target covector
at one. The two flag conditions have total codimension $s(s-1)$,
and the covector condition has codimension $s$. The sheaf has Euler
characteristic $s^2-s(s-1)-s=0$ and has no global sections at the
model. Thus both cohomology groups vanish nearby. The inhomogeneous
condition prescribing the covector has a unique solution there,
varying algebraically in the family, and invertibility is open.
\end{proof}

The elementary modifications at $x$ from a fixed source are
parametrized by the lines in its fibre at $x$, a projective space
of dimension $s-1$. When the source and target are standard of
degrees $l,l+1$, use their unique normalizations. Column $i$ of the
resulting map is
\[
                   a_i e_i+(1-a_i)e_{i+1}.
\]
In fact a monomial $z^j e_k$ in column $i$ has periodic index
$js+k$. At zero the flag condition bounds the index below by $i$,
and at infinity it bounds it above by $i+1$. The sum covector
gives the column sums. The diagonal entries at the two flags are
$a_i$ and $1-a_i$ in positions $i$ and $i-l$ modulo $s$,
respectively. The determinant in the frame about zero is
\(\prod_i a_i+(-1)^{s-1}z\prod_i(1-a_i)\). It vanishes at $x$
exactly when
\[
              \prod u_i=x,\qquad u_i=-a_i/(1-a_i).
\]

Transport the graded bases to the target and compare them with
its normalized bases. The pair of frame ratios contributes
$[a_i]^{\rho_i}[1-a_i]^{-\sigma_{i-l}}$. Since
$a_i=u_i/(u_i-1)$, the total character is, up to roots of constants,
\begin{equation}\label{c:ke:step}
       \prod_i [u_i]^{\rho_i}
                    [1-u_i]^{\sigma_{i-l}-\rho_i},
\end{equation}
Denote the resulting projective character motive by $M_l(x)$.

\subsection{The open loci in a modification tower}
Let $Z$ be the tower of $k$ modifications of a fixed initial
model, at specified points of $\mathcal B$ which may coincide.
At each stage the choices form the projective bundle of lines in
the modified fibre. Let $U\subset Z$ be the locus where the final
bundle is standard, and $U^\circ\subset U$ the locus where every
intermediate bundle is also standard. Over $U$ take the roots of
the final graded frame ratios relative to the initial frames. The
exponents at the two flags specify the character on the resulting
finite cover. These towers and covers are relative over
$\mathcal B^k$.

\begin{lem}\label{c:kl:chains}
Restriction from $U$ to $U^\circ$ gives an isomorphism on the
projected Chow groups of the root covers. These groups identify with
the Chow groups of the product of the successive motives from
\eqref{c:ke:step}. The same is true for products of towers over the
parameter space, with arbitrary auxiliary factors.
\end{lem}
\begin{proof}
Stratify $U\setminus U^\circ$ by the first nonstandard intermediate
bundle and project its stratum to the tower ending at that bundle.
Over a fixed point of this shorter tower, the torus of
Lemma~\ref{c:kl:good} acts on the remaining modifications and on
their transported frames through its action on this bundle. This is
an action over the fixed point of the shorter tower. On the
final ratios it has the two indicated graded weights, up to
simultaneous inversion.

Precompose the torus action with the $N$-th power to lift the
action to the roots, with the original weights on the roots. At a
primitive $N$-th root of unity the underlying modifications are
fixed, and the action on the covers is a deck transformation with
exponent $\pm(\rho_i-\sigma_j)\ne0$. Lemma~\ref{c:kl:van} and
localization give the restriction isomorphism. On $U^\circ$ the
unique normalization at each step identifies the tower with the
product of the open models in \eqref{c:ke:step}. The ratios
multiply, so the character on the product of the step root covers
is the pullback of the character on the final root cover. Use finite
trace and the restriction isomorphism of Section~\ref{c:ks:open}.
\end{proof}

\section{Comparing the characters in successive modifications}
\label{c:ks:panel}

\begin{prop}\label{c:kp:panel}
Over $\mathcal B$ there are isomorphisms
$M_l\simeq M_0\otimes L_l$. Each $L_l$ is a constant invertible
motive whose Betti realization has weight zero. It is a product of
the motives $J(a,b)$ and their inverses. The isomorphisms pull back
to smooth bases over $\mathcal B$, including each geometric point.
\end{prop}

\begin{proof}
It suffices to permute the characters at infinity by an adjacent
transposition. For equal exponents the comparison is the identity.
Let $\kappa$ be the first minus the second character exponent on
these graded bases, so $\kappa\ne0$. At each end of the arrow
retain the corresponding partial flag. The possible completions
form a projective line, the lines in the two-dimensional quotient.
Call this projective line of completions a \emph{panel}. A panel
containing a standard completion has precisely two nonstandard
completions. In fact, the standard completions form a free
transitive orbit for the stabilizer of the partial data by
Lemma~\ref{c:kl:good}. This one-dimensional affine group cannot
act simply transitively on a projective line, so there is a
nonstandard completion. Its stabilizer contains a torus by the
lemma. The torus acts freely at a standard point, and its open
orbit is the complement of its two fixed points. Neither fixed
point is standard, and all other completions belong to this orbit.

Fix a reference line $\eta$ in the two-dimensional quotient $D$
defining the panel. For $p\ne\eta$ the projections
$p\to D/\eta$ and $\eta\to D/p$ are isomorphisms. Transport the
two frames by these complementary projections, interchanging
their roles. For example, write $\eta=\langle e_1\rangle$ and
$p=\langle e_1+v e_2\rangle$, and use $e_1$ and the class of
$e_2$ as the reference frames. The frame on $p$ is
$v^{-1}(e_1+v e_2)$. The frame in the quotient by $p$ is the
class of $e_1$, which equals $-v$ times the class of $e_2$ there.
This gives a simple pole and a simple zero at $p=\eta$.
For a fixed standard reference line the orders of the frame
character are $-\kappa$ at $\eta$ and two nonzero orders $a,b$
at the nonstandard completions. Their sum is zero, so
$a+b=\kappa$. To see that $a,b$ are nonzero, use a stabilizing
torus at either nonstandard completion. Its weight on a local
parameter is $\pm1$ because its stabilizer at a general point
is trivial. Its weight on the frame character is
$\rho_i-\sigma_j$ for some $i,j$, so the frame character has
that order up to sign in a regular frame. Transport from $\eta$
is regular and invertible at the two points. The orders depend
only on the endpoint model and the prescribed character.

For a fixed modification parameter, allow independent standard
completions $p,q$ at the source and target. The inclusion identifies
their partial flags at infinity, so they have a common panel.
Adjoin a reference line $\eta$ distinct from both. This variety
of triples is defined by normalizing the source at $p$, choosing
a modification, and taking the indicated open in the two remaining
line variables. Use the ratio of the target and source frame
characters, with both frames transported from $\eta$. The choice
of frames at $\eta$ cancels in this ratio.

For $p\ne q$, the reference line moves in the projective line
minus $p,q$. The two frame factors calculated above give its
orders $\kappa,-\kappa$. Each fibre in this variable is therefore
a nontrivial Kummer character on a multiplicative line. Its
projected Chow groups vanish by Lemma~\ref{c:kl:van}, also with
auxiliary factors. On the divisor $p=q$, the choice of $\eta$
is an affine-line bundle over the original modification locus.
The two complementary projections agree at the source and target
because the same $p$ is used. Their factors in the ratio cancel,
leaving the pullback of the original character. Homotopy
invariance and localization give a surjection on the projected
Chow groups by pullback to this divisor followed by pushforward.

Restrict further to reference lines standard at both endpoints.
Localization is surjective on Chow groups for this open inclusion.
Normalizing at $\eta$ identifies this locus with the open of
modifications for the transposed character, together with a
three-point line for each of the free completions $p,q$. The
weights switch because the two complementary projections
interchange the graded frames. If $M,M'$ denote the original
and transposed motives, the resulting correspondence is
\[
           M\otimes\LL\longrightarrow M'\otimes
              J(a_1,b_1)\otimes J(-a_0,-b_0),
\]
where the subscripts denote final and initial data. This is a
projective correspondence: take the closure of $p=q$ with
its map to the original step, matching the roots in the transported
frames. After dividing by the transposed frame character, the
two remaining factors are units on the normalized panels with
exactly the three stated orders modulo $N$. After taking
integral representatives the difference in divisors is $N$ times
a principal divisor on each projective line, so the roots match
by units on the punctured panels and constants. On the target
open this is the graph over a closed
divisor, so its restriction acts exactly by the surjection just
proved. The restriction isomorphism applies at both ends.

Apply surjectivity with the target model as auxiliary factor
to lift its projected diagonal. This gives a right inverse in
relative Chow motives. If $f$ is this map and $g$ is the resulting right inverse,
then $gf$ is a nonzero idempotent on the source. Its endomorphism
ring is $K$ by Proposition~\ref{c:kp:scalar}, since tensoring with
$\LL$ leaves the endomorphism ring unchanged. Thus $gf=1$.
This proves the comparison over the base in Chow motives.
Cancel the Lefschetz motive and use invertibility of the motives
$J(a,b)$. Composing adjacent transpositions gives the cyclic
permutations in \eqref{c:ke:step}. The identities pull back to
smooth bases by refined pullback of the relative correspondences.
\end{proof}

\section{Specialization when the modification points coincide}
\label{c:ks:collision}

\subsection{Exchanging modifications at distinct points}
Use $k$ distinct variable points $x_1,\ldots,x_k$ of $\mathcal B$
and start at $B_0$. For $w\in\mathfrak S_k$ take the second tower
in the order $x_{w(1)},\ldots,x_{w(k)}$. A lattice enlargement at
one point leaves the lattice at every other point unchanged. Thus
the two towers are isomorphic over the distinct-points locus, and
the two orders give the same final marked bundle and the same frame
ratios. The graph matches the roots over the standard final locus.
Restrict both towers to the locus where all intermediate bundles
are standard and apply Lemma~\ref{c:kl:chains}. On the projective
models the resulting correspondence maps
\[
             \bigotimes_{i=1}^k M_{i-1}(x_i)
     \quad\text{to}\quad
             \bigotimes_{i=1}^k M_{i-1}(x_{w(i)}).
\]
Use the tensor-product character on the individual modifications,
with the inverse character on the source. To pass from the roots
of the final ratios to the product of the individual root covers,
pull back the graph in both variables and divide by the extra
covering degree on the source. This sends the identity graph to the
projected diagonal and is independent of the order.

Choose the identifications of Proposition~\ref{c:kp:panel} at
each position. Place the constant factors on the right in the
same order on both sides. Their invertibility and
Proposition~\ref{c:kp:scalar} show that the exchange graph is a
scalar $c_w$ times the symmetry isomorphism permuting the $M_0$
factors, tensored with the identity on the constant factors. In
particular $c_1=1$. The other scalars will be determined after
specialization.

\subsection{Specializing the graphs}
Fix $x\in\mathcal B$ and specialize the independent points along
$x_i=x+d_i\varepsilon$, where the $d_i$ are distinct. Denote the two
ordered modification towers by $Z_{\mathrm{id}}$ and $Z_w$. Over the
punctured trait the graph lies in the correspondence
\[
        Z_{\mathrm{id}} \;\longleftarrow\;
        Z_{\mathrm{id}}\times_{\operatorname{Quot}^{k}(B_0^\vee)} Z_w
           \;\longrightarrow\; Z_w .
\]
Here $\operatorname{Quot}^{k}(B_0^\vee)$ parametrizes length-$k$
quotients of the dual initial bundle, which record the final
enlargements. The fibre product parametrizes pairs with the same
final lattice. The special cycle $C_w$ of the graph closure has
dimension $D=k(s-1)$ on this fibre product.

After matching the roots and restricting to standard intermediate
bundles on both sides, $C_w$ still gives $c_w$ times the symmetry
isomorphism on $M_0(x)^{\otimes k}$ with the same constant factors.
The equality of relative Chow classes holds over the entire
distinct-points locus. On the standard open in the towers the graph
is smooth over that locus before the finite \'etale pullbacks,
so refined pullback to the punctured trait gives the exchange graph
on the trait. Over the standard final locus the two ratios agree on
the graph closure, since the final lattices agree and the frames
are determined by the transported markings. Matching their roots
is finite \'etale. The further pullbacks to the individual covers
are also finite \'etale on the standard intermediate locus.
Specialization of cycles commutes with these pullbacks and with
open restriction. On the projective models its class is therefore
determined by the restriction isomorphism of
Section~\ref{c:ks:open}. The comparison graphs of
Proposition~\ref{c:kp:panel} and their inverses are relative
correspondences, and specialization respects their compositions
\cite[Chapter~20]{Fulton}.

\begin{lem}\label{c:kl:vanalt}
For $k>s$ one has an equality of $D$-cycles on the full product
of towers,
\[
                       \sum_{w\in\mathfrak S_k}\sgn(w)\,C_w=0.
\]
\end{lem}
\begin{proof}
Write $\Lambda$ for the original lattice at $x$ and $H$ for
the final lattice. A chain to $H$ induces a full flag
$F_\bullet$ of $H/\Lambda$. Multiplication by $z-x$ gives the
nilpotent endomorphism $\mathsf{N}$ that lowers this flag by one step.
Suppose the target has an adjacent two-dimensional subquotient
$F_{i+1}/F_{i-1}$ which is cyclic as a module for $\mathsf{N}$. Near this
locus over the trait the corresponding operator is nonscalar on
the relative subquotient. The intermediate line in either order
is the kernel of the operator minus the first prescribed
eigenvalue. It varies algebraically because its rank is one.
Interchanging the order at these two positions gives an isomorphism
of the two relative opens, which restricts to the identity where
the two eigenvalues coincide. Hence the two graph closures have
the same special cycle, with multiplicity, on this open. Their
coefficients in the alternating sum are opposite. The alternating
cycle is therefore supported where
\[
                        \mathsf{N} F_j\subset F_{j-2}
                                \qquad(2\le j\le k).
\]

Let $\lambda$ be the partition of $k$ giving the Jordan type on
$H/\Lambda$, padded with zeros to length $s$. The family of final
lattices of this type has dimension
\[
       \sum_{i<j}(\lambda_i-\lambda_j)
                = D-2b,\qquad b=\sum_i(i-1)\lambda_i .
\]
In the Smith basis the stabilizer of the final lattice
inside the invertible matrices over $\C[[z-x]]$ has codimension
$\sum_{i<j}(\lambda_i-\lambda_j)$. Its condition on each matrix
entry is the vanishing of the corresponding number of initial
coefficients. The flag fibre has dimension at most $b$ by induction
on $k$. If its first line is contained in
$\ker \mathsf{N}\cap\operatorname{im} \mathsf{N}^{a-1}$ and outside
$\operatorname{im} \mathsf{N}^a$, the choices have dimension $j-1$, where
$j$ is the number of blocks of length at least $a$. Quotienting by
the first line shortens a block of length $a$ and decreases $b$ by
$j-1$. This gives the induction.

Since $k>s$, $\mathsf{N}$ is nonzero. In the target flag let $j$ be the
first index for which $\mathsf{N}F_j\ne0$. Holding $F_{j-1}$ and the
later subspaces fixed, the earlier flag varies freely inside
$F_{j-1}\subset\ker \mathsf{N}$. The line $\mathsf{N}F_j$ is fixed and nonzero.
Requiring it to lie in $F_{j-2}$ cuts the dimension of that flag
variety by at least one, with empty locus if $j=2$. Thus the
allowed target flags have dimension at most $b-1$. Adding the
dimensions of the final lattices and the two flags gives at most
$D-2b+b+(b-1)=D-1$, too small for a $D$-cycle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:kt:schur}]
Use $k=s+1$. The lemma applies before matching roots, so it
continues to hold under all the indicated restrictions and
finite pullbacks. Cancel the fixed invertible factors to get
\[
           \sum_w\sgn(w)c_w\,\tau_w=0
                   \quad\text{on }M_0(x)^{\otimes k}
\]
in Chow motives, where $\tau_w$ is the permutation given by the
symmetry of the tensor category. On the underlying vector space
of the Betti realization it is the ordinary permutation times
the Koszul sign $\sgn(w)^{s-1}$, since every factor is in degree
$s-1$. The ordinary permutation operators on the $(s+1)$-st
tensor power of an $s$-dimensional space have one relation, the
alternating sum. Evaluate any relation on a basis tensor
with exactly two equal entries and all others distinct. Each pair
of coefficients obtained by exchanging these two entries must have
opposite signs. Varying the repeated positions gives every
transposition. Since $c_1=1$, the coefficients in our relation
satisfy $c_w=\sgn(w)^{s-1}$. Substituting gives the required
Schur-power vanishing in Chow motives. Smaller such powers have
nonzero Betti realization. For $s=1$ the root cover is finite
over a point and the projected character has dimension one, so
the vanishing holds directly in the category of motives of points.
\end{proof}

\section{Exterior powers from partial flags}
\label{c:ks:short}
Retain the invertible motives $L_i$ of Proposition~\ref{c:kp:panel},
with $L_0=\one$. On $M=M_0(x)$ define $W_k(M)$ to be the
image of the projector
\[
           \frac1{k!}\sum_{w\in\mathfrak S_k}
                         \sgn(w)^s\,\tau_w .
\]
In Betti realization this projector gives the ordinary exterior
power, since the symmetry of the factors contributes the sign
$\sgn(w)^{s-1}$. Put $h=\binom{k}{2}$.

\begin{thm}\label{c:kt:short}
For $1\le k\le s$ and all $x\in \mathcal B$, the Chow motive
\[
         W_k(M)\otimes L_0\otimes\cdots\otimes L_{k-1}
\]
is a retract of $h(Y_k)\otimes\LL^h$ for a smooth projective
model $Y_k$ of dimension $k(s-k)$, possibly disconnected. At $k=s$
the retract is isomorphic to
$\LL^{s(s-1)/2}$ over the splitting field. If one list
consists of equal entries, the comparison lines can all be
taken trivial after arranging that list at infinity.
\end{thm}
\begin{proof}
The case $s=k=1$ uses the finite root cover itself as $Y_1$. For
$s\ge2$, the coefficients of the shorter exchange graphs are still
$c_w=\sgn(w)^{s-1}$. To see this, extend the chain to length $s+1$
at distinct points and permute only its first $k$ positions. The
normalization after the first $k$ modifications agrees in both
orders, so on the standard open the longer graph is the product
of the shorter graph with the identity in the remaining variables.
The ratios at the first $k$ positions already have the same
product on both sides. After projecting, matching the full product
of roots has the same action as matching this first product and
each remaining ratio separately. In each case the normalized
finite average acts on the tensor of character lines by the
character of the same product of roots. The scalar agrees with
that for the longer graph, since both act on the same nonzero
tensor space after adjoining identity factors.

The dimension argument of Lemma~\ref{c:kl:vanalt} removes the
locus where $\mathsf{N}\ne0$. On the remaining locus $H/\Lambda$ is a
$k$-plane in $(z-x)^{-1}\Lambda/\Lambda$. Over the Grassmannian
of these planes, the pairs of chains with the same final lattice
form the fibre product of two full flag bundles. It is irreducible
of dimension $k(s-k)+2h=D$. The alternating cycle is therefore
a scalar multiple of its fundamental cycle.

Take the open of $k$-planes for which the final bundle is standard
and the finite cover obtained from its graded frame ratios. Let
$Y_k$ be a smooth projective compactification of this cover. Use
the incidence which sends a flag to its final $k$-plane with the
roots matched, and take its transpose. On either standard open of
the modification towers, the locus $\mathsf{N}=0$ is closed. There the map
to the open of final planes, with the product of the roots, is
regular. Consequently the closure of the incidence over that open
is its graph with image in the finite cover. The composite over
the two opens is the fibre product of the flag bundles with the
roots matched. Its ordinary fundamental class computes the
intersection there because the flag bundles are smooth over the
open of planes and the root maps are \'etale.

The restriction isomorphism of Section~\ref{c:ks:open} computes
the projective composite from this calculation. Absorb the scalar
and the finite trace normalization in one of the two maps. The
incidence has dimension $k(s-k)+h=D-h$, so its two correspondence
maps are between the product motive of dimension $D$ and
$h(Y_k)\otimes\LL^h$. Their composite is the claimed projector,
giving the retract. For $k=s$ the Grassmannian is a point and the
projected determinant has Betti rank one. The point corresponds
to the modification $B_0\to B_s$ given in the frame at zero by
the scalar $(z-x)/(1-x)$. It is the identity at $1$ and preserves
the two flags, and its quotient is annihilated by $z-x$. A rank-one
retract of a sum of equally twisted point motives over $\C$ is a
single Tate motive. When the list at infinity is constant all the characters
in \eqref{c:ke:step} already agree. To use a constant list at zero
instead, invert all the torus coordinates. This interchanges the
lists with a sign change and replaces $x$ by $1/x$.
\end{proof}

\begin{ex}[The Legendre family]\label{c:kx:legendre}
Take $\rho=(0,0)$ and $\sigma=(1/2,1/2)$, with $x\in\mathcal B$.
Writing $u_1=u$ and $u_2=x/u$, the character is the odd part
of $y^2=(1-u)(1-x/u)$. Setting $z=uy$ gives the Legendre curve
$z^2=u(1-u)(u-x)$. Its projected motive is $h^1(E_x)$, since
the other two degrees are invariant under the involution.
For $k=2$ the Grassmannian in Theorem~\ref{c:kt:short} is a point,
and the retract gives the polarization line in $\Sym^2 h^1(E_x)$.
The symmetry in Chow motives acts with the Koszul sign in Betti
realization, producing the exterior square. For $k=3$ the
specialized exchange relation gives $\Sym^3 h^1(E_x)=0$ in Chow
motives. Its first and second symmetric powers have nonzero
realization, so the odd Kimura dimension is two.
This recovers the genus-one case of Kimura's theorem for the odd
motive of a curve \cite[Theorem~4.2]{Kimura}.
\end{ex}

\part{The Chow motive of the Dwork hypersurface}
\section{Passing through open varieties}\label{c:ks:dm}

Write $\Mc(Y)$ for the motive with compact supports of $Y$ in
geometric motives over $\C$, with rational or cyclotomic coefficients.
This functor is covariant for proper maps and satisfies
$\Mc(\A^1)=\one(1)[2]$. For smooth projective $Y$ it is the image
of the covariant Chow motive under the Chow embedding. The two
Chow conventions are related by duality, which transposes
correspondences with the appropriate Tate twists. This preserves
finite-dimensionality, so the result for $\Mc(Y)$ gives the result
for the contravariant Chow motive $h(Y)$. We use localization, the
product formula and the fully faithful embedding of covariant Chow motives
\cite{Voevodsky,CD}. Denote by $\cat$ the thick triangulated
subcategory generated by finite-dimensional Chow motives with all
pure Tate twists $(j)[2j]$. It is closed under tensor products, since its
generators are. No finite-dimensionality conjecture for mixed motives
is required here.

\begin{lem}\label{c:kl:pure}
A Chow motive in $\cat$ is finite-dimensional. For an object
defined over $\Q$ it suffices to check this after a finite
cyclotomic extension of the coefficients.
\end{lem}
\begin{proof}
This is the negativity argument underlying the Chow weight structure
\cite{Bondarko}. For Chow motives $A,B$ one has
$\operatorname{Hom}(A,B[i])=0$ for $i>0$, by the description by
higher Chow groups of index $-i$. An object of $\cat$ is a summand
of a finite iterated extension of shifts of the generators. 
The summand closure of such extensions is triangulated by adjoining
complements before forming cones. The factors can be ordered with
the smallest shifts on the left in triangles: an inverted adjacent
pair splits by negativity and can be interchanged, using the
octahedral axiom to regroup extensions.

If a pure $P$ is a summand of such an extension, its inclusion
lifts to the part of shifts $\le0$. The projection from that
part back to $P$ kills the part of shifts $<0$, hence factors
through the shift-zero quotient. This quotient is a finite direct
sum of generators, again by negativity. Thus $P$ is a Chow
summand of a finite-dimensional motive, as required \cite{Kimura}.

For descent, restriction of coefficients is given on an idempotent
matrix by the regular representation of the coefficient field.
After scalar extension this is the direct sum of the conjugate
idempotents. Hence the restrictions of the two parity parts
have vanishing exterior and symmetric powers respectively,
by checking after faithful scalar extension. The original rational
motive is a summand of the restriction of its extension.
\end{proof}

All finite root systems of units used below are taken on the
indicated opens. Write $\Mc(Y,\chi)$ for the character summand.
Passing to finite quotient varieties gives the invariant motive,
also for an action with fixed points. Stratify by stabilizers,
take the free quotient of a stratum with fixed stabilizer by its
normalizer modulo that stabilizer, and use finite \'etale trace.
Localization gives the assertion for the proper pushforward on
the whole quotient. On the power cover of $\Gm$ the deck group extends to
$\PP^1$ and fixes the two missing points. Apply a nontrivial
character projector to the localization triangle for
$\{0,\infty\}\subset\PP^1$. Both the boundary motive and
$h(\PP^1)$ have trivial deck action, so the character summand
$\Mc(\Gm,[t]^a)$ vanishes for $a\ne0$.

Open affine or projective hyperplanes in torus coordinates
\[
           \sum_i z_i=1,\qquad \sum_i z_i=0
\]
with only monomial finite characters have compact motives in
$\cat$. Adjoining power roots is covered by open Fermat
varieties, and their coordinate strata are again Fermat
varieties. The projective ones have finite-dimensional motives by
the Shioda--Katsura construction and Kimura's theorem
\cite{SK,Kimura}. In the homogeneous case use degree-zero
monomials, or fix a nonvanishing homogeneous coordinate.

\subsection{Convolution and localization}
Write a datum as $(Y,f,\chi)$, with $f:Y\to\Gm$ and $\chi$
a finite character of units. Write $*$ for taking products
with product map and external coefficients. An inverse sign
on a map will always mean replacing $f$ by $1/f$.
\begin{defn}
A datum \((Y,f,\chi)\) is \emph{admissible} when all its compactly
supported Kummer twists satisfy
\[
           \Mc(Y,\chi[f]^c)\in\cat
                   \qquad\text{for all }c\in\Q/\Z .
\]
\end{defn}
The product formula for \(M^c\) makes admissibility stable under
products, also after extending the coefficients.
All the simplex data below are admissible by the preceding Fermat
calculation. Write $\Km_c$ for $\Gm$ with its identity map and
$[t]^c$, and $\delta_b$ for a point mapping to $b$.

We first consider the compactly supported character motive of
the fibre over a transcendental \(x\in\C^\times\).
The transcendence restriction in this calculation merely keeps
the variable away from the algebraic exceptional values.
We will remove it on smooth projective varieties.
The following conventions describe operations which can be made
in the presence of any other admissible factors.
\begin{enumerate}
\item A factor $\Km_c$ times a fixed object of $\cat$ gives a
motive in $\cat$ on the fibre. Solve its coordinate using the product equation.
This leaves the other factors twisted by the inverse character
of their maps. The same holds for a power map on $\Gm$ with
any Kummer character, since its push along the power map splits
into the finitely many Kummer characters with the prescribed
multiple. This follows by taking a larger root cover.
\item Such pieces can be discarded or restored by localization.
We call them Kummer terms. More generally, a finite stratification
whose pieces have motives in $\cat$ gives a motive in $\cat$
for the whole fibre. If all pieces but one have motives in $\cat$,
membership of the whole in $\cat$ is equivalent to membership for
that piece, for a stratification by successive closed complements.
These statements use localization after base change to the actual
product equation.

\item A constant invertible Tate factor and a shift do not affect
the answer. Multiplication of the map by an algebraic constant
merely rescales the parameter. Twisting a factor by the character
of its map can be transferred, with the opposite exponent, to all
the other factors.
\end{enumerate}
We always use triangles or actual summands. In particular an
equality of classes in a Grothendieck group would not suffice
for these operations.

\section{Inverting products on simplices}
\label{c:ks:simplex}
For $\ell,a\in\Q/\Z$ let
\[
           K_{\ell,a}=(B,t,[t]^\ell[1-t]^{a-\ell}).
\]
Inverting the map interchanges the two subscripts with a change
of sign, up to a constant: $t\mapsto1/t$ gives $K_{-a,-\ell}$.

\begin{lem}\label{c:kl:factors}
Every convolution of these data has compact fibre motive in
$\cat$ at a transcendental parameter.
\end{lem}
\begin{proof}
Use induction on the number of factors, including the empty
product $\delta_1$. For disjoint end lists this follows from
Theorem~\ref{c:kt:schur} and localization, since all the boundary
character motives vanish. The projective root covering is
finite over the toric model. On each stratum with fixed inertia
a nontrivial character on that inertia gives zero, by the trivial
action on the reduced inverse image. If $\ell=a$ extend the
multiplicative line across one and subtract the point by
localization. The extended factor is a Kummer term.

For a match in different factors consider
$K_{\ell,c}*K_{c,a}$ over $w$, using $t$ and $w/t$ as the two
variables. At $w=1$ the result is a fixed three-point line
with character, which can be treated by induction on the
other factors. For $w\ne1$ put
\[
      y=\frac{t-w}{t(1-w)},\qquad t=\frac{w}{1-(1-w)y}.
\]
The coefficient becomes
\[
          [w]^\ell [1-w]^{a-\ell}
                   [y]^{a-c}[1-y]^{c-\ell}.
\]
The $y$-line is $\mathcal B$ with $y=1/(1-w)$ removed.

On the full product there is just one variable factor
$K_{\ell,a}$ and a fixed curve character. On the removed
section the coefficient reduces to $[w]^c$ up to a constant.
This last term on $\mathcal B$ is a Kummer term with one point removed.
Thus all parts are covered by induction and localization.
\end{proof}

For $m\ge1$ put
\[
  D_m(b)=
    \left(\sum_{i=1}^m v_i=1,\quad \prod_i v_i,\quad
                               \prod_i [v_i]^{b_i}\right)
   \qquad(v_i\in\Gm).
\]
Write $D_m=D_m(0)$ and $D_m(b)^\vee$ for the inverse product
map with \emph{opposite} coefficients. An extra twist by the
map just adds a common exponent.

\begin{lem}\label{c:kl:plain}
In Lemma~\ref{c:kl:factors} one can include any number of factors
$D_m,D_m^\vee$, also with twists by characters of their maps.
\end{lem}
\begin{proof}
Use the polynomial factorization in Terasoma's geometric construction
\cite{Terasoma}, as in the motivic multiplication formula of
Otsubo and Yamazaki \cite[\S7.2]{OY}.
For a primitive $m$-th root $\zeta$ set
\[
       m v_i=\prod_{j=1}^{m-1}(1-\zeta^i y_j).
\]
The sum condition is automatic. Conversely Fourier inversion
recovers a polynomial of degree at most $m-1$ with constant
term one, and its displayed factorization is unique up to
permutation, including zero $y_j$. Thus this is a finite
symmetric quotient, and
\[
                m^m \prod_i v_i=\prod_{j=1}^{m-1}(1-y_j^m).
\]

After taking the ordered cover, split the $j$-th factor under
$\mu_m$, putting $t=1-y_j^m$. The trivial part is the whole
multiplicative line and a nontrivial part has $t\ne1$, with
coefficient $[1-t]^{a_j}$, since inertia kills the point $y_j=0$.
This gives only Kummer terms and the preceding one-variable
factors. Inversion and twisting preserve the description.
Taking invariants on the fibre proves the claim.
\end{proof}

We give the precise cancellation needed to remove the characters
on individual simplex coordinates and later to expand arbitrary
exponents. Besides $D_m(b)$ use the signed two-variable simplex
\[
           E(b)=\left(v_1+v_2=1,\quad v_1/v_2,\quad
                                    [v_1]^{b_1}[v_2]^{b_2}\right)
                 \qquad(b_1+b_2\ne0).
\]
Its dual convention inverts the map and negates the exponents.
In the coordinate $t=-v_1/v_2$ this is a one-variable
$K_{b_1,-b_2}$ with a sign on its map.

\begin{lem}\label{c:kl:inv}
Let $A=D_m(b)$ or $E(b)$. In the fibre test of
Section~\ref{c:ks:dm}, with any admissible remaining data,
$A*A^\vee$ can be inserted or deleted without changing membership
in $\cat$.
\end{lem}
\begin{proof}
Write $\varepsilon_i$ for the signs of the exponents on the
map, all $+1$ or the pair $(1,-1)$. Put $r_i=v_i/w_i$, where
$v,w$ are the two simplex points. The resulting data have map
$\prod r_i^{\varepsilon_i}$ and character $\prod[r_i]^{b_i}$.
The remaining equations are just
\begin{equation}\label{c:ke:tworows}
                    \sum w_i=1,\qquad \sum r_i w_i=1.
\end{equation}

Assume $m\ge2$, the one-coordinate case being immediate.
First allow all $w_i$ to vanish individually. Every stratum
thereby added has an unused $r_i$ with exponent $1$ or $-1$
on the map. We check that what remains after isolating it is
admissible. On a fixed nonzero support of $w$ put $v_i=r_iw_i$
there. These are two ordinary open simplices with arbitrary
monomial coefficients, together with the other unused tori.
Their compactly supported Kummer twists are in \(\cat\) by the
Fermat calculation.
Thus only Kummer terms have been added.

Where the $r_i$ are not all equal, \eqref{c:ke:tworows} is an
affine bundle of rank $m-2$. Its base can be replaced by the
full torus modulo the equal-coordinate locus. The full torus
gives a Kummer term. When all $r_i=c$ the base term is a power
map $c\mapsto c^m$ for the ordinary simplex. In the signed
case it has constant map but the nontrivial free character
$[c]^{b_1+b_2}$ gives zero. These replacements work with the
remaining product equation since the affine bundle is over
the base of the map.

On the equal-coordinate locus the actual system
\eqref{c:ke:tworows} is empty unless $c=1$. At $1$ it gives
$\A^{m-1}$ with trivial coefficient and constant map one.
This is the single remaining piece, so localization in both
directions proves the lemma.
\end{proof}

\begin{prop}\label{c:kp:weighted}
Allow arbitrary products of $D_m(b)$ and their duals in
Lemma~\ref{c:kl:factors}. The conclusion still holds.
\end{prop}
\begin{proof}
Normalize $\sum b_i=0$ by subtracting a common exponent, recording
the twist by the product map. We use induction on the number of
simplex factors whose exponents are not all equal. First consider
an untwisted normalized factor $D_m(b)$. Insert $D_m^\vee*D_m$
by Lemma~\ref{c:kl:inv}. In $D_m(b)*D_m^\vee$ use $r_i=v_i/w_i$
as before. This time the coefficient is
$\prod[r_i]^{b_i}[w_i]^{b_i}$. It is homogeneous of degree zero
in the $w$'s. Thus \eqref{c:ke:tworows} on the torus of $w$ is
the projective hyperplane
\[
              \sum_i(r_i-1)w_i=0,\qquad [w]\in\PP^{m-1},
                          \qquad w_i\ne0
\]
with $\sum w_i=0$ deleted.

The deleted part is a Kummer term. It is described by
two projective open hyperplanes $[w],[v]$ of sum zero, with
$v_i=r_iw_i$ up to a common scalar. Normalizing a coordinate in
each, the remaining free scalar occurs with exponent $m$ in the
map. The Kummer twists of the other factors come from Fermat
varieties and their coordinate strata.

In the full hyperplane stratify by precisely which $r_i$ are one.
At each of the other indices change to the coordinate
$(r_i-1)w_i$. The coefficient separates into a fixed open
hyperplane coefficient and, for these other indices,
\[
                 \prod_i [r_i]^{b_i}[1-r_i]^{-b_i}.
\]
The hyperplane with some unused coordinates is a product of
an open projective hyperplane and tori, or a torus if the
equation disappears. If exactly one coefficient is nonzero
it is empty. The variable factors are $K_{b_i,0}$, so this
eliminates the chosen weighted simplex. A twist of the product
map can be handled by giving the inserted dual pair opposite
twists, so the first two factors carry the twist on their
ratio and the third is an ordinary simplex with a product
twist. Inverting the maps gives the dual case. Lemma~\ref{c:kl:plain}
starts the induction.
\end{proof}

\section{Expanding arbitrary exponents}\label{c:ks:expand}

Let $\gamma=(\gamma_i)$ be a nonzero integral vector of sum zero
and $b=(b_i)$ a list of finite characters of sum zero modulo one.
On the projective torus of $[z_i]$ put
\[
  H_\gamma(b)=
  \left(\sum_i z_i=0,\qquad \prod_i z_i^{\gamma_i},\qquad
                                      \prod_i[z_i]^{b_i}\right).
\]
Products of homogeneous characters are interpreted by normalizing
one coordinate, independently of the normalization. Negative
exponents and zero entries of $\gamma$ are allowed.

\begin{thm}\label{c:kt:expand}
At any transcendental parameter the compact character motive of
the fibre of $H_\gamma(b)$ belongs to $\cat$.
\end{thm}
\begin{proof}
If $\gamma_i=b_i=0$ eliminate that coordinate. The ambient torus
on the remaining coordinates with the same nonconstant monomial
map has fibres which are unions of tori with monomial coefficients.
From this torus we have deleted the corresponding sum-zero
hyperplane. Localization and induction remove all such indices.

First suppose $\gamma$ consists of equally many entries $+1$ and
$-1$. We allow arbitrary extra convolutions by the factors in
Proposition~\ref{c:kp:weighted}. Denote the two sets of variables by
$v,w$, changing sign in the latter so that $\sum v_i=\sum w_i$.
If the common sum is nonzero normalize it to one. The result is
a product of two simplices, one with the inverse map, with
monomial coefficients and a fixed sign on the total map. If
both sums vanish, normalize one coordinate separately on each side.
The free relative scalar occurs with nonzero exponent on the map.
The Kummer twists of the two projective hyperplanes come from
Fermat varieties and their coordinate strata. The free scale
therefore gives a Kummer term.

In general replace each index $i$ by a block indexed by $j$,
of size $|\gamma_i|$ with signs $\varepsilon_{ij}$ all equal
to its sign if $\gamma_i\ne0$, and of size two with signs
$(1,-1)$ if $\gamma_i=0$. Split $b_i$ arbitrarily as a sum
of $b_{ij}$. Let $A_i$ be the corresponding open sum-one
simplex, with map $\prod_j v_{ij}^{\varepsilon_{ij}}$
and coefficient $\prod_j[v_{ij}]^{b_{ij}}$. For a zero entry
the coefficient sum is nonzero, precisely the hypothesis for
the signed two-variable case of Lemma~\ref{c:kl:inv}.
Insert $\mathop{*}_i(A_i*A_i^\vee)$ in convolution with
$H_\gamma(b)$ using that lemma, with the natural inverted version
for a block of negative sign.

Now
\[
           H_\gamma(b)*\mathop{*}_i A_i
\]
is the open part of the expanded sum-zero hyperplane in the
coordinates $y_{ij}=z_i v_{ij}$ on which no block sum vanishes.
The inverse sends $y$ to $z_i=\sum_j y_{ij}$ and $v_{ij}=y_{ij}/z_i$.
Both the map and the character agree by the two sum conditions
on the block. The full expanded hyperplane, convolved with the
remaining $A_i^\vee$, is covered by the preceding case: signed
two-variable simplices are one-variable factors.

It remains to check the removed locus. Use intersections of the
closed block-sum conditions, with no inequalities on the other
sums. If just one block remains, the total equation forces its
sum also to vanish. Empty strata cause no problem. On a
nonempty intersection the equations split the coordinates into
disjoint groups, each of sum zero. There are at least two groups
since there are at least two indices. Normalize one coordinate
in each group. The resulting variables are projective open
hyperplanes and the independent relative scales. In particular
the scale of a specified vanishing block $i$ relative to a
different group is free. If $\gamma_i\ne0$ this gives a Kummer
term, as the scale has exponent $\gamma_i$. If $\gamma_i=0$
the free character $b_i$ on that scale is nontrivial, so the
term vanishes. The same argument applies with every remaining
dual factor attached. Localization for the finite union therefore
restores the open, and the inverse pairs can be deleted.
\end{proof}

\section{The complete projective variety}\label{c:ks:global}

\begin{prop}\label{c:kp:sparse}
Let $X\subset\PP^p$ be a smooth hypersurface with monomial exponent
vectors $m_1,\ldots,m_r$. If the rational vector space
\[
 \bigl\{\gamma\in\Q^r:\ \sum_i\gamma_i=0,
                            \ \sum_i\gamma_i m_i=0\bigr\}
\]
has dimension at most one, then $h(X)$ is Kimura finite-dimensional.
\end{prop}

\begin{proof}

Fix the supports and start with independent general nonzero
coefficients. In the case of one relation choose their primitive
relation monomial transcendental. Stratify the hypersurface by the coordinate torus orbits of projective space. The restriction to an orbit
uses a subset of the original monomials. The differences of
surviving exponents lie in the character lattice of the orbit,
so any relation among the survivors extends by zeros to a relation
among the original exponents. On a toric chart at the orbit
one translates the exponents by the same Cartier datum and keeps
those orthogonal to the cone of the orbit. An identically zero
section on the orbit gives the whole orbit, and a single nonzero
monomial gives the empty set.

For at least two terms split off any free torus factor by the
saturation of the differences of exponents. The map given by
the monomials with their coefficients to the projective torus
$[z_i]$ is then a finite isogeny followed by translation onto
its image. In case of independence the image is the projective
torus. In the remaining case it is the translate
\[
           \prod z_i^{\gamma_i}=x,\qquad
                   x=\prod a_i^{\gamma_i}
\]
for the primitive relation and the coefficients $a_i$. The equation
becomes $\sum z_i=0$. Finite characters of the isogeny may be
realized by roots of Laurent monomials on the image torus.
They extend to such characters of the ambient projective torus:
the character lattice of a connected subtorus is a quotient of
that of the ambient torus. Equivalently dominate the isogeny
by multiplication by a sufficiently divisible integer and extend
the root characters. Translation introduces only constants on a
fixed fibre.

Consequently the compact motive of each stratum belongs to $\cat$
by the Fermat calculation or Theorem~\ref{c:kt:expand}. Filtering
by orbit dimension proves this for the entire hypersurface.

At a smooth projective member Lemma~\ref{c:kl:pure} gives finite-dimensionality.

For a given smooth hypersurface, vary its nonzero coefficients along
an algebraic curve through their given values, keeping the support
fixed. If the relation space is one-dimensional, vary a coefficient
whose relation exponent is nonzero. Its primitive relation monomial
is then nonconstant. Restrict the curve to the smooth locus of the
family. Work at its geometric generic point. An embedding of a
field of definition into $\C$ sending the relation monomial to a
transcendental number gives the preceding calculation there. When
there is no relation the same calculation holds without a condition
on the coefficients.

The parity projectors and their
vanishing relations over $\C$ descend to the geometric generic
fibre by spreading over a finite type parameter scheme over that
algebraic closure and specializing at a closed point. Only finitely
many cycles and rational equivalences are involved. They are
therefore defined over a finite extension of the function field.
After normalization of the parameter curve in this extension, specialize
at a place over the given point. Chow specialization on the
smooth projective family preserves diagonals, compositions and
permutation graphs. It gives the parity projectors with the
same vanishing relations on the desired fibre.
\end{proof}

\begin{proof}[Proof of finite-dimensionality in Theorem~\ref{headline:a}]
For $\psi\ne0$ the displayed Dwork monomials have a one-dimensional
relation space generated by $(1,\ldots,1,-n)$. At $\psi=0$ the
Fermat monomials are affinely independent. Apply
Proposition~\ref{c:kp:sparse} in both cases.
\end{proof}

\subsection{Consequences}
In particular the primitive middle motive $P_X$ of a smooth
hypersurface of dimension $d$ as in Theorem~\ref{headline:a}
in projective space satisfies, for $b=\dim H^d_{\rm prim}(X)$,
\[
      \bigwedge^{b+1}P_X=0\quad(d\text{ even}),\qquad
      \Sym^{b+1}P_X=0\quad(d\text{ odd}).
\]
Subtract the usual ambient projectors. These Schur objects
are finite-dimensional summands of tensor powers and have zero
realization. Kimura nilpotence applied to their identities gives
the stated vanishings. The same argument applies to a pure-degree
summand cut out by any Chow projector on the varieties of
Theorem~\ref{headline:a}.

In the same range, inverse comparisons of summands given modulo
homological equivalence by algebraic cycles can be made inverse
modulo rational equivalence, provided the summands are specified
by Chow projectors. For if both composites differ from identity
by homologically trivial endomorphisms, the composites have finite
geometric-series inverses. This does not lift a Hodge isomorphism
for which no algebraic cycle has yet been constructed.

\section{Zero-cycles on the Dwork pencil and its mirror}
\label{c:ks:zero}
Put $d=n-2$ and $s=n-1$.

\subsection{The invariant projector}
Write $P_{n,\psi}$ for the invariant primitive Chow motive, $p_{n,\psi}$
for its projector, and $V_{n,\psi}$ for its Betti realization. The
projector $p_{n,\psi}$ is the average over $G_n$ less the ambient projectors.
The ambient projectors are the complementary products of
hyperplane powers divided by $n$. The realization $V_{n,\psi}$
has dimension $s=n-1$, concentrated in degree $d$.
On the Fermat fibre the invariant primitive residue
monomials are those with the $n$ shifted exponents in
$\{1,\ldots,n-1\}$ all equal, by the diagonal character condition.
Use deformation invariance for the rank.

Put $t=\psi^{-n}$ and $\boldsymbol\sigma=(1/n,\ldots,(n-1)/n)$.
The following comparison takes place in contravariant Chow motives
with cyclotomic coefficients.

\begin{prop}\label{c:kp:invariant-comparison}
For every smooth member with $\psi\ne0$, one has
\begin{equation}\label{c:ke:invariant-comparison}
                P_{n,\psi}\simeq M_{0^{s},\boldsymbol\sigma}(t).
\end{equation}
\end{prop}

\begin{proof}

On the nonzero-coordinate torus the quotient has coordinates
$v_j=x_j^n/(n\psi\prod x_i)$ satisfying
$\sum v_j=1$ and $\prod v_j=t/n^n$.
Let $f(T)$ be the polynomial of degree at most $s$ with
$f(\zeta^{j-1})=nv_j$ for $1\le j\le n$, where $\zeta$ is a
primitive $n$-th root. Its constant coefficient is $\sum_j v_j=1$,
so on ordering the roots we have
\[
 f(T)=\prod_{i=1}^{s}(1-y_iT),\qquad
 \prod_{i=1}^{s}(1-y_i^n)=\prod_{j=1}^{n}f(\zeta^{j-1})=t.
\]
In the character model the product coordinates are $u_i=1-y_i^n$.
This is the interpolation of Lemma~\ref{c:kl:plain}.
Let $V'$ be the open of the quotient where the interpolating
polynomial of degree at most $s$ has degree $s$. Its constant
term is one, so all $y_i$ are nonzero and the product condition
excludes $y_i^n=1$. The inverse image $U'$ in $X_{n,\psi}$ is a
$G_n$-torsor. The open model $Z$ of \eqref{c:ke:product}, with
coordinates $y_i$ and $n$-th roots of $u_i$, is finite flat
over $V'$. The ordered roots map is the symmetric
quotient, flat by smoothness of both sides and equality of
dimensions, followed on the covering side by the finite
\'etale extraction of the additional roots. Over the distinct-root
open this is a torsor under $A=\mu_n^s\rtimes\mathfrak S_s$,
with $\mu_n^s$ acting on the additional roots.

Let $\Gamma$ be the closure of $U'\times_{V'}Z$ in the product
of $X_{n,\psi}$ with the projective character model. For the
indicated character projector $e$ the composite
$e\Gamma p_{n,\psi}\,{}^t\Gamma e$ restricts on the two open ends to
\[
                 |G_n|\, e\Big(\sum_{a\in A}\Gamma_a\Big)e
                          = |G_n|\,n^s e .
\]
$\Gamma$ is already closed over $Z$ by finiteness.
The ambient projectors have representatives supported on
coordinate hyperplanes on at least one side, while $G_n$ fixes
the incidence. Pushing through the torsor contributes $|G_n|$.
The remaining fibre product over $V'$ has the asserted graph
cycle by flatness, even at repeated roots. Every nonidentity
permutation changes the character on the $y_i$, whose exponents
are pairwise distinct. Translations on the additional roots
act trivially after projection. Universal restriction on both
ends proves the equality in the projective Chow group.

Thus $M_{0^{s},\boldsymbol\sigma}(t)$ is a retract of $P_{n,\psi}$. The complementary
idempotent has zero realization by equality of ranks. It is
zero by Theorem~\ref{headline:a} and Kimura nilpotence.
\end{proof}

\subsection{Support of the exterior projectors}

Let \(c_k=\binom{k}{2}\). The alternating projector on the Betti
tensor power is realized by the Chow correspondence
\[
 \Pi_{k,\psi}=\frac{1}{k!}\sum_{w\in\mathfrak S_k}
       \operatorname{sgn}(w)^{d+1}\Gamma_w\circ p_{n,\psi}^{\otimes k},
\]
where \(\Gamma_w\) denotes the graph of the permutation of the
factors. The exponent accounts for the sign of a switch of two
classes of degree \(d\).

\begin{prop}\label{c:kp:flagsupport}
For every smooth parameter \(\psi\) and \(1\le k\le s\), the class
\(\Pi_{k,\psi}\) is represented, with rational coefficients, by a
cycle whose target projection has codimension at least \(c_k\).
Consequently \(\bigwedge^k V_{n,\psi}\) has geometric coniveau
\(c_k\) and Hodge level \(k(s-k)\).
\end{prop}

\begin{proof}
For \(\psi\ne0\), invert the coordinates of the convolution for
\(P_{n,\psi}\) to place the constant list at infinity. By
Theorem~\ref{c:kt:short} the projector factors, over a splitting
field of coefficients, through \(h(Y_k)\otimes\LL^{c_k}\), with
\(Y_k\) smooth projective of dimension \(b=k(s-k)=kd-2c_k\).
The arrow to \(h(X_{n,\psi}^k)\) is represented by a cycle of
codimension \(b+c_k\) on \(Y_k\times X_{n,\psi}^k\). Its image
under the projection to the target has dimension at most
\(kd-c_k\). Refined intersection in the composition of
correspondences preserves the target support. Applying a
\(\Q\)-linear trace on the coefficients, normalized on \(1\),
keeps this support and gives a rational representative for the
rational class \(\Pi_{k,\psi}\).

The formula for \(\Pi_{k,\psi}\) defines a relative correspondence
on the smooth pencil, including the Fermat fibre. At the geometric
generic point its equality with the supported representative
is defined over a finite extension of the parameter function
field, as in Section~\ref{c:ks:global}. Close the support above
\(\psi=0\) over a trait in the normalization of the parameter curve.
The closures of its generic components are flat over the trait.
They are projective, so their special fibres still have dimension
at most \(kd-c_k\). Specialization of the cycle equality in the
smooth projective product preserves this bound on target support.

The first Hodge indices of \(V_{n,\psi}\) are \(0,1,\ldots,s-1\),
each once, by the invariant residue basis of the Fermat fibre
and constancy of Hodge numbers. On the \(k\)-th exterior power,
the smallest index is \(0+\cdots+(k-1)=c_k\) and the difference
between the largest and smallest is \(k(s-k)\). Cohomology supported
in codimension \(c\) has both Hodge indices at least \(c\), by
purity and the Gysin map. Thus the geometric coniveau cannot exceed
\(c_k\), which proves the equality.
\end{proof}

The top exterior line has an algebraic generator on each smooth
fibre. In this case \(c_s=sd/2\), and cohomology in \(H^{2c_s}\)
with support of codimension at least \(c_s\) is spanned by the
classes of the codimension-\(c_s\) components of the support.

\begin{proof}[Proof of Theorem~\ref{headline:b}]
For any smooth Dwork member, the average over \(G_n\) acts as
the identity on \(\CH_0(X_{n,\psi})_{\Q}\) by
Chatzistamatiou \cite[Lemma~2.2]{Chatz}. The ambient projectors act
through the degree map on zero-cycles. Thus \(p_{n,\psi}\) fixes
every degree-zero class. Proposition~\ref{c:kp:flagsupport} with
\(k=2\) gives a representative of \(\Pi_{2,\psi}\) with proper
target support. The primitive invariant projector is self-transpose,
and \(w\mapsto w^{-1}\) preserves the signs in \(\Pi_{2,\psi}\).
Transposition therefore gives a representative with proper source
support. By the moving lemma, its action on zero-cycles on
\(X_{n,\psi}^2\) vanishes. Applying it to \(a\times b\) gives the
relation over \(\Q\).

Finally for a smooth projective model of the quotient the
rational quotient map from $X_{n,\psi}$ is dominant and generically
finite. Its graph gives a surjection on rational zero-cycles
of degree zero by moving to the finite open and taking normalized
lifts. The product graph commutes with interchange, proving the
rational assertion.

For integral degree-zero $a$ and $b$, the difference
$a\times b-(-1)^d b\times a$ is torsion by the rational statement.
The Albanese variety of $X^2$ is the product of those of its
factors. Both projections send the difference to zero, since
pushing a product to one factor multiplies its cycle by the
degree of the other. The difference therefore has zero Albanese
image, so it vanishes by Roitman's theorem \cite{Roitman}.
\end{proof}

\begin{cor}\label{c:kc:nonab}
For $d\ge3$ a very general Dwork hypersurface has a
finite-dimensional Chow motive whose realization is not in the
tensor category of rational Hodge structures generated by the
cohomology of abelian varieties.
\end{cor}
\begin{proof}
Put $V=V_{n,\psi}$. The connected algebraic
monodromy group is $\Sp(V)$ for odd $d$ and $\SO(V)$ for
even $d$, by Katz \cite[Theorem~8.6]{Katz}. Passing between
the power parameter and the Dwork parameter does not change
this connected group. Lemma~\ref{lem:very-general-monodromy}
places it inside the Mumford--Tate group at a very general point.

The invariant primitive lines of types $(d,0)$ and $(d-1,1)$
exist by the Fermat residue calculation, using the constant
and the product monomials in the Jacobian ring. Their dimensions
are constant on the family. For odd $d$ the Lie algebra
$\Sym^2 V(d)$ therefore contains type $(d,-d)$, and for even
$d$ the Lie algebra $(\bigwedge^2 V)(d)$ contains type
$(d-1,1-d)$. In contrast the Mumford--Tate Lie algebra of a
Hodge structure generated by abelian varieties is a quotient
of that for a sum of first cohomologies and Tate structures.
The latter embeds in the sum of their endomorphism spaces and
has Hodge indices only $-1,0,1$. This proves the assertion,
in view of Theorem~\ref{headline:a}.
\end{proof}
\part{Hodge classes and their supports}
\section{Hodge classes on powers of the quintic}\label{q:section}

In this section write \(X_\psi=X_{5,\psi}\) and \(V=V_{5,\psi}\).
The middle cohomology of \(X_\psi\) is the sum of \(V\) of rank
four and a non-invariant part of rank \(200\). We prove the two
Hodge conjectures on powers of the original threefold.

\paragraph{The rank-four period.}
Use the parameter \(t=\psi^{-5}\). The holomorphic period at
\(t=0\), normalized to take value one, is
\[
 \varpi_0(t)=\sum_{m\geq0}\frac{(5m)!}{(m!)^5}\left(\frac{t}{5^5}\right)^m,
 \qquad
 \left(\theta^4-t\prod_{j=1}^{4}\left(\theta+\frac j5\right)\right)\varpi_0=0,
 \quad \theta=t\frac{d}{dt}.
\]
In the torus expansion of the residue integral, the constant term
of a power of \((x_1^5+\cdots+x_5^5)/(x_1\cdots x_5)\) requires
selecting each monomial the same number of times. This gives the
series, and the ratio of successive coefficients gives the
differential equation \cite[\S3]{COGP}. Its endpoint exponents are
the lists \(0^4\) and \((1/5,2/5,3/5,4/5)\) used below for \(V\).
The monodromy is maximally unipotent at \(0\), has a single
Picard--Lefschetz transvection at \(1\), and has finite order at
\(\infty\) on this parameter line \cite[Theorems~8.4 and 8.6]{Katz}.
The point \(t=\infty\) corresponds to the smooth Fermat fibre on
the \(\psi\)-line.

The degeneration at \(t=1\) distinguishes the quotient from
the original quintic. For \(\psi^5=1\) the singular points have
all coordinates nonzero. After setting \(x_5=1\), they satisfy
\(x_i^5=1\) and \(x_1x_2x_3x_4=\psi^{-1}\). Thus there are
\(125\) points, one free orbit of \(G_5\). In logarithmic coordinates
the Hessian of the defining equation, up to scale, is \(25I-5J\),
where \(J\) is the four-by-four all-ones matrix. It is nondegenerate,
so these points are ordinary double points. The rank-four system
records the vanishing cycle of the single node in the quotient torus
\cite[\S12]{CORV}. The proof of the theorem uses the invariant
system together with the other character spaces of \(X_\psi\).

\begin{thm}\label{q:powers}
At a very general parameter \(\psi\), the rational Hodge conjecture
and the generalized Hodge conjecture hold on every power of \(X_\psi\).
They also hold on products at finitely many independent very general
parameters, with repetitions at each parameter. The same conclusions
hold with the toroidal mirror models \(Y_{5,\psi}\) included at
the corresponding parameters. The proof uses no general Hodge theorem
for CM abelian varieties.
\end{thm}

\subsection{The four curve systems}\label{q:four}
Use \(K=\Q(\zeta_5)\) for the action of the product-one diagonal group
modulo scalars. Write a character as \(b=(b_1,\ldots,b_5)\) in
\((\Z/5)^5\) of sum zero, modulo common translation. Let \(V_b\) be
its part in middle cohomology. The rank of \(V_b\) is
\[
                        5-\#\{b_1,\ldots,b_5\}.
\]
On the Fermat fibre the primitive residue basis of that character
is indexed by all common translates of \(b\) with no zero entry.
Each entry present forbids one translate. Smoothness preserves the rank.

Two distinct entries are impossible. After translation one would have
\(i\) copies of a single nonzero residue \(a\), with \(1\le i\le4\),
contradicting \(ia=0\) modulo five. Four distinct entries are also
impossible, since the duplicated and missing residues would have to
agree. Thus the nontrivial characters of positive rank have rank two.
Translate the two missing residues to a pair \(S=(c,-c)\) with
\(c\in\{1,2\}\). The present residues are now \(0,a,-a\), where
\(\{\pm a,\pm c\}=(\Z/5)\setminus\{0\}\). Deleting one of each
present residue leaves a pair \(R\) of sum zero. The possibilities
are \(R=(0,0)\), with \(20\) permutations of \(b\), and
\(R=(a,-a)\), with \(30\) permutations of \(b\), for each \(c\).
These counts give \(100\) rank-two spaces. The \(24\) characters
with five distinct entries have rank zero.

Write \(\mathcal J(A)\) for the Jacobi line of an exponent list
\(A\) whose entries sum to zero. This is the corresponding
one-dimensional coordinate eigenspace of a Fermat hypersurface,
twisted by \((-1)\). In a family it gives a constant line, meaning a
fixed Hodge structure tensored with the constant local system.
A pair of inverse exponents contributes a
Tate line by the join comparison of Appendix~\ref{r:sec:mellin}.
For the four choices above, the comparison
\eqref{r:eq:hglowconstant}, with \(t=\psi^{-5}\) and all residues
divided by five, allows the matching of \(R,S\) for which the
two differences are opposite. The constant factor is then
\[
           \mathcal J\big((1/2)^4,g,-g\big)(2)\simeq K(-1).
\]
Here \(g\) is a nonzero difference in \(\tfrac15\Z/\Z\). This
isomorphism is induced by correspondences, by deleting three
opposite pairs in the Fermat join formula. Thus each character
space is the Tate twist \(U_{R,S}(-1)\), up to a finite parameter
character. The underlying rank-two Hodge structure \(U_{R,S}\)
comes from a smooth projective curve by Lemma~\ref{r:lem:hgopen}.
In fact, writing \(R=(a,-a)\) with \(a=0\) allowed and
eliminating the second coordinate gives the curve
\[
        w^5=u^{a+c}(1-u)^{c-a}(u-t)^{a-c},
\]
up to a parameter character. Here the exponents are represented
by integers modulo five. The four branch points are \(0,1,t,\infty\),
and their exponents are all nonzero. Its smooth completion has genus
four by Riemann--Hurwitz. Each nontrivial character has degree-one
cohomology of rank two.

The change of variable \(x=1/u\) sends the branch points to
\(0,1,t^{-1},\infty\) with exponents
\((-a-c,c-a,a-c,a+c)\). For \((a,c)=(0,3)\) and \((2,1)\),
viewed modulo five, these are \((2,3,2,3)\) and \((2,4,1,3)\).
They are the two curve models in Pineda Montoya's independent
comparison by relative lines \cite[Proposition 1.2]{PinedaZero}.
Changing the generator of the fifth-root character supplies the
other rows of the calculation.

The finite parameter characters can be trivialized after a finite
cover and yield algebraic identifications fibrewise. Coordinate
permutations compare all representatives of a given row. These
are graph correspondences on the original projective threefold.
The comparison for \(V\) is the rank-four model of
Proposition~\ref{c:kp:invariant-comparison}, with endpoint lists \(0^4\) and
\((1/5,2/5,3/5,4/5)\).

\subsection{Joint monodromy and algebraic tensors}\label{q:joint}
Each rank-two model has connected group \(\mathrm{SL}_2\).
The two disjoint end lists give irreducibility,
and local monodromy at \(1\) is a nonidentity transvection
because the two sums of exponents agree. Its determinant is
trivial on the \(t\)-line. A connected proper reductive subgroup
of \(\mathrm{SL}_2\) cannot contain this transvection. Here
reductivity follows from full irreducibility, since the fixed
space of a nontrivial connected unipotent radical would be
nonzero and stable under full monodromy. For \(V\) the connected
group is \(\mathrm{Sp}_4\) by the companion-matrix criterion
of Beukers and Heckman \cite[Theorem 6.5]{BH}. The lists are
inverse-stable and disjoint, and the full Jordan block at
zero rules out imprimitivity and finite monodromy. A positive
power of that block remains a single block, whereas a power
fixing an imprimitivity decomposition has more than one.

The four \(\mathrm{SL}_2\) factors are independent. If two
simple factors were diagonally identified in the connected
joint group, normality would intertwine the adjoint actions of
full monodromy on them, hence would identify the projective
rank-two systems. At \(0\) their projective inertias distinguish
the double-zero lists from the lists with distinct entries.
Within either case the projective eigenvalue ratios at
\(\infty\) are the two disjoint inverse pairs
\(\{\zeta_5^{2c},\zeta_5^{-2c}\}\), with \(c=1,2\).
Thus the Lie algebra of the connected joint group is the
direct sum. The simple Lie algebra of \(\mathrm{Sp}_4\)
cannot be identified with any of the rank-two Lie algebras.
These tests can be done on the \(t\)-line, since the connected
algebraic closure is unchanged by the common finite pullback
\(t=\psi^{-5}\) and the finite parameter characters. Independent
parameter lines give direct products of these connected groups.

In each curve system \(U_{R,S}\) the two Hodge types are
\((1,0)\) and \((0,1)\), each with multiplicity one. On the
original threefold the only holomorphic three-form is fixed by
the diagonal group, so the two indices on \(V_b\) must lie in
\(\{1,2\}\). More precisely, for a centred character \(-b\)
has the same multiset of entries as \(b\) and is realized by a
coordinate permutation. Hodge conjugation exchanges the two
characters, proving the asserted multiplicities before untwisting.
It follows that the alternating line of \(U_{R,S}^{\otimes2}\)
is of type \((1,1)\) at each coefficient embedding. It and its
dual have algebraic generators by the Lefschetz theorem on a
product of the two curves. The cup pairing and inverse pairing
on \(V\) are given by the projected diagonal. In particular these
forms, the comparisons among repetitions, and the ambient
Tate summands are all algebraic.

The first fundamental theorem for symplectic groups now applies
to the direct product. Its invariants are generated by the
pairings, inverse pairings and permutations, with the graphs just
described to identify repetitions. The Hodge circle lies in
this product because it preserves those forms and the comparisons
among repetitions. By Lemma~\ref{lem:very-general-monodromy},
at very general parameters all rational Hodge tensors in the powers
are invariant under connected monodromy. They belong to the span
of the tensors already represented by cycles.

\subsection{Sources for geometric coniveau}\label{q:coniveau}
For geometric coniveau and level, use Definition~\ref{def:coniveau}.
A correspondence from degree \(b\) of a smooth projective \(b\)-fold
into degree \(j\) projects to a subset of codimension at least
\((j-b)/2\). Its cycle codimension is \((j+b)/2\).
Subtracting the source dimension gives the stated lower bound.
Composing correspondences with the appropriate twists preserves
the estimate, and external product adds the source dimensions.

The two fundamental highest weights of \(\mathrm{Sp}_4\)
are realized by \(V\) and the primitive exterior square
\(\bigwedge^2_0 V\). Their levels are \(3\) and \(4\), since the
Hodge circle acts on \(V\) with exponents \(3,1,-1,-3\). Use \(X_\psi\)
as source for \(V\), and Theorem~\ref{c:kt:short} for the exterior
square, with \(s=4\), \(k=2\). The source there has dimension
\(2(4-2)=4\) and the correspondence reads \(H^4(Y_2)(-1)\to
\bigwedge^2 V\). The endpoint list that is constant gives Tate
comparison lines in this application. Inverse pairings project
off the scalar in \(\bigwedge^2 V\). For \(\mathrm{SL}_2\)
use the character curve for each standard representation.
Its level is one.

The Hodge types of \(\bigwedge^2_0 V\) are
\((5,1),(4,2),(3,3),(2,4),(1,5)\), each once. Its \((5,1)\)
piece makes codimension one the greatest possible support
codimension in the square. Proposition~\ref{c:kp:flagsupport}
gives such a support at every smooth parameter, including the
Fermat point. The same comparison gives this support on the
specified toroidal mirror at nonzero smooth parameters. This
is the rank-five coniveau problem of \cite{PinedaZero}. The
determinant of \(V\) comes from squaring its polarization. The
four-dimensional flag source above gives the primitive exterior
square and its support.

Every dominant highest weight in tensor powers is a
nonnegative sum of the indicated fundamental weights. For
each sum use the product of the corresponding sources.
The Hodge cocharacter is the complexification of the action of the
Hodge circle. It acts on type \((p,q)\) by the character of exponent
\(p-q\). In the Weyl chamber containing this cocharacter, the top
weight of the Cartan component of that product attains the sum
of the individual levels. The opposite weight does as well
with the opposite sign. Its source dimension is therefore
exactly its level. All equivariant maps from these products
into the target tensor words are spanned by the algebraic
tensors used for the ordinary conjecture, applied now to
the Hom spaces. They are Hodge morphisms after the degree
shift, since the Hodge circle lies in the product group.
Complete reducibility gives sources for all copies of each
constituent.

Finally let \(N\) be a rational sub-Hodge structure of degree \(j\)
and level at most \(j-2c\). Lemma~\ref{lem:very-general-monodromy}
makes \(N\) stable under connected monodromy. Every constituent in which
it has nonzero projection has level at most \(j-2c\), by the
Hodge-circle calculation. The preceding correspondences give a
finite union of supports of codimension at least \(c\).
Adjoining any ambient Tate factors raises codimension by their
Tate twists. Proposition~\ref{r:prop:dworkmirror} identifies the
varying part on \(Y_{5,\psi}\) with \(V\) and supplies the Tate
complement. The same proof applies to mixed products that include
these mirrors. Scalar extension to \(K\) in these arguments
does not change the rational assertion: for cycles take rational
coefficient components, and for supports take the union of the
supports of all the correspondences used over \(K\).

\section{Hypergeometric systems from Kummer coverings}
\label{r:sec:hgconverse}

Write $R=(\rho_i)_{i=1}^s$, $S=(\sigma_i)_{i=1}^s$ for disjoint
multisets in $\Q/\Z$, with $s\ge1$. On
\[
          u_1\cdots u_s=t,\quad u_j\in\Gm-\{1\},\quad
                    t\in\mathcal B
\]
take the coefficient
\[
                  \bigotimes_i[u_i]^{\rho_i}
                                  [u_i-1]^{\sigma_i-\rho_i}.
\]
Denote its degree $s-1$ cohomology by $E_{R,S}(t)$. The pairing
of the two lists fixes the geometric presentation. The \emph{end lists}
$R$ and $S$ record the exponents of $T_0$ and $T_\infty^{-1}$, with
multiplicities. A spectrum refers to the
corresponding eigenvalues $\exp(2\pi i a)$. The Kummer coefficients
use the convention of the introduction. Replacing $1-u$ by $u-1$
amounts to changing a root of a constant. Set
$\boldsymbol{\eta}=(\rho_i-\sigma_i)_{i=1}^s$.

\begin{lem}\label{r:lem:hgopen}
For this character the map from compactly supported to ordinary
cohomology is an isomorphism. The cohomology is concentrated in
degree $s-1$, has dimension $s$, and is realized by the character
projector on the corresponding projective root model. The two end lists of
the irreducible system $E_{R,S}$ are $R,S$, with one block per
distinct exponent, and $T_1-1$ has rank one.
\end{lem}

We call the character cohomology \emph{clean} when the map
from compactly supported to ordinary cohomology is an isomorphism.

\begin{proof}
Resolve the product map toroidally, using a fan on its kernel
whose rays over a mixed zero and pole are the differences of
two distinct coordinate vectors. Such a subdivision in each
sign chamber is the staircase triangulation of a product of
simplices. A nonnegative vector on each side with the
same total is written uniquely by matching the first available
units in the two ordered lists, passing to the next index when
one entry runs out. Partial sums give integral coordinates on
each cone, so the triangulations are regular in the lattice sense
and are compatible on faces. They are coherent by using the
successive order of the partial sums, or the convex function
given by the sum of absolute differences of these sums.
These charts meet the coordinate sections $u_i=1$ transversally
since a free equality there fixes an independent coordinate,
unless all coordinates are fixed, which would give $t=1$.

The coefficient on a mixed ray has exponent $\rho_i-\sigma_j$
and at $u_i=1$ it has exponent $\sigma_i-\rho_i$. None vanishes.
The product of punctured discs calculation gives clean comparison.
On the resolved root cover the inertia acting through the local
torus acts trivially on the cohomology above its stratum, since
it acts by translations on the toric orbits. This also follows
by a filtration by the orbits and finite descent from charts.
Thus the character projector on the proper model gives exactly
the open character. Affine vanishing and duality give concentration,
and inclusion and exclusion of the $s$ sections in the product
torus gives Euler characteristic $(-1)^{s-1}s$.

For the local systems start with one factor. When the preceding
product is $x$, the last factor contributes
\[
           [t]^{\rho_s}[x]^{-\sigma_s}
                                  [x-t]^{\sigma_s-\rho_s}
\]
up to a constant. This is additive middle convolution after the
twist $[x]^{-\sigma_s}$, followed by $[t]^{\rho_s}$. To verify the middle
extension at the previous value one, use the same toric charts
for the relative product over $\Gm$. In the graph over this base
all the indicated boundary characters are nontrivial, including
at the crossing of the sections $u_i=1$. The shifted direct
image is perverse by affineness and clean comparison, and
semisimple by the proper decomposition theorem on the finite
character cover. For two or more factors there is no punctual
summand at one. Integrating last over $x$ would require
degree two compact cohomology of the middle system on the
$x$-line twisted by the displayed factor. It vanishes by the
absence of coinvariants at zero, even at $t=1$. For the initial
factor the nontrivial character at one gives extension by zero.
This proves the assertion inductively. In the convolution at
$t\in \mathcal B$, both zero and infinity have no invariant coefficient,
again by disjointness.

By the Jordan form rule for middle convolution
\cite[Proposition~1.2.1]{DR}, at zero a block of exponent $\rho_s$ in
the previous list grows by one or a new such block enters.
At infinity the same happens for $\sigma_s$ in the inverse
convention. The remaining blocks retain their exponents and
lengths. At one there is still a rank-one difference, with
exceptional eigenvalue $\exp(2\pi i\sum_i(\sigma_i-\rho_i))$.
Irreducibility also follows directly. With suitable paths the
matrices at zero and inverse infinity differ by rank one.
A common invariant subspace is contained in the kernel of this
difference or contains its image, giving common spectra on the
subspace or the quotient if the subspace is proper and nonzero.
\end{proof}

Let $V$ be a finite local system on an open subset of $\Gm$.
Write $T_b$ for positive local monodromy at a finite puncture
$b\in\Gm$. Let $I(V)$ be the multiset of nonzero inertia
exponents at these punctures, and set
\[
 \delta(V)=|I(V)|=\sum_b\rk(T_b-1),\qquad
 C(V)=\prod_b b^{\rk(T_b-1)}.
\]
In the product of $\delta(V)$ copies of the finite cover carrying
the coefficients, the top alternation of the local vanishing-cycle
factors defines the projected summand $\widetilde L_{\det V}$ of
Section~\ref{r:sec:ends}. Put $T_V(t)=\widetilde L_{\det V}(C(V)t)$ in the
comparison without a suspension (Proposition~\ref{r:prop:endformula-nosusp}).
A suspension is an extra cyclic factor of the product map with a
chosen nontrivial character. Here the fibre has dimension $\delta(V)-1$.
A Kummer summand becomes constant on a power cover of $\Gm$.
The non-Kummer part is the sum of the remaining irreducible constituents
in the semisimple projective cohomology.
In $\mathcal J(I(V),\boldsymbol{\eta})$ we concatenate the two lists to form one
Jacobi line. By Lemma~\ref{r:lem:hgopen},
the product on the right of \eqref{r:eq:endformula-nosusp} is entirely
non-Kummer. To compare compactifications, remove the
sections $u_i=1$ on the word model. Their nontrivial inertia
makes this harmless. The graph of the identity over the
common root open and its transpose give inverse maps after
projection, since their restrictions are the identity and
the boundary kernels are removed. Thus for $s>0$ the comparison reads
\begin{equation}\label{r:eq:unsuspended}
             T_V(t)\simeq E_{R,S}(t)\otimes
                                      \mathcal J(I(V),\boldsymbol{\eta})(s).
\end{equation}
The notation for $T_V$ concerns regular fibres of its product
presentation. Over further regular points of an alternative smooth
model the correspondence may be specialized by closure.
The Hodge structure on $T_V$ has weight $\delta(V)-1$ and rank $s$.
In particular the number of unpaired eigenvalues can exceed the
number of factors by an arbitrary amount.

\begin{thm}\label{r:thm:hgfinite}
Suppose the monodromy of $E_{R,S}$ is finite. Let $A_{\mathrm{fin}}(t)$
be the corresponding Artin fibre, obtained from the finite cover
of $\mathcal B$ trivializing its monodromy, and put
$\theta=\sum(\sigma_i-\rho_i)$. Then $\theta\ne0$ and there
are relative algebraic correspondences giving
\[
           E_{R,S}(t)\simeq
                   A_{\mathrm{fin}}(t)\otimes\mathcal J(-\theta,-\boldsymbol{\eta})(1).
\]
In particular the constant factor is the middle character of
a projective Fermat variety of dimension $s-1$.
\end{thm}
\begin{proof}
Apply the comparison to $A_{\mathrm{fin}}$ in \eqref{r:eq:unsuspended}.
Finite inertia is semisimple, so a rank-one difference at one
has nontrivial exceptional eigenvalue. The only interior
singularity has defect one. Hence $\delta(A_{\mathrm{fin}})=1$,
$I(A_{\mathrm{fin}})=(\theta)$, and $C(A_{\mathrm{fin}})=1$.
The end lists are disjoint. In one factor the left
hand side is the prescribed Artin summand on the points of the
cover itself. Move the constant line to the other side by
duality, using $\mathcal J(A)^\vee=\mathcal J(-A)(|A|)$.
\end{proof}

The finite covering gives the Artin source for the correspondence.

\begin{cor}\label{r:cor:hgcompare}
Suppose $V$ and $V'$ have nonempty residual lists agreeing up
to a common translation in $\Q/\Z$, with respective defect
counts $\delta(V),\delta(V')$. Then, at corresponding parameters,
\[
 T_V(t)\simeq T_{V'}(t)\otimes
              \mathcal J(I(V),-I(V'))(\delta(V'))
\]
up to a rank-one finite scalar character in the parameter.
If both interior lists are stable under negation, the extra
factor at each fibre is the Tate line of weight $\delta(V)-\delta(V')$.
\end{cor}
\begin{proof}
Pair the entries in the same order. Translation by $\lambda$
changes the fibre coefficient by $[\prod u_i]^{\lambda}$.
After the base root this isomorphism is given by multiplication
of Kummer coordinates. The two lists $\boldsymbol{\eta}$ agree. In the product
of one constant line in \eqref{r:eq:unsuspended} with the dual
of the other, the lists $\boldsymbol{\eta},-\boldsymbol{\eta}$ cancel by the inverse-pair
and join formulas. This gives the stated twist. If both
interior lists are stable under negation, all entries of the
remaining joint list pair. Its sum is zero, so the
number of entries $1/2$ is even.
\end{proof}

When $R,S$ are stable under negation and $I(V)$ is as well,
the finite-monodromy case of $T_V(t)$ thus has an algebraic
basis at \emph{every} regular fibre. To see it, use $A_{\mathrm{fin}}$ from
Theorem~\ref{r:thm:hgfinite} in place of $V'$ in the corollary.
Its single interior exponent must be $1/2$. This cancellation
is useful even for rational parameters. The Fermat line
for a chosen ordering in Theorem~\ref{r:thm:hgfinite} need not
itself be Tate.
\section{Rational hypergeometric motives as symmetric products}
\label{r:sec:hggamma}

Let $\gamma=(\gamma_1,\ldots,\gamma_{d_\gamma+3})$ be a list of
nonzero integers of sum zero, with $d_\gamma\ge0$. The integer
$d_\gamma$ is the dimension of the hypergeometric fibre below.
We call $\gamma$ \emph{primitive} when the entries have greatest
common divisor one and \emph{reduced} when no two sum to zero.
First assume both conditions. Set
\[
 R-S=\sum_i\operatorname{sgn}(\gamma_i)
                      \sum_{|\gamma_i|\alpha=0}\mathbf e_\alpha
       \quad\text{in }\Z[\Q/\Z],
\]
where $\mathbf e_\alpha$ is the formal basis element indexed by $\alpha$,
and $R,S$ are the disjoint positive and negative lists, of
common size $s$. They are nonempty by uniqueness of the exponents
in the factorization into powers of $1-X^n$ (compare the lowest
nonzero terms). Conversely every pair of disjoint equal-length
Galois-stable lists is obtained this way if one allows a common
divisor of the entries. Factor the reciprocal cyclotomic polynomials
into these powers by M\"obius inversion. The equality of degrees
gives the zero sum.

Use the open model
\begin{equation}\label{r:eq:hggamma}
 X_{\gamma,t}=\left\{
 [z_1:\cdots:z_{d_\gamma+3}]\in\PP^{d_\gamma+2}\ \middle|\
 z_i\ne0,\ \sum_i z_i=0,\ 
 \prod_i z_i^{\gamma_i}=t\prod_i\gamma_i^{\gamma_i}
 \right\},\qquad t\in \mathcal B.
\end{equation}
This convention for the parameter puts the singular value at one.
For background see
Beukers, Cohen and Mellit \cite{BCM} and Roberts and Rodriguez Villegas \cite[\S3]{RRV}.
Inside the projective hyperplane the $d_\gamma+3$ coordinate sections are
in general position. Take a smooth projective toroidal resolution
of the graph of the monomial pencil and boundary, and write
$\overline X_{\gamma,t}$ for its fibre. We use subdivisions of
the boundary cones, without any further blowups in their strata.
The family is smooth on $\mathcal B$. In the interior this follows by
logarithmic differentiation, the only critical point being $[\gamma]$.
Near the boundary the graph is monomial up to a unit, which gives
smoothness over $\Gm$ after subdivision as in
Section~\ref{r:sec:multjet}.

\begin{prop}\label{r:prop:gamma}
The pure part $W_{d_\gamma}H^{d_\gamma}(X_{\gamma,t})$, with the constant
line removed for $d_\gamma=0$, is realized by an algebraic projector
on $\overline X_{\gamma,t}$. Write $P_\gamma(t)$ for this
summand. It has rank $s$. In all degrees the complementary
cohomology is obtained by algebraic correspondences from Tate
structures and Fermat hypersurfaces. If every positive entry
is coprime to every negative entry, this complement is Tate.
\end{prop}

\begin{proof}
Choose distinct finite points $p_1,\ldots,p_{d_\gamma+3}$, and write
\[
 B(x)=\prod_i(x-p_i),\qquad
 f(x)=\prod_i(x-p_i)^{\gamma_i}.
\]
Take $V$ to be the permutation system of $f$ with the constant
line deleted. There is no further Kummer summand. Any such
summand would give a cyclic cover of the target ramified only
at the ends, through which $f$ factors. This follows by Frobenius
reciprocity applied to a sheet stabilizer. Its order would
divide every $\gamma_i$. The two end lists after cancellation
are $R,S$. Riemann--Hurwitz gives $\delta(V)=d_\gamma+1$.
The list $I(V)$ is stable under negation.

Represent an effective divisor of degree $d_\gamma+1$ on $\PP^1$ by a
binary form $\varphi$, using its affine polynomial of degree at
most $d_\gamma+1$. Interpolation gives the projective linear isomorphism
\[
       \Sym^{d_\gamma+1}\PP^1\xrightarrow{\sim}\{\textstyle\sum_i z_i=0\},
       \qquad z_i=\varphi(p_i)/B'(p_i).
\]
The product of $f$ over its roots, allowing infinity, is
$\prod_i\varphi(p_i)^{\gamma_i}$. Its critical divisor for the
ordered map, with one entry per vanishing direction, is read
from the numerator $B(x) f'(x)/f(x)$ considered as a binary
form of degree $d_\gamma+1$. This form evaluates to $\gamma_i B'(p_i)$.
Consequently
\[
       C(V)=\prod_i(\gamma_i B'(p_i))^{\gamma_i}.
\]
This proves that \eqref{r:eq:hggamma} is precisely the symmetric
quotient of the ordered fibre at $C(V)t$.

For the moment exclude all critical values of the ordered product
and of the finite Galois models used to form projectors.
Taking invariants under the finite group computes the cohomology
of the quotient, also along diagonals. In the full permutation
coefficient, any term with a trivial factor is computed after
elimination of that coordinate on a product of $d_\gamma$ open
rational curves (or on its trivial-factor summands). Its positive
degree $j$ has weight $2j$, and for $d_\gamma=0$ the term gives the
constant line. Hence the required lowest weight on the quotient
is precisely the all-$V$ term, symmetrized geometrically.
Section~\ref{r:sec:ends} identifies this term with $T_V(t)$.
In particular \eqref{r:eq:unsuspended} gives its rank.

On a boundary stratum with
coordinates indexed by $J$ vanishing, both signs occur in $J$.
Put $a=\gcd_{i\in J}|\gamma_i|$. The equation on a toric orbit
over that stratum is a primitive torus character to the $a$-th
power equal to a constant times $\prod_{i\notin J}z_i^{-\gamma_i}$,
in the chart with one remaining coordinate fixed to one. This
chart covers the stratum. The primitive character on the orbit
remains primitive because the rays used there are in its kernel.
Thus after adjoining roots of the remaining coordinates we have
a product with tori and finite sets. The base after this covering
is the complement of the coordinate sections on
$\sum_{i\notin J} y_i^a=0$. This includes the case of two remaining
coordinates. Over a finite power base change all these covers
are constant. Proper pushforward and trace from these finite
covers of the strata, followed by the weight filtration argument
of Section~\ref{r:sec:multjet}, generate the kernel of restriction
by algebraic maps from projective Fermat hypersurfaces and
projective spaces. For $a=1$ all these sources are Tate.

The kernel consequently has finite Kummer monodromy. In middle
degree its quotient, apart from the stated constant in dimension
zero, is the irreducible non-Kummer system of
Lemma~\ref{r:lem:hgopen}. In positive degrees below the middle the same
elimination argument for trivial factors and the vanishing for
the ordered all-$V$ term show that restriction to the open
has zero image. For $d_\gamma>0$ the degree-zero group consists of a single constant.
The all-$V$ term has no degree zero, and after eliminating
a trivial factor the product of open rational curves is connected,
so only the all-trivial word contributes. Above the middle use
hard Lefschetz. The two extremal projectors use a point of degree
one, or the top power of an ample class divided by its degree.
The kernel in middle degree is nondegenerate by semisimplicity
and duality. In degree zero on a zero-dimensional fibre use
the trace to split the constant line. The polarization argument
of Section~\ref{r:sec:multjet} now gives the projectors. For its
use on a Fermat source, the nonmiddle cohomology of a positive
dimensional hypersurface is cut out by hyperplane powers, and
its primitive middle intersection form, up to sign, supplies
the polarization on the remaining summand. Thus the needed
degree projectors and inverse polarizations are algebraic.

Finally, the finite quotient map on opens and its transpose give
the comparison of the two realizations by taking graph closures
and projecting. On the quotient of middle cohomology by the
boundary these are pullback and trace. Their composites there
are the degree on the invariant summands, by the finite
quotient formula. Since the summands map isomorphically to
these quotients, the same identities hold after projection.
This constructs the comparison by algebraic correspondences
including an inverse. All omitted parameters in $\mathcal B$ are
restored on the smooth gamma family and the clean model of
Lemma~\ref{r:lem:hgopen} by specializing the composite and its
inverse. The closures over a smooth base curve have the
flatly transported cohomology classes, and their composite
identities extend on local systems. The possibly singular
ordered model is not used at the omitted parameters.
\end{proof}
\subsection{The mirror of a Dwork hypersurface}

For \(\psi\ne0\) and \(\psi^n\ne1\) let \(Y_{n,\psi}\) be the
smooth projective toroidal model of \eqref{r:eq:hggamma} for
\(\gamma=(1,\ldots,1,-n)\) and \(t=\psi^{-n}\). Thus on the
torus the quotient map sets \(z_i=x_i^n\) for \(1\le i\le n\) and
\(z_{n+1}=-n\psi\prod_i x_i\). This identifies the quotient of
the nonzero-coordinate open of \(X_{n,\psi}\) by \(G_n\) with the
open in \(Y_{n,\psi}\). The action on that open is free.

\begin{prop}\label{r:prop:dworkmirror}
The closure of the quotient graph and its transpose identify
\(V_{n,\psi}\) with \(P_\gamma(t)\) by algebraic correspondences.
The rest of the cohomology of \(Y_{n,\psi}\) has an algebraic
Tate basis.
\end{prop}

\begin{proof}
Let \(U\) be the nonzero-coordinate open of \(X_{n,\psi}\).
Its complement is a simple normal crossings divisor, since its
coordinate sections and their intersections are smooth Fermat
hypersurfaces in the respective coordinate spaces. Put \(d=n-2\).
The kernel of \(H^d(X_{n,\psi})\to H^d(U)\) is spanned by the
Gysin images of \(H^{d-2}\) of the components of the boundary.
This is the weight-\(d\) term in the localization sequence for a
simple normal crossings divisor. These groups are ambient by
weak Lefschetz, since \(d-2<d-1\). Their Gysin images therefore
have zero primitive part. The weight-\(d\) piece of \(H^d(U)^{G_n}\)
is precisely \(V_{n,\psi}\). In even degree the ambient class
restricts to zero on the torus, where the hyperplane line bundle
is trivial.

The finite quotient \(U\to U/G_n\) identifies this weight piece with
that of \(H^d(U/G_n)\) by pullback and trace. The homogeneous map
given by the displayed \(z_i\) has no base points and sends the
coordinate boundary outside the quotient torus. Over that torus
the projective graph is consequently the graph of the finite map
on opens. Composing pullback and normalized trace with the respective
projectors gives inverse maps on the two Betti summands. Here the
trace is divided by \(|G_n|\). Proposition~\ref{r:prop:gamma} identifies the
weight piece on the quotient and supplies the algebraic Tate basis
of its complement, since entries of opposite signs in \(\gamma\)
are pairwise coprime.
\end{proof}

\section{Simultaneous monodromy under power maps}
\label{r:sec:hggoursat}

Consider disjoint lists $R,S$ as in Lemma~\ref{r:lem:hgopen}.
Suppose each is invariant, with multiplicities, under the
Galois action on roots of unity, and that
\begin{equation}\label{r:eq:hgnoshift}
     (R+\delta,S+\delta)=(R,S),\quad\delta\in\Q/\Z
                       \quad\Longrightarrow\quad\delta=0 .
\end{equation}
These conditions hold for spectra obtained from a primitive
gamma vector. Take nonzero integers $\gamma_i$ of sum
zero and greatest common divisor one, with no opposite pair.
Take all $|\gamma_i|$-th roots of unity on the respective sides
of the sign partition, and cancel common entries. With $m_d$
the number of occurrences of $d$ minus those of $-d$, the
quotient of the two reciprocal polynomials is
\[
                        F(X)=\prod_{d\ge1}(1-X^d)^{m_d}.
\]
A common shift gives $F(\zeta X)=F(X)$ with
$\zeta=\exp(2\pi i\delta)$. If $\zeta$ has order $l>1$,
take the least $d$ not divisible by $l$ with $m_d\ne0$.
The coefficient of $X^d$ in $\log F$ is $-m_d$, a
contradiction. Such a $d$ exists by the assumptions on the
vector.

\begin{lem}\label{r:lem:hglarge}
For these lists, if the monodromy on $E_{R,S}$ is infinite,
its Zariski closure over $\C$ is $\Sp_s$ or $\mathrm O_s$
in the defining representation, where $s=|R|$. In the first
case $T_1$ is a transvection. In the second it is a reflection
and $s\ge3$.
\end{lem}
\begin{proof}
Put $A=T_0$, $B=T_\infty^{-1}$, with paths chosen so that
$BA^{-1}$ is conjugate to $T_1$. The spectra are roots of
unity and each is invariant under inversion. By
Lemma~\ref{r:lem:hgopen} the group is hypergeometric.
We use
the theorems of Beukers and Heckman \cite[Theorems~5.3 and~6.5]{BH}.
By the former and \eqref{r:eq:hgnoshift} the normal subgroup
generated by the reflection in their terminology acts
irreducibly.

We check primitivity of the full group. If it permutes a
nontrivial direct sum decomposition, $BA^{-1}$ must move a
summand, since otherwise all its conjugates preserve the
summands. Rank one of $BA^{-1}-1$ forces a transposition of
two lines, with every other summand fixed pointwise.
Transitivity gives a decomposition into lines. In this basis
$A$ is monomial and its permutation has at most two cycles,
since adjoining the transposition makes it transitive.
Rescale along each cycle so that all nonzero entries of $A$
are roots of unity, using the product of its entries along
that cycle. The exchanged entries of $BA^{-1}$ are reciprocal.
For two cycles one can normalize both to one by rescaling
one cycle. For one cycle the permutation of $B$ has two
cycles, each using one exchanged entry. Their cycle products
are roots of unity by the spectrum of $B$. Again all entries
in question are roots of unity. This would give a finite group.

Rank one is finite, and a scalar shift of a finite group here
would also be finite by the spectra. Theorem~6.5 thus gives
the stated alternatives with scalar shift one, according as
$\det(BA^{-1})$ is $1$ or $-1$. In rank two one can alternatively
use the invariant form directly. Uniqueness for the two spectra
gives self-duality, so in the symmetric case the two isotropic
lines would be permuted. In the alternating case the subgroup
generated by transvections along two different lines is Zariski
dense in $\SL_2$, by taking the closures of their powers.
Irreducibility supplies the two lines.
\end{proof}

\begin{thm}\label{r:thm:hggoursat}
Take a finite collection of systems as in
Lemma~\ref{r:lem:hglarge} with infinite monodromy. Pull the
$i$-th system back by $t\mapsto c_i t^{e_i}$ with
$c_i\in\C^\times$, $e_i\ge1$ integral, and restrict to their
common open. Group the indices by the relation
\begin{equation}\label{r:eq:hggroups}
 c_i=c_j,\qquad e_i=e_j,\qquad
 (R_j,S_j)=(R_i+\delta,S_i+\delta)
             \quad\text{for }\delta\in\{0,\half\}.
\end{equation}
The connected algebraic monodromy is the product of one copy
of $\Sp_s$ or $\SO_s$ for each class, acting diagonally in
suitable bases on its members.
\end{thm}

\begin{proof}
The pullbacks are finite coverings over $\mathcal B$, and removing
further points gives a surjection on fundamental groups.
Thus the individual connected monodromy groups are unchanged.
Write $\mathfrak h$ for the Lie algebra of the joint group
and $\mathfrak g_i$ for the individual Lie algebras. All
projections $\mathfrak h\to\mathfrak g_i$ are onto.
The solvable radical projects to zero everywhere. Hence
$\mathfrak h$ is semisimple. Each simple ideal of a target
receives exactly one simple ideal of $\mathfrak h$, by an
isomorphism. This is the Lie algebra form of Goursat's lemma.
It also shows that any failure of independence is visible
on a pair of indices. The whole monodromy group acts by
conjugation on this matching of ideals.

Suppose two indices share an ideal. The only nonsimple
target is $\mathfrak{so}_4$, whose two copies of
$\mathfrak{sl}_2$ are exchanged by conjugation by a
reflection. Under $\mathfrak{so}_4\simeq\bigwedge^2\C^4$
the two ideals are the two star eigenspaces, and a reflection
reverses the volume. A small loop about any preimage of one
acts in this way, as the power map is unramified there.
If one of these ideals were shared with a simple target,
conjugation by this loop would identify both with the same
simple ideal, contradicting surjectivity onto
$\mathfrak{so}_4$. For two rank-four orthogonal targets, a
single match similarly forces a second match, with a different
ideal on each side. In particular no pair of independent
rank-two systems can account separately for the two factors
of the tensor representation of $\SO_4$.

Consequently any sharing gives a graph of an isomorphism
$\phi:\mathfrak g_i\to\mathfrak g_j$ of the entire Lie algebras.
It intertwines the two adjoint actions of every loop, including
loops outside the connected group. On $\Gm$ the nontrivial
local actions on these Lie algebras occur precisely at
\[
                          \{t:c_i t^{e_i}=1\}.
\]
A transvection has nontrivial unipotent adjoint action.
A reflection has adjoint action of order two, already visible
on the bivectors containing its negative eigenline. Equality
of the two sets forces $e_i=e_j$ and $c_i=c_j$. Equality of
the kinds of local action excludes all symplectic--orthogonal
matches, including $\mathfrak{sp}_2\simeq\mathfrak{so}_3$
and $\mathfrak{sp}_4\simeq\mathfrak{so}_5$.

Within either kind the dimension of the Lie algebra determines
$s$. The isomorphism $\phi$ carries the defining representation
to the defining representation. To check this, inner
automorphisms preserve it. Type $C$ and type $B$ have no
diagram automorphisms. The two-dimensional factors of the
tensor representation in type $D_2$ can be exchanged, and in
type $D_3=A_3$ the exterior square of the standard
four-dimensional representation is self-dual. In type $D_n$
for $n\ge5$ both spin nodes can be exchanged while the vector
node stays fixed. Finally in type $D_4$ the outer class of a
reflection is the transposition of the two half-spin nodes,
fixing the vector node. For example, in the split torus
coordinates it changes the sign of the last weight coordinate.
The outer map induced by $\phi$ must conjugate this transposition
to the corresponding transposition on the other side. It
therefore sends its unique fixed outer node to the fixed node.
This excludes either triality identification with a half-spin
representation.

Now return to the two systems on $\mathcal B$ before the common power
map. The joint image after pullback has finite index in the
joint image before pullback. Their Lie algebras coincide.
The space of intertwiners of the two defining representations
of $\mathfrak h$ is one-dimensional by irreducibility. The
full original fundamental group preserves this line, so the
original systems differ by a character. This character has
square one, since an intertwiner transports the invariant
bilinear form to a scalar multiple of the other form and both
are preserved by the full groups. It is trivial at one.
For a transvection both spectra consist entirely of ones, and
for a reflection the eigenvalue one has multiplicity $s-1>1$.
Hence it is a Kummer character of exponent $0$ or $\half$,
giving \eqref{r:eq:hggroups} at the two ends.

Conversely, twisting by this Kummer character gives the same
two spectra and the same reflection condition at one.
Levelt's uniqueness theorem (Beukers and Heckman,
Theorem~3.5) gives an isomorphism of local systems. The twist
is finite, so the connected groups act diagonally on each
class. The matching of simple ideals proves independence
between different classes, and equality of Lie algebras gives
equality of connected algebraic groups.
\end{proof}
\section{An algebraic volume form on the hypergeometric summand}
\label{r:sec:hgvolume}

Suppose the lists in Section~\ref{r:sec:hggamma} give the infinite
orthogonal case of Lemma~\ref{r:lem:hglarge}. Both the product
presentation and the use of both end flags will matter.

\begin{thm}\label{r:thm:hgvolume}
For every $t\in \mathcal B$, the line $\bigwedge^s P_\gamma(t)$ on
$\overline X_{\gamma,t}^{\,s}$ is generated by an algebraic
cycle. The correspondences may be taken over the parameter
curve after finite base change.
\end{thm}

\begin{proof}
Put $f_s=s(s-1)/2$. We first give a cycle on $s$ different
presentations of the system of Lemma~\ref{r:lem:hgopen}.
Its intersection test takes place on a complete flag variety.
The markings are the tame automorphic data of
Kamgarpour and Yi \cite[\S\S7--9]{KY}.

\smallskip\noindent\emph{The fibre of a chain.}
Work over $\PP^1_z$ with periodic symbols $e_{j+s}=z e_j$.
For $0\le l\le s$ define a bundle $B_l$ by frames
$(e_1,\ldots,e_s)$ near zero and $(e_{l+1},\ldots,e_{l+s})$
near infinity. Give it the terminal flag at zero
(the last $k$ vectors for step $k$), the initial flag at
infinity and the sum covector at one. Use the inclusions
$B_0\to B_s$ preserving flags and pulling the last covector
back to the first, invertible at all three marks.
Choose a complete flag in the cokernel on whose successive
quotients $z$ acts by the scalar $t$.
It gives a space $\mathcal F_t$ of chains with no choices of
intermediate markings, since these are transported through
the three marks. Use the finite character on the constant
and leading diagonal entries
\[
                 \prod_i[L_{ii}]^{\rho_i}[U_{ii}]^{-\sigma_i}.
\]

The composite has the form $M(z)=L+zU$ with $L$ lower
triangular and $U$ upper triangular, both invertible.
Let $A_{\mathrm{fl}}=-L^{-1}U$. The matrix $M$ is recovered from $A_{\mathrm{fl}}$
on an open set. $A_{\mathrm{fl}}$ must lie in the open
lower-times-upper cell. Gaussian factorization determines
$L$ up to left multiplication by an invertible diagonal.
The equation $\mathbf1^t L=\mathbf1^t(1-A_{\mathrm{fl}})^{-1}$ then fixes
this diagonal uniquely wherever its entries can be taken
nonzero. These are open conditions. They hold at
$A_{\mathrm{fl}}=t^{-1}I$, corresponding to
\[
               M_*(z)=\frac{1-z/t}{1-1/t}I .
\]
On the cokernel multiplication by $z$ is given by $A_{\mathrm{fl}}^{-1}$,
as is seen by replacing $M$ by $1-zG$ and using the constant
vectors as a basis of the cokernel. The ordered conditions
say that $A_{\mathrm{fl}}^{-1}-tI$ lowers the flag strictly. Equivalently
$A_{\mathrm{fl}}-t^{-1}I$ lowers it strictly, since an invertible endomorphism
preserving a flag acts invertibly on each successive quotient.
Thus $\mathcal F_t$ is an open in the
Springer resolution containing the full zero section
$\operatorname{Fl}_s$ of the cotangent bundle of the complete flag
variety of $\C^s$.

The coefficient above is constant on
$\operatorname{Fl}_s$, with a choice of one lift on the root cover.
The class of this section in compact degree $2h$ has
nonzero image in ordinary degree $2h$. Pair it with the
section with the dual coefficient. Up to normalization
the value is
\[
        \int_{\operatorname{Fl}_s}c_h(T^*\operatorname{Fl}_s)=(-1)^f_s s!,
\]
by the Schubert cells. This calculation is unchanged on
the open since the whole section is proper.

\smallskip\noindent\emph{Passage to elementary steps.}
Write $F_i$ for the intermediate marked bundles. Their standard
locus is the locus where $F_i\simeq B_i$ with its two flags and
covector. Lemma~\ref{c:kl:good} gives the unique normalization on
that locus. At a nonstandard bundle the same lemma gives an
automorphism torus scaling one graded line at each end. We use
this torus on the cohomology with compact supports of
the continuations of a chain.

Stratify the complement by the first nonstandard $F_i$.
On such a stratum retain the prefix through $F_i$, including
the markings and the maps from $B_0$, and forget its embedding
in $B_s$. This is a morphism to a finite type parameter
space. Concretely, the dual prefix is a descending chain of
subsheaves of $B_0^\vee$ with length-one successive quotients.
Use the iterated relative Quot construction, adjoining the
flags and covectors with their incidence and pullback
equations. This description rigidifies the prefix, since
an automorphism fixing the initial map is the identity on
the generic fibre.

Fix one such prefix. On the fibre of continuations, precompose
$F_i\to F_{i+1}$ with the torus just constructed, leaving
all other arrows unchanged. Equivalently re-embed the fixed
prefix by that automorphism before including it into $B_s$.
This preserves the support of every modification. At either
mark the induced idempotent on the associated graded has
exactly one entry one and all others zero. Hence the action
multiplies the coefficient by $[v]^{\rho_i-\sigma_j}$ for
some $i,j$. This is a nontrivial character by disjointness.
Compact pushforward over the continuation fibre would have
to be simultaneously constant and twisted by this character
on $\Gm$, so it is zero. Proper-support base change and
localization prove that extension from the standard locus
induces an isomorphism on compact cohomology. Duality applied
to the inverse character proves the analogous restriction
isomorphism for ordinary cohomology.

In standard frames each step starting at $B_l$ has columns
\[
                    x_i e_i+(1-x_i)e_{i+1}.
\]
In the periodic basis the zero flag forces the index
in column $i$ to be at least $i$ and the infinity flag bounds
it by $i+1$. The sum condition gives the indicated coefficients.
The graded entries are $x_i$ at index $i$ and $1-x_i$ at
index $i-l$ cyclically at infinity. Invertibility at both
marks and the determinant equation give
\[
                     u_i=-x_i/(1-x_i),\qquad \prod_i u_i=t.
\]
For example the standard locus meets the section explicitly.
At each step take all $u_i$ equal to one of the $s$ roots of
$t$, using each root once. If $C$ is the shift with $C^s=zI$,
the product of $(C-uI)/(1-u)$ is $(z-t)I/(1-t)$.
Thus the open is a product of the $s$ fibres for the systems
$E_l=E_{R,S_l}$, where $S_l=(\sigma_{i-l})_i$. The coefficient
is their external product, since graded entries multiply.
Restriction of the section, pullback on the root covers and
closure in the projective product therefore give a nonzero
algebraic tensor in $\bigotimes_{l=0}^{s-1} E_l(t)$ by
Lemma~\ref{r:lem:hgopen}. In this argument the class first
survives the forget-supports map on $\mathcal F_t$ and only
then is restricted. Mere nonvanishing in compact cohomology
would not suffice.

\smallskip\noindent\emph{The character of the tensor.}
The relative section with its coefficient defines a flat
line. After a finite covering the coefficient on the
section is trivial, its Gysin class is defined on the total
space and restriction through the standard locus commutes
with taking fibres. At $M_*$ the two diagonal values are
$t/(t-1)$ and $-1/(t-1)$. The loop about one therefore acts
on this line by
\[
                \exp(2\pi i\textstyle\sum_i(\sigma_i-\rho_i))=-1.
\]
The complex orientation of the zero section has no sign.

First recognize the alternating line before comparing
with the gamma model. Choose isomorphisms $b_l:E_l\to E_0$
of complex local systems by Levelt's theorem. Under their
tensor product the tested line is stable under the full
orthogonal monodromy closure. It is fixed by $\SO_s$, since
this group is connected semisimple, and the meridian at
one acts on the line by minus one. In an orthogonal basis
the individual sign changes force every index to occur
once, and permutation matrices prescribe the alternating
signs. Thus the line is $\bigwedge^s E_0$.

Now use the same $V$ of Proposition~\ref{r:prop:gamma} in all
$s$ comparisons \eqref{r:eq:unsuspended}, one for each cyclic
matching. Multiplying the constant lines gives the joint
list
\[
             I(V)^{\sqcup s}\ \sqcup\
                  \{\rho_i-\sigma_j:1\le i,j\le s\}.
\]
It is stable under negation and has sum zero, so that even
the half entries come in pairs. The inverse-pair and join
correspondences make this tensor product Tate.
To track the image of the section, temporarily trivialize the
individual constant lines as vector spaces on a common finite
cover. Denote the resulting intertwiners by
$a_l:E_l\to P_\gamma$. The maps $a_l b_l^{-1}$ differ only by
nonzero scalars, since $E_0$ remains irreducible on every
finite-index subgroup by Lemma~\ref{r:lem:hglarge}. Hence the
algebraic comparisons take the section times the joint
constant line to $\bigwedge^s P_\gamma$. This uses neither
an algebraicity assertion for the auxiliary $b_l$ nor a
cycle for an individual constant line.

The weight $d_\gamma$ is even by the orthogonal
polarization (also $(-1)^{d_\gamma+1}$ is the product of the interior
eigenvalues). The result descends to rational coefficients.
The alternating projector is rational on the rational
summand $P_\gamma(t)^{\otimes s}$ and the image of the rational
cycle class map commutes with extension of scalars. Specialization
on the smooth family gives the assertion at the remaining
regular values.
\end{proof}
\section{All powers and mixed products of rational hypergeometric motives}
\label{r:sec:hgmain}

By a rational hypergeometric summand we mean $P_\gamma$ in
Proposition~\ref{r:prop:gamma}, up to Tate twist, with the direct
sum convention below for imprimitive data. We make no monodromy
assumption at one. Compare
Abdelraouf and Gugiatti \cite[Theorems~1.1 and~1.2]{AG}. In the primitive setting the comparison
through the ordered product supplies a nontrivial local generator
at one also in odd dimensions greater than one. In odd dimension
this is the transvection of Lemma~\ref{r:lem:hglarge}.

\begin{thm}\label{r:thm:hgmain}
Fix any finite set of reduced gamma vectors, nonzero complex
numbers $c_i$ and nonzero integers $e_i$. Use the corresponding
parameters $t_i=c_i t^{e_i}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At a common very general $t$ all rational Hodge tensors in
the hypergeometric summands and their duals are algebraic. In
particular this holds for all their mixed tensor powers.
\item The assertion for their determinant lines and for all
finite-monodromy summands holds at every $t$ with all $t_i\in \mathcal B$.
\item At a common very general $t$ the rational Hodge conjecture
holds on all finite products of the smooth projective varieties
$\overline X_{\gamma_i,t_i}$, with arbitrary repetitions. In
the case of pairwise coprimality across the two signs this uses
only the Tate boundary. For the general boundary we use the CM
Hodge theorem.
\end{enumerate}
The same statements apply to independent very general parameters,
or to several independent groups of parameters of the indicated
form.
\end{thm}

\begin{proof}
Replace $\gamma$ by $-\gamma$ and invert the parameter if the
power is negative. The open model is unchanged and the same
subdivision can be used. For a common divisor $a$ of the entries,
\eqref{r:eq:hggamma} splits into the models for $\gamma/a$ with
parameter the $a$ different roots of $t_i$. The normalizing
constant is the corresponding $a$-th power because the sum of
the entries is zero. This applies also to the smooth toroidal
fibres, since their interiors are dense and the closures of
distinct components of a smooth variety are disjoint. Make
one common power substitution on the base to recover parameters
of the form in Theorem~\ref{r:thm:hggoursat}. This defines the
direct sum convention. It suffices to work with primitive
data. For the determinant of a direct sum over the
labelled roots take the exterior product of the individual
determinants followed by alternation.

For finite monodromy, Corollary~\ref{r:cor:hgcompare} and
Theorem~\ref{r:thm:hgfinite} give an algebraic basis, since the
interior eigenvalues of the permutation system are inverse
stable. In the infinite case the middle pairing is nondegenerate
on $P_\gamma$ and its inverse tensor is algebraic by applying
the middle projector to the diagonal. This gives the symplectic
determinant by exterior multiplication. For the orthogonal
determinant use Theorem~\ref{r:thm:hgvolume}. This proves (ii).

Lemma~\ref{lem:very-general-monodromy} gives invariance of all
rational Hodge tensors under connected monodromy at very general
parameters.

Apply Theorem~\ref{r:thm:hggoursat}. Within each of its classes,
Corollary~\ref{r:cor:hgcompare} gives the required identifications
of geometric summands up to Tate twists. Here the two interior
lists are inverse stable and the scalar character can be
trivialized at a point. Algebraic correspondences realize the
intertwiners and their inverses.
We may work over a common cyclotomic splitting field. The first
fundamental theorems for the symplectic and special orthogonal
groups now give all connected invariants from pairings and the
orthogonal volume tensor. This proves (i), descending by scalar
extension of the rational cycle class map.

For (iii), Proposition~\ref{r:prop:gamma} gives algebraic projectors
and split maps onto the complementary summands. These are constant
after finite base change. Consequently an invariant tensor with
complementary factors first decomposes, by the preceding invariant
theory, into algebraic tensors in the varying factors times tensors
in the constant factors. More precisely choose a rational basis of
the invariant subspace of the varying tensor product. The proof
above shows this is a Tate structure with algebraic basis, so that
the coefficients of a Hodge tensor in this basis are themselves
Hodge after twisting. Projectors and the algebraic splittings
reduce the latter assertion about cycles to products of Fermat
varieties. By the Shioda--Katsura construction recalled in
Section~\ref{r:sec:mellin}, these come from products of Fermat
curves. Their Jacobians are CM, as seen from the one-dimensional
eigenspaces for the diagonal actions. Use the CM Hodge theorem
of van Hoften and Sempliner \cite[Theorem~I]{vHS}, following OpenAI \cite{OpenAICM}. If the boundary is Tate
this last input is unnecessary. The same proof works with
several independent groups of parameters by taking the product
of their connected monodromy groups.
\end{proof}

\begin{ex}[The determinant on an even-dimensional Dwork mirror]\label{r:ex:orthogonal-volume}
For $m\ge1$ take $\gamma$ with one entry $-(2m+2)$ and $2m+2$
entries $1$. Then $d_\gamma=2m$ and $s=2m+1$. The monodromy at zero has a
single Jordan block, and that at one is a reflection. Hence
the connected group is $\SO_{2m+1}$. On the $(2m+1)$-st power
the volume cycle has codimension $m(2m+1)$. At a very general
parameter its projection cannot be made from products of
Hodge classes of smaller positive codimension. Any such
product projecting to the middle varying tensor must contribute
the whole varying middle degree from one factor of the cup
product at each position. The other degrees there are Tate,
and products of Tate classes have zero varying projection at
a very general point. A smaller positive codimension then uses
fewer than $2m+1$ varying positions and gives only pairings.
Their tensors are invariant under the full orthogonal group.
This obstruction concerns the generating algebra of cohomology
classes. The cycle giving the volume exists on every regular
fibre.
\end{ex}

\section{The Hodge level from the end lists}
\label{r:sec:hglevel}

Take $\gamma,R,S$ as in Proposition~\ref{r:prop:gamma}. Put
$P=P_\gamma(t)$, of weight $d_\gamma$.
Regard $\Delta=R-S$ as a signed divisor on $\Q/\Z$. Along the
circle let $F$ increase by one at each entry of $R$ and decrease
by one at each entry of $S$. At a repeated entry make the unit
steps successively. Define
\[
 H=\max F-\min F,\qquad e=H-1,\qquad
 b=\#\{\text{downward steps ending at }\min F\}.
\]
All three numbers are independent of the starting point.

\begin{prop}[Hodge level and multiplicities]\label{r:prop:hodge-level-walk}
The variation on $P_\gamma(t)$ has Hodge level $e$. Its first Hodge
indices, after subtracting the smallest one, are the heights at the
ends of the downward steps measured from $\min F$. Every height
$0,\ldots,e$ occurs, and both extreme multiplicities are $b$.
\end{prop}

\begin{proof}
For the ordered list $\sigma_1\le\cdots\le\sigma_s$ in $[0,1)$,
the height at step $j$ is $\#\{i:\rho_i<\sigma_j\}-j$ up to a
common additive constant. Fedorov's formula \cite[Theorem~1]{Fedorov},
applied via Lemma~\ref{r:lem:hgopen} and \eqref{r:eq:unsuspended},
gives the first Hodge indices up to translation. The constant
rank-one factor shifts every index by the same amount. The path
from a maximum to the next minimum meets every intermediate
height by a downward step. Rational Hodge symmetry gives equal
multiplicities at the two extremes.
\end{proof}

\section{Arbitrary endpoint exponents and finite power maps}
\label{r:sec:hgrearrange}

The geometric uses of the end formula are not confined to
Galois-stable lists. We spell out two operations over a common
cyclotomic field. A constant line below is obtained from Fermat
hypersurfaces and Tate twists, with its duality maps. The
correspondences concern pure cohomology. For this section put
$\boldsymbol{\eta}=(\rho_i-\sigma_i)$ as a list, without summing, as in
Section~\ref{r:sec:hgconverse}.

\begin{lem}\label{r:lem:hgsort}
One may change the pairing of the end lists $R,S$ at the cost
of a constant line. If $\boldsymbol{\eta}'$ is the difference list of the new
pairing, in the indicated order one has
\[
           E_{R,S}(t)\simeq E'_{R,S}(t)\otimes
                                      \mathcal J(-\boldsymbol{\eta},\boldsymbol{\eta}')(s).
\]
Simultaneously translating the lists by $\lambda$ costs only
$[t]^{\lambda}$, and simultaneous negation gives the dual up
to Tate twist.
\end{lem}
\begin{proof}
Take $V$ to be the direct sum of the $s$ original one-factor
characters $H_i$. Each has just one nonzero interior thimble,
at one. In the top exterior projection of this sum only one
factor of each kind survives. A repeated one-dimensional
thimble gives zero after geometric symmetrization, and the
transported boundaries generate the non-Kummer part. Symmetric
projection and projection back to the fixed ordered word
are inverse up to the number of shuffles. This argument also
works for repeated isomorphic characters by labelling the
copies in the direct sum. Thus $T_V(t)$ is the original
$E_{R,S}(t)$. The identity on the common open, by graph closure
and its transpose, identifies the two compact models on the
given summands by cleanliness and the boundary projection.
Apply \eqref{r:eq:unsuspended} to the new pairing.
The other assertions follow by multiplying the Kummer coordinates
and by Poincar\'e duality on a clean fibre.
\end{proof}

\begin{lem}\label{r:lem:hginduce}
Suppose both multisets $R,S$ are stable under translation by
$1/k$. Write $R_0,S_0$ for the multisets obtained by multiplying
one representative of each orbit, with multiplicity, by $k$.
Put $s_0=s/k$. Choose any pairing of $R_0,S_0$ and let $\boldsymbol{\eta}_0$
be its difference list. Then on the cover labelling the roots
of $t$ one has an isomorphism by algebraic correspondences
\[
 E_{R,S}(t)\simeq
   \bigoplus_{y^k=t}E_{R_0,S_0}(y)\otimes
                          \mathcal J(\boldsymbol{\eta}_0,-\boldsymbol{\eta})(s_0).
\]
\end{lem}
\begin{proof}
Push the one-factor characters for $R_0,S_0$ along $v\mapsto v^k$,
and let $V$ be the sum of the induced systems. Each has one
interior vanishing direction at one, of the original character.
At either end induction takes all $k$-th roots, so the two
lists are precisely $R,S$ and there is no Kummer constituent.
Again the top exterior projection takes one of each summand.
By finite pushforward the resulting product is computed on
$\prod_i v_i^k=t$ with the original characters on the $v_i$.
This is the disjoint union of the clean products over the $k$
roots of $t$. Both directions are geometric, using the finite
induction maps on the covers and the character projectors.
Now \eqref{r:eq:unsuspended} gives the assertion after moving
$\mathcal J(-\boldsymbol{\eta}_0,\boldsymbol{\eta})(s)$ to the other side by duality.
\end{proof}

\begin{lem}\label{r:lem:hgempty}
If no residual end entry remains and $\delta(V)>0$, the non-Kummer
system $T_V$ of the unsuspended determinant is zero on the
regular open.
\end{lem}
\begin{proof}
First remove all Kummer constituents of $V$. This preserves
$\delta(V)$ and equality of the end lists. Use $\Omega_\lambda$ and \eqref{r:eq:tensoromega} on the $\delta(V)$ factors
alone. The argument there uses isolated critical points, the
Kummer character of the boundary, and external multiplication.
These properties persist for arbitrary end orders by
Section~\ref{r:sec:ends}. In one factor the weight-zero and
weight-two dimensions are the multiplicities of $\lambda^{-1}$
at zero and inverse infinity, respectively. Finite inertia
at the ends makes every block have length one. Thus in
$\bigwedge^{\delta(V)}\Omega_\lambda(V[1])$ the sole weight is $\delta(V)$
for every $\lambda$, by equality of the lists. A nonzero
non-Kummer local system of weight $\delta(V)-1$ would give a weight
strictly below $\delta(V)$ at a character cancelling an eigenvalue at
zero. By pure decomposition its contribution cannot cancel.
The conclusion concerns the local system, leaving room for
a punctual class at the critical value.
\end{proof}

Call a disjoint pair primitive if it satisfies
\eqref{r:eq:hgnoshift}. Suppose a primitive system is infinite
and its connected monodromy is the standard $\SL_s$,
$\Sp_s$ or $\SO_s$, requiring in the orthogonal case that
$s\ge3$ and the full group be orthogonal up to scalars. Then the chain
construction gives the following determinant line, without
a rationality assumption on the two lists:
\begin{equation}\label{r:eq:hgdetgeneral}
 \det E_{R,S}(t)\simeq
 \mathcal J\left((-\boldsymbol{\eta})^{\sqcup s},
                 (\rho_i-\sigma_j)_{i,j}\right)
                 \left(s^2-\tfrac{s(s-1)}2\right)
\end{equation}
on a finite cover of the base. Here the right side is a
constant line and the isomorphism and inverse are algebraic
on each fibre.

The flag section used in Theorem~\ref{r:thm:hgvolume}
gives a nonzero algebraic tensor in $\bigotimes_l E_l$
for any disjoint lists. By Lemma~\ref{r:lem:hgsort} this is a
tensor in $E_{R,S}^{\otimes s}$ times the constant line
\[
        \mathcal J\left(\boldsymbol{\eta}^{\sqcup s},
                 (\sigma_j-\rho_i)_{i,j}\right)(s^2).
\]
Here the comparison from $E_l$ to the fixed presentation uses
the original differences $\boldsymbol{\eta}_l$ and the new differences $\boldsymbol{\eta}$.
In type $\SL_s$ connected invariance forces alternation.
In the orthogonal case $T_1$ is a reflection, so the same
conclusion follows from the sign at one, as before.
In either case contraction with the restricted class gives
the stated formula, since the tensor is Tate of weight
$s(s-1)$ and the displayed constant factor must be dualized.
In the
symplectic case, instead of this argument one uses the
symplectic pairing as follows.

Suppose the full group preserves an alternating form up to
scalars. In rank two this always holds, and one may use the
$\SL_2$ argument above. In higher rank the rank-one difference
at one implies that the scalar multiplier there is one, by
restriction to the fixed hyperplane, which cannot be totally
isotropic. The similitude character is therefore Kummer and
finite. Comparing the representation with its dual shows
that $(-R,-S)$ is a simultaneous translate of $(R,S)$.
Lemma~\ref{r:lem:hgsort} gives an isomorphism
\[
             E_{R,S}\simeq E_{R,S}^\vee
                           \otimes\mathcal J(-\boldsymbol{\eta},-\boldsymbol{\eta})(1)
\]
after removing this scalar character. The pairing is
alternating by connected irreducibility. Taking its top
exterior power gives $\mathcal J((-\boldsymbol{\eta})^{\sqcup s})(s/2)$.
The full difference table is inverse stable and its sum is
zero, so this is \eqref{r:eq:hgdetgeneral}. The identification
of the dual with the translated system gives algebraic
line-valued pairings in the orthogonal case as well. If a
finite character on the parameter is needed to choose a
generator, none of these claims identifies that character
with the trivial character before base change.
\section{Joint monodromy for arbitrary cyclotomic spectra}
\label{r:sec:hgcomplexgroup}

Keep the disjoint lists $R,S$ of Lemma~\ref{r:lem:hgopen} and
the absence of a common translation in \eqref{r:eq:hgnoshift}.
Individual lists need no longer be Galois stable. All the
groups in this section are over $\C$. Put
\[
  \theta=\sum_{\sigma\in S}\sigma-\sum_{\rho\in R}\rho
                 \ \in\Q/\Z .
\]
Thus $\exp(2\pi i\theta)$ is the exceptional eigenvalue at one.
For a list $R=(a,b)$ of length two put
\[
                          R^{[2]}=(2a,a+b,2b).
\]
This notation includes multiplicities.

\begin{lem}\label{r:lem:hgcomplexsingle}
Suppose $E_{R,S}$ has infinite monodromy. Its connected
algebraic monodromy in rank two is $\SL_2$. In rank $s\ge3$
test whether some $\delta\in\Q/\Z$ satisfies
\begin{equation}\label{r:eq:hgcentred}
                    (R,S)=(\delta-R,\delta-S).
\end{equation}
If so, the connected group is $\Sp_s$ when $\theta=0$ and
$\SO_s$ when $\theta=\half$. These exhaust the possibilities
under \eqref{r:eq:hgcentred}. In all other cases it is $\SL_s$.
\end{lem}
\begin{proof}
The primitivity argument in Lemma~\ref{r:lem:hglarge} uses only
\eqref{r:eq:hgnoshift} and the root-of-unity condition. The
determinant has finite order since the puncture loops generate.
Under \eqref{r:eq:hgcentred}, choose $\eta$ with $2\eta=\delta$
and twist by the Kummer character $[t]^{-\eta}$. Both new spectra
are invariant under inversion. Beukers and Heckman,
Theorem~6.5, gives the two classical groups in the lemma
and gives a group containing $\SL_s$ in the remaining
primitive infinite case. A scalar shift of a finite group
is again excluded by the spectra.

For a direct check in rank two, the connected group lies in
$\SL_2$ and has positive dimension. Its unipotent radical is
trivial since the fixed vectors of this radical form a nonzero
subspace stable under the full irreducible group. A proper
positive-dimensional connected reductive subgroup would be
a torus. The full group would then permute its two weight lines,
contrary to primitivity.
\end{proof}

\begin{thm}\label{r:thm:hgcomplexjoint}
Take any finite collection of these systems, allowing finite
monodromy as well. Use parameters $c_i t^{e_i}$ with
$c_i\in\C^\times$ and $e_i$ nonzero integers. Normalize a
negative power by replacing
\[
             (R,S,c,e)\longmapsto(-S,-R,c^{-1},-e).
\]
Omit the finite systems in computing the identity component.
Group the other systems as follows. In each comparison require
$c_i=c_j$ and $e_i=e_j$ after normalization.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In equal rank compare the two lists up to simultaneous
translation and simultaneous negation. Thus the rule is
\[
                 (R_j,S_j)=(\delta+\epsilon R_i,
                              \delta+\epsilon S_i),
 \qquad \delta\in\Q/\Z,\quad \epsilon\in\{1,-1\}.
\]
\item In unequal ranks the only match is between rank two
with $\theta=\half$ and rank three. Apply rule \textup{(i)}
to the lists $(R^{[2]},S^{[2]})$ of the rank-two member
and the lists of the rank-three member.
\end{enumerate}
These matches are exactly the pairs sharing a simple ideal of
connected monodromy. The joint connected group is the product
of the groups in Lemma~\ref{r:lem:hgcomplexsingle}, one per
class using a representative of smallest rank. Its actions
are the defining representation and its dual in equal rank,
and the symmetric square on rank-three members of a mixed
class. The two simple ideals of any $\mathfrak{so}_4$ in
this description occur together.
\end{thm}

\begin{proof}
Inverting the base interchanges zero and infinity, with the
stated signs by the inverse convention at infinity. Equivalently,
substitute $u_i^{-1}$ for $u_i$ in Lemma~\ref{r:lem:hgopen}.
The arguments with the joint Lie algebra and its simple ideals
in Theorem~\ref{r:thm:hggoursat} apply verbatim, including the
exchange of the two ideals of $\mathfrak{so}_4$ by a reflection.
A Kummer twist has no effect on conjugation. Thus any sharing
again gives an isomorphism of the two full Lie algebras
intertwining conjugation by every loop. This also excludes
a relation visible only on three or more independent factors.

The support of nontrivial local adjoint action inside $\Gm$
is $\{t:c_i t^{e_i}=1\}$. In the additional special linear cases
this follows because the local operator is nonscalar and the
centralizer of $\mathfrak{sl}_s$ consists of scalars. Hence
the constants and exponents agree. We may return to the
joint representation on $\mathcal B$ before this common power map,
since pullback has finite index and preserves the joint Lie
algebra.

The diagram argument in Theorem~\ref{r:thm:hggoursat} excludes
triality and deals with all isomorphisms within the symplectic
and orthogonal series. In the special linear series the only
additional ambiguity is the contragredient representation.
We spell out the isomorphisms across series.
\begin{itemize}
\item For $\mathfrak{sp}_4\simeq\mathfrak{so}_5$ the actions
at one have different orders, infinite and two.
\item For $\mathfrak{sl}_4\simeq\mathfrak{so}_6$ the action
at one on the first algebra is inner, since conjugation by
a general linear matrix over $\C$ is inner on
$\mathfrak{sl}_4$. On the second algebra a reflection acts
by the nontrivial diagram automorphism. This remains true
when the exceptional eigenvalue on the rank-four side is $-1$.
\item For $\mathfrak{sl}_2\simeq\mathfrak{so}_3$ the adjoint
action must have order two. On the rank-two side this requires
$\theta=\half$. The three-dimensional irreducible representation
of $\mathfrak{sl}_2$ is the symmetric square.
\end{itemize}
Here $\mathfrak{sp}_2=\mathfrak{sl}_2$ is included in rank two.
The classification of simple Lie algebras gives no other cases.

In equal ranks, replace the first representation $U$ by its
dual if needed. The intertwiner space for the common Lie
algebra is a line, stable under the full fundamental group
of $\mathcal B$. It follows that the second system is $U\otimes\chi$
for a character $\chi$. This character is finite, by taking
determinants. At one the eigenvalue one has multiplicity at
least $s-1$. Thus $\chi$ is trivial there if $s>2$, and also
in rank two when the local operator is unipotent. In these
cases $\chi$ is Kummer. In the remaining rank-two case use
$\theta_U$ for the exponent of $U$ at one. The eigenvalues
force the exponent of $\chi$ there to be either zero or
$-\theta_U$. In the latter case
\[
                  U\otimes\chi
               \simeq U^\vee\otimes(\chi\det U),
\]
and $\chi\det U$ is Kummer. This accounts for a twist ramified
at one without adding a third operation to rule \textup{(i)}.
Conversely the twists and dualities in that rule have exactly
the required local data, so Levelt's theorem supplies the
isomorphisms.

For a rank-two member $U$ with $\theta=\half$, the system
$\Sym^2 U$ is irreducible since its connected monodromy is the
image of $\SL_2$ in its three-dimensional representation.
At one its eigenvalues are $1,1,-1$ with semisimple action.
The two end spectra are $R^{[2]}$ and $S^{[2]}$, and they
are disjoint. For end matrices $A,B$ differing by
rank one, a common eigenvalue gives a left $B$-eigenvector
$v$ and a right $A$-eigenvector $u$ with
$v(B-A)u=0$. Hence $v(B-A)=0$ or $(B-A)u=0$, contradicting
irreducibility. Apply this argument to the end matrices of
$\Sym^2 U$. By Levelt's theorem it is the system with the
displayed spectra. The intertwiner line in the mixed case
therefore compares two rank-three systems, and the same
character argument proves rule \textup{(ii)} and its converse.

These identifications are valid on the full base up to the
indicated characters. After killing those finite characters,
the groups on each class act as claimed. Sharing is transitive
because any matched pair shares all its simple ideals.
Goursat's lemma now gives independence between classes,
and equality of Lie algebras proves equality of the connected
groups in the stated representations.
\end{proof}

\begin{cor}\label{r:cor:hgcomponents}
There is a finite description of the full joint algebraic group.
Let $\pi$ denote the fundamental group of the common open and
$\tau$ the full representation. Write $H$ for the connected
group in Theorem~\ref{r:thm:hgcomplexjoint}. For each class choose
the representative $U$ used there. In rank at least three
satisfying \eqref{r:eq:hgcentred} twist $U$ as in
Lemma~\ref{r:lem:hgcomplexsingle} to obtain a representation
$\widehat U$ preserving a form. Otherwise put $\widehat U=U$.
Write every member of that class, including the representative,
in the form $\chi_i F_i(\widehat U)$ using the theorem, with
$F_i$ the identity, the dual, the symmetric square or its dual.
Take on $\pi$ the joint finite representation $\varepsilon$
consisting of
\begin{itemize}
\item the original finite systems,
\item all the scalar characters $\chi_i$,
\item all the characters $\det\widehat U$.
\end{itemize}
For each $a\in\varepsilon(\pi)$ take any lift $g_a\in\pi$.
Then the full group is
\[
           \overline{\tau(\pi)}^{\,\mathrm{Zar}}
                 =\bigcup_{a\in\varepsilon(\pi)}\tau(g_a)H .
\]
Coincident cosets in this union count just once.
\end{cor}
\begin{proof}
The group $\tau(\ker\varepsilon)$ lies in $H$ since in each
class the determinant-one condition puts the normalized
representative in the connected classical group, and the same
matrix acts through every $F_i$. Its closure contains $H$
by finite index. This proves the formula. The finite systems
can be detected by the strict interlacing of the two spectra
under every cyclotomic embedding, by Beukers and Heckman,
Theorem~4.8. The joint image in the formula retains all
relations between the finite factors. It can be taken on the
usual generators of the punctured line, using Levelt matrices
before pullback.
\end{proof}

\begin{rem}
Every infinite orthogonal rank-three case has the mixed
possibility of rule \textup{(ii)} if additional cyclotomic
members are allowed. Normalize by a Kummer character to make
the lists inversion stable. Then write them as
\[
 R=(a-b,a,a+b),\qquad S=(c-d,c,c+d),
 \qquad a,c\in\{0,\half\},\qquad c-a=\half\pmod{\Z}.
\]
The exponent of the determinant gives the middle
entry of each triple, and the two determinants differ by sign.
Choose rational lifts and take the rank-two lists
\[
              \left(\frac{a-b}{2},\frac{a+b}{2}\right),
              \qquad
              \left(\frac{c-d}{2},\frac{c+d}{2}\right).
\]
They are disjoint by doubling. The exceptional exponent
is $\half$, so the symmetric square has the original
spectra and a reflection at one. Levelt's theorem identifies
this square with the given system. The rank-two monodromy is
therefore infinite and primitive, since an invariant pair of
lines would give an invariant line in the symmetric square.
For example $(0,0)$ and $(1/4,1/4)$ give the triples of zeros
and of halves. The rank-two lists in this example are not
both Galois stable. These are assertions about local systems.
Algebraicity of a tensor comparing these two distinct ranks
requires a geometric comparison.
\end{rem}

\subsection{A geometric comparison in ranks two and three}
\label{r:sec:hgclausen}

We construct the additional correspondence required by
Theorem~\ref{r:thm:hgcomplexjoint}. Clausen \cite{Clausen} proved the classical symmetric square identity.
Katz \cite[Theorem~4.1]{KatzClausen} established the corresponding
isomorphism of hypergeometric sheaves over finite fields.
The calculation here uses two double covers of open surfaces.
Their involutions commute on the common surface and
anticommute on a quadratic coefficient.

\begin{thm}\label{r:thm:hgclausen}
Suppose $U=E_{(a,b),(c,d)}$ has infinite connected algebraic
monodromy $\SL_2$ and $c+d-a-b=\half$ in $\Q/\Z$.
Use the indicated order in
\[
        T=E_{(2a,2b,a+b),(2d,2c,c+d)},\qquad
        \ell(t)=[t]^{-a-b}[t-1]^{\half}.
\]
On every regular fibre there is an isomorphism by algebraic
correspondences
\begin{equation}\label{r:eq:hgclausen}
              \End^0(U)(-1)\ \simeq\ T\otimes\ell(t).
\end{equation}
Here $\End^0$ denotes the kernel of the trace. The maps are
relative after finite base change, with inverses modulo
homological equivalence.
\end{thm}

\begin{proof}
The lists for $T$ are disjoint by the symmetric square argument
above. Set $A=a-d$, $B=c-a$ and $C=d-b$, so $B+C=\half$.
Eliminating the second variable in the integral for $U$
gives the coefficient
\[
         [t]^{b}[x]^{A}[1-x]^{B}[t-x]^{C}
\]
up to a constant. Take the product with the inverse coefficient
at $y$. Its clean degree-two group is
$U\otimes U^\vee(-1)$ by Poincar\'e duality. The trace and
its splitting are algebraic by the diagonal on the root curve
and the character projections. In the coordinates
\[
 P=x/y,\qquad Y=(1-x)/(1-y),\qquad
 Z=(t-x)/(t-y),\qquad Q=Y/Z
\]
the product coefficient is
\begin{equation}\label{r:eq:hgclausenX}
                       [P]^{A}[Q]^{B}[Z]^{\half}.
\end{equation}

Adjoin $r$ with $r^2=P/Q$ and set
\[
                   q=\frac{1-r}{1-Qr},\qquad p=Qq .
\]
On dense opens the common surface $\mathcal S$ has two maps $g,h$ of
degree two, to the $(x,y)$-plane and the $(p,q)$-plane
respectively. The first is a double cover since $P/Q$ has
odd order along $x=0$. For the second, $Q=p/q$ and
$r=(q-1)/(p-1)$ recover $P,Q,r$. The remaining coordinate
$Z$ satisfies
\[
      Z+\frac{r^2}{Z}=\frac{t(P+Q)-1-PQ}{(t-1)Q}.
\]
$y=(1-Y)/(P-Y)$ and $x=Py$, and substituting $Y=QZ$
gives the equation. The two involutions for $g$ and $h$ are
respectively
\[
   \iota:(x,y,r)\longmapsto(x,y,-r),\qquad
   \kappa:(x,y,r)\longmapsto(t/y,t/x,r).
\]
The latter fixes $P,Q,r$ and takes $Z$ to $r^2/Z$.
In particular it is nontrivial, proving the degree assertion.
The two commute. One may shrink over a common dense open of
the $(P,Q)$-plane on which all maps are finite \'etale and
all functions in the calculation are units.

The key identity is
\begin{equation}\label{r:eq:hgclausensquare}
 \frac{(Z-r)^2}{Z}
     =\frac{t}{t-1}(1-r)^2
                  \left(1-\frac{1}{tpq}\right).
\end{equation}
It follows by subtracting $2r$ in the preceding quadratic
equation. Thus the pullback of \eqref{r:eq:hgclausenX}
is also the pullback by $h$ of
\[
 \left[\frac{t}{t-1}\right]^{\half}
 [p]^{A+B}[q]^{-A-B}[p-1]^{-2A}[q-1]^{2A}
 \left[1-\frac1{tpq}\right]^{\half},
\]
since $P=Qr^2$. The last three variables of the corresponding
hypergeometric integral are $p,q,1/(tpq)$. Its end lists are
\[
          (A+B,-A-B,0),\qquad(-A+B,A-B,\half).
\]
By inversion and simultaneous translation this is $T(t)$
times $[t]^{-c-d}$. Including the first scalar above gives
exactly $\ell(t)$.

To check the trace, retain the two common characters
$[P]^{A}[Q]^{B}$ with their canonical actions from the base.
Write $w^2=Z$ for the remaining double cover. The involution
for $g$ fixes $w$. The one for $h$ takes $w$ to $-r/w$,
since by \eqref{r:eq:hgclausensquare} it must fix
$(w-r/w)/(1-r)$. The two lifts commute up to $w\mapsto-w$.
Thus on cohomology with the indicated coefficient the
operators $I_g,I_h$ induced by the two involutions anticommute.
With this coefficient identification understood,
\[
            g_*h^*h_*g^*=g_*(1+I_h)g^*=2\,\mathrm{id}.
\]
$I_g g^*=g^*$ and $g_*I_g=g_*$, so $g_*I_h g^*=0$.
This identity holds on the chosen open surfaces.

We give the passage to the projective models. The character
identification is algebraic on the open. It uses multiplication
of Kummer roots and the displayed rational formula on $w$.
More explicitly, one can take the cyclic quotient for each
product character, identify the resulting torsors on $\mathcal S$,
and use normalized finite transfer to and from the original
root covers. Thus $h_*g^*$ and $g_*h^*$ are induced by cycles
on the root covers. Take their closures and the coefficient
projectors. On restricting over either target open the graph
correspondences still give the same maps, by finiteness there.
The selected projective groups are precisely
$U\otimes U^\vee(-1)$ and $T\otimes\ell(t)$ by cleanliness.

Over a smaller parameter open the kernel of restriction
from the projective surface on the $(x,y)$ side to its
chosen open is generated in degree two by classes of the
omitted divisors. These classes have finite monodromy, since
there are finitely many relative components after shrinking
and finite base change. The trace-free part is irreducible
with infinite monodromy, even after finite base change, by
the connected $\SL_2$ action. Hence projection to the
trace-free part kills this kernel. The open trace identity
therefore gives twice the identity on the projective
trace-free summand after projection. Both sides have rank
three. This gives both inverse identities after dividing
the reverse map by two. Taking closures of the correspondences
over the smooth parameter curve and specializing proves the
claim at every regular parameter.
\end{proof}
\section{The root cover of the Dwork torus}
\label{r:sec:hgtoric}

The passage to arbitrary end lists is needed even for a
rational pencil if one wishes to keep a finite covering of
its torus. We now retain all the characters on that covering.

\subsection{The covering of the hyperplane}

Allow some $\gamma_i$ to vanish, still with sum zero, greatest
common divisor one and $d_\gamma+3$ entries. Opposite pairs are allowed.
Omit zero entries in the normalizing constant $C_\gamma
=\prod_{\gamma_i\ne0}\gamma_i^{\gamma_i}$. For a positive
integer $m$ take
\begin{equation}\label{r:eq:hgcover}
 Z_{\gamma,m,t}=\left\{
 [w_i]\ \middle|\ w_i\ne0,\ \sum_i w_i^m=0,\ 
                       \prod_i w_i^{m\gamma_i}=t C_\gamma
                         \right\}.
\end{equation}
Use the disjoint smooth fibres over the $m$ roots of $tC_\gamma$
of a projective toroidal resolution of the graph of
$\prod w_i^{\gamma_i}$ on the Fermat hypersurface. One may
take a regular subdivision on the active coordinates
($\gamma_i\ne0$), leaving each remaining coordinate cone as
a direct factor. The graph fan is already a product
there. Use the same coherent sequence of subdivisions of
active cones on their common faces. Equivalently resolve
the ambient coordinate graph first and restrict its charts
to the strict transform of the Fermat hypersurface. Its
intersection with each coordinate stratum is smooth of the
expected dimension or empty, and the same holds after such
subdivisions. Denote the resulting compactification by
$\overline Z_{\gamma,m,t}$. As before the family is smooth
over $\mathcal B$, including along the boundary. On a stratum where
only inactive coordinates vanish, a critical value would
require all remaining inactive coordinates to vanish, and
$w_i^m$ proportional to $\gamma_i$ on the active ones,
giving $t=1$.

The character group for the cover of $X_{\gamma,t}$ is
given by $\alpha_i\in\frac1N\Z/\Z$ with $\sum_i\alpha_i=0$.
Use the convention that the coefficient on the open is
$\prod_i[z_i]^{\alpha_i}$, $z_i=w_i^m$.
We call the indices with $\gamma_i=0$ inactive.

\begin{prop}\label{r:prop:hgcover}
Modulo homological equivalence the cohomology of
$\overline Z_{\gamma,m,t}$ is a direct summand, by algebraic
correspondences, of a sum of the following objects with Tate
twists:
\begin{enumerate}
\item the cohomology of Fermat hypersurfaces and Tate structures,
\item primitive systems $E_{R,S}$ of Lemma~\ref{r:lem:hgopen}
at roots of $t$, each tensored with a constant line from Fermat
varieties.
\end{enumerate}
The second kind occurs only in degree $d_\gamma$. The decomposition
is relative after finite power base change. The compactification
has algebraic degree projectors and polarizations with algebraic
inverses.
\end{prop}

\begin{proof}
Suppose first that $\alpha_j=0$ for an inactive index $j$.
The character is invariant under scaling $w_j$ alone by
$\mu_N$. The quotient by this scaling eliminates $w_j^m$
from the Fermat equation. It is the toric graph model on
the remaining projective coordinates with the same active
subdivision, over the specified roots of $t C_\gamma$.
To see the quotient at the boundary, the other coordinates
never vanish simultaneously and one may use any nonzero
one for the chart. The modifications there use only active
coordinates. The equation for the last root is monic with
right side the negative sum of the remaining powers, and
passing to invariants removes that root also on these charts.
The fibres of the primitive toric character over $\Gm$ are
smooth complete toric varieties. Their cohomology is Tate
with algebraic basis, so finite pullback and trace finish
this case.

Assume henceforth that every inactive index has nontrivial
character. Strata over only inactive vanishing coordinates
give zero in this character, since the corresponding scaling
acts trivially on the stratum. On the other boundary strata
the vanishing coordinates include both active signs. The
calculation in Proposition~\ref{r:prop:gamma} works on the
Fermat base with the active exponents. Extracting a common
multiple of the required roots of the remaining coordinates
leaves a product of an open Fermat hypersurface and tori,
up to finite covers and finite sets. Thus the image from the
boundary is again generated from Fermat cohomology. One can
first filter by the closed part meeting the active boundary,
then take the chosen character on the complement. This avoids
any assumption of constancy for the inactive strata.

Take $p_i,B,f$ as in Proposition~\ref{r:prop:gamma}, with
inactive factors omitted from $f$. On the source of $f$
put the finite rank-one coefficient $U$ with exponents
$\alpha_i$ at all $p_i$. It is unramified at infinity.
Let $V=f_*U$ on its lisse open. A Kummer constituent would
require $U=f^*([t]^\lambda)$ by finite adjunction, that is,
$\alpha_i=\lambda\gamma_i$ for all $i$. In this case there
are no inactive indices and the coefficient on the fibre
is itself constant, up to $[t]^{\lambda}$ and a constant
factor. Use the same argument with the deleted permutation
system, allowing opposite pairs and possibly empty end lists.
In all other cases $V$ has no Kummer constituent.

Pullback by the symmetric product map gives $U$ on each
factor. Evaluation at $p_i$ is multiplicative in the
roots and the sum of the exponents is zero. This description
extends over coincident roots in the natural permutation
linearization, since a permutation of identical one-dimensional
fibres acts trivially. For inactive marks the ordered factors
exclude those points. This amounts to middle extension on
the source, since the local character there is nontrivial.
Finite pushforward gives the middle coefficient at the
interior singularities of $V$.

If there are $b$ active points, the ordinary ramification
away from the ends accounts for $b-2$ vanishing directions.
There is one more for each inactive mark. One can choose
the $p_i$ to make these marks unramified, their images
distinct from each other and the branch values. Thus
$\delta(V)=d_\gamma+1$, and the numerator $Bf'/f$ has the additional
root $p_i$ for each inactive index. Evaluation at the active
points still gives
\[
                  C(V)=\prod_{\gamma_i\ne0}
                               (\gamma_i B'(p_i))^{\gamma_i}.
\]
The end lists before cancellation can be read directly:
for $\gamma_i>0$ take all $\gamma_i$ solutions of
$\gamma_i x=\alpha_i$ in the zero list, and for
$\gamma_i<0$ take all $|\gamma_i|$ solutions of the same
equation in the inverse-infinity list. This follows by
induction of a local character through a map of that degree.

The proof using the ordered model in Proposition~\ref{r:prop:gamma}
now identifies the varying part with $T_V(t)$ up to the
constant root choices just described. For precision, on
finite covers the comparison on the ordered open is made
over the $(d_\gamma+1)$-fold product of the source lines with all
$p_i$ removed. There the symmetric quotient is finite
and the two local characters agree. On compactifying a
factor through an inactive point, its inertia invariants
vanish. Removing it therefore changes no cohomology in
the character: a nonzero meridian on a punctured disc
is acyclic. Use this simultaneously at intersections of
the marked divisors, first excluding critical products of
the covers. More explicitly, exclude products of the marked
values, allowing repetitions, times critical values in each
remaining factor of the finite lifted maps, including the empty
product if all factors are marked. Some unmarked factor is then
unramified and can be eliminated from the product equation.
The marked coordinates are independent disc coordinates even
if several factors carry the same mark. The further
branching used to take Galois closures is handled by finite
invariants and the corresponding intermediate quotient.
Hence graph closures and transposes identify the lowest
weights just as before. The only possible constant from a
trivial factor arises in degree zero in the pulled-back Kummer
case. If the two lists cancel completely, Lemma~\ref{r:lem:hgempty}
gives zero for the varying part. Otherwise apply
\eqref{r:eq:unsuspended} and Lemma~\ref{r:lem:hginduce}.
All identifications extend over $\mathcal B$ by specializing on the
two smooth families after passing to the required base roots.

In particular the middle boundary kernel is nondegenerate
on pairing with the dual character, since its quotient
has no Kummer system apart from the separately split
zero-dimensional case. Here the base changes before making
the projector are power maps only. By finite adjunction a
Kummer character on such a cover induces a sum of Kummer
characters. An arbitrary finite cover is used only after
the projector is made. We take full rational orbits of
characters when discussing polarizations. Use the algebraic splittings from
Proposition~\ref{r:prop:gamma} in every degree. For the
assertion about polarizations one may also use Lefschetz
decomposition. The lower degree inverse Lefschetz maps
come from the algebraic source splittings and the ample
pairings as in Section~\ref{r:sec:multjet}. In fact, for a
surjection $A$ in lower degree with source polarization
$\Psi$, put $D=A\Psi^{-1}A^t$. If $L$ is the complementary
Lefschetz power, $DL$ is invertible by nondegeneracy of
$\ker A$ for $\Psi$. Polynomial inversion gives the
algebraic inverse $(DL)^{-1}D$ on these degrees. Source
projectors isolate the degree being considered. The resulting
projectors
split off the nonprimitive middle part. On primitive middle
cohomology the signed intersection form is already a
polarization. This proves the proposition.
\end{proof}
\section{All cyclotomic coefficients together}
\label{r:sec:hgtensor}

\begin{thm}\label{r:thm:hgtensor}
Use a finite number of arbitrary disjoint pairs of finite-order
spectra of equal positive lengths. Allow any permutations in
pairing them, all their cyclotomic conjugates, and parameters
$c_i t^{e_i}$ with $c_i\ne0$, $e_i\ne0$ integral. At a common
very general $t$, all rational Hodge classes in the tensor
constructions on the resulting geometric summands are algebraic.
One may include cohomology of arbitrary Fermat varieties and
CM abelian varieties. In this statement a summand specified
over a cyclotomic field is taken with its rational orbit
of characters. One may also take several independent groups
of parameters.
\end{thm}
\begin{proof}
We first describe the invariant spaces as Hodge structures,
since they need not be Tate in a single character. Inverting
the $u_i$ geometrically implements the negative-power
normalization of Theorem~\ref{r:thm:hgcomplexjoint}. Apply
Lemma~\ref{r:lem:hginduce} for a maximal common translation
group, making a single power base change to label all necessary
roots of the parameters. The resulting infinite systems are
primitive. The finite systems are supplied by points and Fermat
lines by Theorem~\ref{r:thm:hgfinite}.

For each infinite class in Theorem~\ref{r:thm:hgcomplexjoint}
choose a representative $U$ of smallest rank.
Lemma~\ref{r:lem:hgsort} identifies each equal-rank member with
$U$ or its dual times a constant line, at a fixed parameter.
In the unequal-rank case, the pairing order can first be
adjusted by the same lemma. Then Theorem~\ref{r:thm:hgclausen}
gives the trace-free summand of $U\otimes U^\vee$, with twists
and constant lines. The required projector is the trace
splitting. All maps and inverses here are induced by algebraic
correspondences, intertwining the connected monodromy.

Consequently it is enough to treat words in $U,U^\vee$.
In type $\SL$ the generating invariant tensors are evaluation,
coevaluation and the two volumes. In types $\Sp,\SO$ one uses
the invariant form and its inverse, and for $\SO$ the volume
as well. For the volumes the signed
comparison is supplied by \eqref{r:eq:hgdetgeneral}.
More precisely each invariant generator is the image of
a constant Fermat line under an algebraic map. This includes
the line-valued forms, and duality gives the opposite
generators. Tensor products, permutations and contractions
are algebraic. The first fundamental theorems therefore
give algebraic maps from sums of Fermat tensors onto the
entire invariant space. Taking the trace-free projector
where necessary preserves surjectivity onto its invariants
by reductivity, or directly by projecting these generators.

For clarity about descent, fix a finite tensor construction
and a common cyclotomic splitting field. Composing with
algebraic projectors and pullbacks on the Fermat sources,
write each constructed map as a linear combination of
rational cycle maps from full rational sources. Include all
coefficient conjugates, with their corresponding source
projectors. Each conjugate has invariant image for connected
monodromy, since the maps are relative after finite base
change and the sources are constant there. Taking field
traces after multiplication by a field basis yields rational
maps with the same combined span over the splitting field.
The resulting rational Hodge morphism onto the invariant
space splits as a Hodge morphism by polarizability. Thus
each rational Hodge class there lifts to a rational Hodge
class on a sum of products of Fermat and CM sources, with
Tate shifts. Use the CM theorem as in
Theorem~\ref{r:thm:hgmain} and push forward. As in that proof
every Hodge tensor at very general parameters is invariant
by connected monodromy, which proves the assertion.
Including all CM abelian factors does not change this
quantifier. Up to isogeny their fields, types and
multiplicities give only countably many possibilities.
The inverse to an isogeny on rational cohomology is algebraic.
\end{proof}

\begin{cor}\label{r:cor:hgdwork}
For very general $\psi\in\C$ the rational Hodge conjecture
holds for all finite products of Dwork hypersurfaces
\[
 X_{n,\psi}:\quad X_1^n+\cdots+X_n^n=
                        n\psi X_1\cdots X_n\subset\PP^{n-1},
                    \qquad n\ge3 ,
\]
including products of different dimensions at the same
parameter. It also holds with independent very general
parameters. In even dimension the volume of the varying
diagonal-invariant summand is algebraic on the corresponding
power at every smooth member.
\end{cor}

\begin{proof}
The relation is $(1,\ldots,1,-n)$ with normalized value
$\psi^{-n}$. Section~\ref{r:sec:recover} identifies every nonzero primitive character space with a geometric hypergeometric summand up to a constant Fermat line and Tate twist. Apply Theorem~\ref{r:thm:hgtensor} and include the ambient Tate classes. The countably many finite products admit one common very general set.
For the volume on each smooth fibre apply
Proposition~\ref{c:kp:flagsupport} with $k=n-1$. Its support has
codimension $(n-1)(n-2)/2$, equal to half the middle degree on
that power. The classes of the top-dimensional components of
the support span the image in this degree.
\end{proof}

\section{Recovering each primitive Dwork character}\label{r:sec:recover}
Write \(V_b\) for the primitive character space of \(G_n\) indexed by \(b\in(\Z/n)^n\) of sum zero modulo common translation.

For $\psi\ne0$ in the smooth pencil, on the
coordinate torus of $X_{n,\psi}$ use $z_i=X_i^n$
for $1\le i\le n$, $z_{n+1}=-n\psi\prod X_i$.
The resulting quotient has group $G_n$. On this quotient use
the exponents $\alpha_i=b_i/n$, $\alpha_{n+1}=0$, up to
simultaneous changes of sign according to the character
convention. This follows by extracting the first $n$ roots
with their product prescribed. Simultaneous translation of
$b$ only contributes a finite character in the parameter.
The primitive middle cohomology injects into the open
cohomology. The coordinate sections are smooth
Fermat hypersurfaces meeting transversally. In pure middle
degree the kernel is generated by Gysin from their components,
by weights. The source degree $n-4$ is below their middle
degree, hence ambient by weak Lefschetz.

We give an inverse on the compact models in order to control
the degrees of the constant factors. Take
$Z=\overline Z_{\gamma,n,t}$ with $\gamma=(1,\ldots,1,-n)$,
$t=\psi^{-n}$. Let $j:Z_1\hookrightarrow Z$ denote the open
and closed part with
\[
             w_{n+1}^n=-n\psi\prod_{i=1}^{n} w_i .
\]
This choice of root is defined on the resolved graph. Forgetting
the last coordinate gives a projective morphism
$q:Z_1\to X_{n,\psi}$ of generic degree $n$, since the other
coordinates cannot vanish simultaneously, and on the open
torus we adjoin one $n$-th root. The full diagonal group
$\mu_n^{n+1}/\mu_n^{\rm diag}$ permutes the $n$ labels
transitively. Its stabilizer $H$ at this label consists of
the classes with $\prod_{i=1}^n\zeta_i=1$ and acts on the
target through $G_n$. Choose the character convention so that
$\alpha|_H$ acts on $q^*V_b$. Averaging over the group gives
\[
      j^*e_\alpha j_*=\frac{1}{n}e_{\alpha|_H},\qquad
      q_*j^*e_\alpha j_*q^*=\mathrm{id}_{V_b}
                        \quad\text{on }V_b .
\]
The entire boundary of $Z_1$ maps to the coordinate boundary.
Its image in middle cohomology under $q_*$ is therefore ambient.
The projection formula now places $e_\alpha j_*q^*V_b$ in
the orthogonal complement of the dual boundary summand. In
particular no assumption on Hodge classes of the boundary of
the larger cover is needed.

Apply the comparison in Proposition~\ref{r:prop:hgcover} to
these characters. The two end lists are the $b_i/n$ and
the complete list of $n$-th roots in exponent notation.
In the case of a pulled-back Kummer character, deleting the
corresponding one-dimensional constituent first removes one
identical entry from both lists. After all cancellations
the residual rank is
\[
                n-\#\{b_1,\ldots,b_n\}.
\]
This counts the admissible translations at the Fermat point.
By constancy of $\dim V_b$ the split injection therefore
identifies $V_b$ with the entire nonboundary summand of that
character.

\section{Generalized supports on Dwork powers}
\label{r:sec:hggdwork}

We return to the original hypersurfaces. The exterior powers of
the invariant summand have geometric supports given by incomplete
flags. For a sextic fourfold, controlling the remaining characters
also requires two different K3 surfaces. We give both constructions.

\begin{thm}\label{r:thm:hggdwork}
At a common very general parameter, finite products of
$X_{n,\psi}$ with $3\le n\le6$ satisfy the rational and generalized
Hodge conjectures, allowing arbitrary repetitions. The specified
smooth toroidal mirror models of these degrees may be included.
The same assertions hold for independent very general parameters.
The diagonal-invariant primitive summands of Dwork hypersurfaces
of arbitrary degrees may be included as extra tensor factors.
These statements require no general Hodge theorem for CM
abelian varieties.
\end{thm}

\subsection{The invariant summand in all dimensions}

We will use the following elementary rule. In degree $j$
say that a subspace has a support of level at most $a$
if it is supported in codimension at least $(j-a)/2$,
where $a\equiv j\bmod2$. This property is preserved by
algebraic correspondences with the appropriate change of
degree, and adds under tensor product. By resolution,
localization and purity the supported part is supplied by
Gysin maps from resolutions of subvarieties of codimensions
$c\ge(j-a)/2$. Composing such a map with a correspondence
raising degree by $2p$ gives a cycle whose projection to the
target has codimension at least $c+p$. One can equivalently
use resolutions of a stratification and strictness of weights.
We will use the rule over a splitting field. Finite unions
of supports give the same conclusion for sums and for rational
subspaces after descent.

\subsection{The low-rank characters through the sextic}
\label{r:sec:hglow6}

Retain $V_b$ from Section~\ref{r:sec:recover} and suppose
$3\le n\le6$. We work over a cyclotomic splitting field
at $\psi\ne0$ with $\psi^n\ne1$, and take rational orbits
as above. In this subsection we omit the invariant character.
Write $k=\dim V_b$. Lists in the table are written in residues
modulo $n$. Thus $445$ denotes $(4/6,4/6,5/6)$ for $n=6$.
In a given row the entries are paired in the displayed order.

\begin{prop}\label{r:prop:hglow6}
The nonconstant systems of ranks $1\le k\le3$ with infinite
monodromy are as follows, up to simultaneous translation and
negation of the lists. In the first row $\{a,-a,c,-c\}$
is the set of nonzero residues modulo five.
\[
\begin{array}{c|c|c|c|c}
 n&R&S&\text{connected group}& V_b\\ \hline
 5&(0,0)\ \text{or }(a,-a)&(c,-c)&\SL_2&U(-1)\\
 6&22&01&\SL_2&U\otimes L(-1)\\
 6&345&012&\SO_3&T(-1)\\
 6&444&012&\SO_3&T(-1)\\
 6&111&024&\SO_3&T(-1)\\
 6&445&013&\SL_3&T(-1)
\end{array}
\]
Here $U$ denotes $E_{R,S}(\psi^{-n})$ in rank two,
$T$ the corresponding space in rank three, and $L$ one
character in the first cohomology of the elliptic curve
with affine equation $y^6=x(x-1)^2$. Negation conjugates
the entire row. The displayed identifications and their
inverses are algebraic. Each omitted finite system in
this rank range has an algebraic basis up to Tate twist.
\end{prop}

\begin{proof}
Let $S$ consist of the residues missing from $b$ and let
$R$ remain on deleting one occurrence of each present
residue. By Section~\ref{r:sec:recover} we have
\[
 |S|=|R|=k,\qquad
 \sum R=\sum S-\sum_{i\in\Z/n}i\quad\text{in }\Z/n .
\]
The injection into the varying summand of the root model
there is an isomorphism onto it, since this summand too
has rank $k$ by \eqref{r:eq:unsuspended}. In particular
the comparison is
\begin{equation}\label{r:eq:hglowconstant}
 V_b\simeq E_{R,S}(\psi^{-n})\otimes
      \mathcal J\big((\half)^{\sqcup(n-1)},\boldsymbol{\eta}\big)(k),
 \qquad \boldsymbol{\eta}=(\rho_i-\sigma_i)_i .
\end{equation}
We suppress scalar lines from finite choices of roots.
The same comparison holds for the invariant character
when it is needed.

Rank one is finite and requires $n$ even by disjointness.
Two distinct present residues are impossible for prime
$n$, since after translation the sum would be a nonzero
residue times a multiplicity strictly between zero and $n$.
For $n=4$ the two present residues must be opposite on
the circle, each with multiplicity two, giving interlacing
lists. For $n=5$ translate the two missing residues to
$c,-c$. The sum condition gives the first row. Neither
possibility interlaces, and the same is true after
conjugation.

For $n=6$ two missing residues can be taken to be $01,02$
or $03$. The permitted remaining pairs are respectively
$22$ or $55$, then $14$, then $15$ or $24$. The last
three pairs interlace with their respective missing lists
under both embeddings. The pair $55$ with $01$ is the
negative of the displayed row after translation.
For three missing residues the cyclic gaps, up to reversal,
are $(1,1,4),(1,2,3),(2,2,2)$. The sum condition gives
\[
\begin{array}{c|ccc}
 S&012&013&024\\ \hline
 R&345,\ 444&445&111,\ 333,\ 555,\ 135 .
\end{array}
\]
In the last column the three repeated triples are translates
and $135$ interlaces. The other pairs do not interlace.
These tests use the Beukers--Heckman interlacing criterion \cite[Theorem 4.8]{BH} at every coefficient embedding. For the finite systems the
exceptional exponent is $\half$. In
Theorem~\ref{r:thm:hgfinite} and \eqref{r:eq:hglowconstant}
the two lists $\boldsymbol{\eta},-\boldsymbol{\eta}$ cancel and all remaining exponents
are halves in even number. The inverse pairs give the
claimed Tate generators.

None of the infinite rows has a common nonzero translation
period. In rank three simultaneous centring
\eqref{r:eq:hgcentred} holds for the first three triples.
For $445$ even the two multiplicities in $R$ would require
different centres. Lemma~\ref{r:lem:hgcomplexsingle} therefore
gives exactly the displayed groups.

For the first row the list $\boldsymbol{\eta}$ is an inverse pair.
In rank three the successive difference lists are
$333,432,153,432$ modulo six. Thus in each case all
entries of the Jacobi factor pair off. In rank two
for the sextic one has $\boldsymbol{\eta}=21$. After removing four
halves against the twist, the remaining line is
$\mathcal J(1/6,2/6,3/6)=L(-1)$. The corresponding
cyclic quotient of the Fermat curve is the displayed
curve, by the three local exponents, and Riemann--Hurwitz
gives genus one. Pullback and normalized trace give both
maps. These computations prove the table.
\end{proof}

\subsection{Algebraic generators in degrees three through six}

\begin{lem}\label{r:lem:hgsexticTate}
A Jacobi line with exponents in $\tfrac16\Z/\Z$ that is Tate
is generated by an algebraic cycle with coefficients in $\Q(\zeta_6)$.
The same holds after a Tate twist, and for its dual.
\end{lem}
\begin{proof}
Remove inverse pairs using \eqref{r:eq:mellinjoin}. If a chosen
pair $a,b$ is not inverse, insert the inverse pair
$a+b,-a-b$ and split off the triple $a,b,-a-b$. Induction
writes the line, up to Tate twists and algebraic isomorphism,
as a product of character lines in the first cohomology of
Fermat sextic curves. The entries of a triple are nonzero and
sum to zero. Its character differs from its conjugate, since
three nonzero exponents fixed by conjugation would all be
$1/2$. A triple and its conjugate have the two opposite
weight-one types. For a Tate product the two types occur
equally often. Pair opposite types. The corresponding
coefficient projectors on each product of two curves pick out
lines of type $(1,1)$, also at the conjugate embedding. The
Lefschetz $(1,1)$ theorem on the rational orbit, followed by
the projectors, gives an algebraic generator. The same applies
to the dual pair. Their products and the inverse comparison
isomorphisms prove the assertion.
\end{proof}

\begin{lem}\label{r:lem:hglowgenerators}
In the infinite rows of Proposition~\ref{r:prop:hglow6}, the
normalized modules $U,T$ have respectively the Hodge types
$(1,0),(0,1)$ and $(2,0),(1,1),(0,2)$, each once at each
embedding. After removal of the indicated Tate twists and the
factor $L$ or $\bar L$, their evaluations, invariant forms and
volumes, as applicable to the connected groups in the table,
have algebraic generators and algebraic dual generators.
The comparisons within a joint monodromy class are algebraic
on the normalized modules.
\end{lem}
\begin{proof}
The circular walk in Proposition~\ref{r:prop:hodge-level-walk} has range
respectively two and three in these rows. There are two or
three consecutive upward steps in the cyclic list, counting
multiplicities. At the conjugate embeddings the same holds.
The dimensions one and two of the clean models of
Lemma~\ref{r:lem:hgopen} fix the translations of the indices.

Duality on the clean models gives evaluation and coevaluation.
For the determinant of $U$, apply Lefschetz $(1,1)$ on a
product of two curves. For $T$ the determinant in
\eqref{r:eq:hgdetgeneral} is a sixth-root Jacobi line with a
Tate twist. Its Hodge type is $(3,3)$ at each embedding by
the calculation of the three types. Apply
Lemma~\ref{r:lem:hgsexticTate} to this line and its dual.
In the three $\SO_3$ rows, the involution $x\mapsto2-x$
on residues preserves the paired lists up to simultaneous
permutation. This identifies the conjugate $T$ algebraically
with $T$ after trivializing a finite parameter character, by
Lemma~\ref{r:lem:hgsort}. Duality then supplies the symmetric
form and its inverse. Any equal-rank identification in the
sextic is made by translations, pairing changes and duality.
A pairing change between normalized models has a comparison
line of type $(0,0)$ by equality of the two extremal Hodge
indices. Lemma~\ref{r:lem:hgsexticTate} applies if this line is
needed. For the quintic the four models in
Section~\ref{q:section} are compared only with repetitions of
the same model by coordinate permutations and duality.

The sole unequal-rank comparison within the table is between
$22,01$ and $444,012$. Apply
Theorem~\ref{r:thm:hgclausen} to $22,01$. Its resulting
lists $444,201$ are simultaneously permuted to $444,012$,
since the first list is constant. The remaining character
$\ell(t)$ is finite and trivialized after a finite base
change. At a fixed parameter it is supplied by the point of
the resulting root cover. Use the algebraic trivialization of
$(\det U)(1)$ to identify the resulting $T$ with $\Sym^2 U$.
The comparison and its inverse are algebraic.
\end{proof}

\begin{prop}\label{r:prop:hgmixedgenerators}
At the parameters of Theorem~\ref{r:thm:hggdwork}, all
Hodge classes on its stated tensor products are algebraic
without the general CM Hodge theorem. Over a cyclotomic
splitting field, every equivariant map for the connected
monodromy group between words in the normalized moving
modules is induced by algebraic correspondences. The two
weights determine the Tate twist.
\end{prop}
\begin{proof}
We complete the list of moving modules. For the sextic, a
nontrivial rank-four character has exactly two distinct
entries. Translate one entry to zero and write $j$ for the
other and $a$ for its multiplicity. The relation $6\mid ja$
gives only $j=3,a=2$ and $j=2,a=3$ up to translation and
negation. The first pair of lists is $0003,1245$. By
Corollary~\ref{r:cor:hgcompare} and the five halves in the
Dwork comparison it is the summand of
Corollary~\ref{r:cor:hgk3a} with twist $(-1)$. The second
pair is $0022,1345$ and is treated in
Proposition~\ref{r:prop:hgk3b}. They are inequivalent by the
multiplicities at zero. Proposition~\ref{r:prop:hglow6} gives
the smaller ranks. The finite systems and the ambient
cohomology have algebraic Tate bases.

All invariant modules and all listed infinite systems are
primitive. For distinct degrees the sets of points at which
local conjugation on the connected monodromy Lie algebra is
nontrivial are $\{\psi:\psi^n=1\}$. This distinguishes the
systems even at a common parameter by
Theorem~\ref{r:thm:hgcomplexjoint}. In a given degree, the
invariant system has no further comparison with the other
modules. The only possible unequal-rank comparison has ranks
two and three, and in degree four the nontrivial systems are
finite. A match with just one simple ideal of a rank-four
orthogonal module is impossible because the local reflection
exchanges its two ideals. Thus joint monodromy is the product
of the connected groups with the identifications from
Lemma~\ref{r:lem:hglowgenerators}. For independent parameters
one takes the product of the monodromy groups.

On an invariant module the pairing and its inverse are
algebraic by the projected diagonal. In odd rank its volume
comes from the point source in Theorem~\ref{c:kt:short} at
$k=s$ and the algebraic comparison of
Section~\ref{c:ks:zero}. In each of the two rank-four K3
models, use the algebraic comparison with
$H^1(E)\otimes H^1(F)$ of Lemma~\ref{r:lem:hgk3split}.
The actions of the two symplectic planes give the vector
representation of $\SO_4$. The first fundamental theorem for
the two planes supplies all invariants, hence in particular
the pairing and volume of this vector representation, by
polarizations and their inverses. These tensors are algebraic
on the elliptic curves and are transported by the K3
correspondences. This argument also supplies the projections
onto the two parts of the exterior square. The remaining
forms, volumes and comparisons are those of
Lemma~\ref{r:lem:hglowgenerators}. The first fundamental
theorems for the resulting product of classical groups now
represent every equivariant map between normalized tensor
words by algebraic correspondences. The normalized Hodge
circle preserves these forms and volumes. It lies in this
product, so a map preserves Hodge differences and becomes
a Hodge morphism with the appropriate Tate twist.

At a very general point a rational Hodge class is invariant
under connected monodromy by Lemma~\ref{lem:very-general-monodromy}.
In a split word the moving invariants are
Tate by the preceding calculation. The only constant factors
left apart from Tate twists are $L$ or $\bar L$ from the
sextic. The word $L^{\otimes u}\otimes\bar L^{\otimes v}$
has Hodge difference $u-v$, up to simultaneous change of sign.
It can contribute to a Hodge class only if $u=v$. In this case
cancel the pairs by the elliptic polarization and its inverse.
Taking rational coefficient components proves the assertion
with rational coefficients. The argument also allows the
specified toroidal mirror models. The vector
$(1,\ldots,1,-n)$ satisfies the coprimality condition across
opposite signs in Proposition~\ref{r:prop:gamma}. On its
smooth toroidal model the cohomology besides the moving piece
has an algebraic Tate basis. The quotient graph identifies
the moving piece with the invariant primitive module of the
original hypersurface. All the preceding correspondences act
on it and on its products.
\end{proof}

\begin{prop}\label{r:prop:hglowlevels}
For tensor words in the preceding table at a very general
parameter, each irreducible Hodge constituent admits a
geometric source of dimension equal to its level.
For one connected simple factor the required dimensions
before adjoining the constant characters are
\[
\begin{array}{c|c|c}
\text{group}&\text{highest weight}&\text{dimension of source}\\ \hline
\SL_2&a\omega_1&a\\
\SO_3&j\ \text{times the defining highest weight}&2j\\
\SL_3&a\omega_1+b\omega_2&2(a+b).
\end{array}
\]
Add these numbers over independent factors. For a common
constant part $L^{\otimes u}\otimes\bar L^{\otimes v}$
add $|u-v|$ just once.
\end{prop}
\begin{proof}
The Hodge types and algebraic generators are given by
Lemma~\ref{r:lem:hglowgenerators}. Lemma~\ref{r:lem:hgopen}
realizes $U$ on a curve and $T$ on a surface.

For $\SL_2$ use $\Sym^a U$ on a product of $a$ curves.
For $\SO_3$ take the Cartan component of $T^{\otimes j}$,
and for $\SL_3$ take that of
$T^{\otimes a}\otimes\bar T^{\otimes b}$. These give the
indicated products of surfaces. Their extreme Hodge differences
are $\pm a,\pm2j,\pm2(a+b)$, respectively. The Hodge
circle has exponents $1,-1$ on $U$ and $2,0,-2$ on $T$,
and the tensor of highest weight vectors belongs to the
Cartan component for the corresponding dominant ordering.
Here the Hodge circle lies in the displayed groups by the
forms and volumes just computed. Each of these components
and all copies in other words are reached by algebraic
maps with Tate shifts. This follows from Proposition~\ref{r:prop:hgmixedgenerators},
applied to the Hom spaces. The same applies to the reverse maps.
Cancel $L\otimes\bar L$ by duality and
use one elliptic curve for each remaining character. Its
contribution has one fixed difference of absolute value
$|u-v|$. The moving part attains both opposite extremes
at every embedding, proving the level formula.

At a very general point, connected monodromy preserves every
rational Hodge substructure by Lemma~\ref{lem:very-general-monodromy}.
Conversely the
constituents just described are stable under the Hodge
circle. Thus the split calculation gives the levels
of rational orbits, with the same levels on conjugate
copies. The rational Hodge projector itself is algebraic
by Proposition~\ref{r:prop:hgmixedgenerators}. Composing with this projector
and taking rational coefficient components of the correspondences
gives the claimed rational sources, also for substructures
inside multiplicity spaces. For a constituent of degree $w$
and level $e$ this realizes its twist by $(w-e)/2$ in
degree $e$ of the source. Projecting the correspondences
to the target gives support in codimension $(w-e)/2$.
\end{proof}

\subsection{A split rank-four summand on a double sextic}
\label{r:sec:hgk3a}

Write $U_\Q$ for the rational hyperbolic plane.

\begin{lem}\label{r:lem:hgk3split}
Let $X$ be a projective K3 surface and let $T\subset H^2(X,\Q)$
be a sub-Hodge structure containing $H^{2,0}(X)$ after extension
of scalars. Suppose that the cup form on $T$ is isometric to
$U_\Q^{\oplus2}$. There exist elliptic curves $E,F$ and
algebraic correspondences in both directions inducing
\[
             T\simeq H^1(E,\Q)\otimes H^1(F,\Q).
\]
In particular $(\bigwedge^2 T)(1)$ is a summand of $H^2(E^2\amalg F^2,\Q)$
by algebraic correspondences.
\end{lem}

\begin{proof}
The projector onto $T$ is algebraic. Its orthogonal complement
in degree two is spanned by divisors by the Lefschetz $(1,1)$
theorem, so one can subtract its projector, formed with the
inverse intersection matrix, from the degree-two projector.

Take two rational symplectic planes $(V_i,\psi_i)$.
The form $-2\psi_1\otimes\psi_2$ on $V_1\otimes V_2$ is split,
and its null quadric is the locus of decomposable tensors.
Under a rational isometry the period line therefore has the
form $\C(u_1\otimes u_2)$. Positivity against its conjugate
implies that the two numbers $i\psi_j(u_j,\bar u_j)$ have
the same nonzero sign. Applying a rational map of determinant
$-1$ on each plane if necessary, take both positive. The resulting
weight-one structures on the planes are the first cohomologies
of elliptic curves $E,F$, by choosing symplectic lattices.

Blow up the sixteen points of order dividing two on $E\times F$
and take the quotient by inversion. Pullback to the blowup
and pushforward to the Kummer surface multiply the form on
$H^1(E)\otimes H^1(F)$ by two, since inversion acts trivially
there. Half the transposed correspondence is an inverse on
the image. Thus the form on this image is precisely
$-2\psi_1\otimes\psi_2$, with the minus sign from the cup
product. The isometry of subspaces just constructed preserves
periods. Both ambient rational K3 lattices are isometric, so
Witt's extension theorem extends it to an isometry of their
second cohomologies. This is a Hodge isometry since the
orthogonal complements are of type $(1,1)$. By Buskin's theorem \cite[Theorem~1.1]{Buskin}, it and its inverse are algebraic.

Writing $V_1=H^1(E)$ and $V_2=H^1(F)$ now gives
\[
 (\bigwedge^2 T)(1)\simeq
                \Sym^2 V_1\oplus\Sym^2 V_2 .
\]
The other factor in each term before twisting is
$\bigwedge^2 V_j=\Q(-1)$. Permutations with the cohomological
signs and the diagonal pairings on the elliptic curves realize
the decomposition and its inverse.
\end{proof}

\begin{cor}\label{r:cor:hgk3a}
Let $\gamma=(1,1,2,2,-6)$, so that
$R=\tfrac16(0,0,0,3)$ and $S=\tfrac16(1,2,4,5)$.
For every $t\in \mathcal B$, $P_\gamma(t)$ admits the elliptic
realization of Lemma~\ref{r:lem:hgk3split}. Its exterior square
in degree four is supported in codimension one, which is optimal.
\end{cor}

\begin{proof}
Set the last coordinate in \eqref{r:eq:hggamma} equal to $-1$.
The remaining coordinates satisfy
\[
 x+y+z+w=1,\qquad xy z^2 w^2=t/2916.
\]
Putting $u=(x-y)zw$ gives an isomorphism onto the open
$z_0=1$, $zw\ne0$ of the double plane
\[
         u^2=f^2-(t/729)z_0^6,\qquad f=zw(z_0-z-w).
\]
The sum and difference recover $x,y$, both nonzero.
The two branch cubics $f=\pm\sqrt t\,z_0^3/27$ are smooth.
On $z_0=1$ the only critical point of nonzero value is
$z=w=1/3$, of value $1/27$. At the three intersections at
infinity $f,z_0$ are local parameters in an affine frame.
Thus the double plane has precisely three singularities
of type $A_5$, by the equation in $u-f,u+f,z_0$.
Its minimal resolution $X_t$ is a K3 surface. The
double cover has trivial dualizing bundle and structure sheaf
with direct image $\OO\oplus\OO(-3)$ on the plane, and the
singularities are rational and crepant. Successive blowups
of the relative singular loci resolve these local equations
simultaneously over $\mathcal B$.

The kernel of restriction in degree two is spanned by the
boundary divisors and contains the pullback of a line at
infinity of square two. It is nondegenerate by the Hodge
index theorem. Its orthogonal complement $T$ realizes
$W_2H^2(X_{\gamma,t})$ and contains the period. Its rank
is four by Proposition~\ref{r:prop:gamma}. The comparison with
$P_\gamma(t)$ on the model used there is algebraic in both
directions, by closing the graph on the common open and
projecting. In fact both graph maps induce the identity
after restriction modulo the boundary.

Let $A=T_0$, $B=T_\infty^{-1}$ on $T$, with the conventions
of Lemma~\ref{r:lem:hglarge}. They preserve the cup form $Q$.
By \eqref{r:eq:unsuspended} and Lemma~\ref{r:lem:hgopen}
the spectra are disjoint and
$\rk(B-A)=1$. Hence every eigenspace of $A$ has dimension
one, and $N_{\mathrm{mon}}=\log(A^2)$ satisfies $N_{\mathrm{mon}}^3=0$, $N_{\mathrm{mon}}^2\ne0$.
Its square has isotropic image since $N_{\mathrm{mon}}$ is skew-adjoint.
The characteristic polynomial of $B$ is $X^4+X^2+1$.
Thus $B-B^{-1}$ is skew-adjoint of determinant $9$.
The alternating form $Q((B-B^{-1})\,\cdot,\cdot)$ has square
determinant, so $\det Q$ is a rational square.
Splitting off a hyperbolic plane leaves a binary form of
determinant class $-1$, also hyperbolic. This proves the
required splitting on the rank-four system, including at
points of Picard jump. At a very general point $T$ is the
transcendental lattice over $\Q$. The connected monodromy
is $\SO_4$ by Lemma~\ref{r:lem:hglarge}, so its standard module
has no nonzero vector fixed by a finite-index subgroup. Any
rational $(1,1)$ class at a very general point would have
finite orbit, by negativity on the $(1,1)$ part of $T$ and
preservation of the integral lattice.

The source of the twisted exterior square is a surface by
Lemma~\ref{r:lem:hgk3split}. Its untwisted correspondence to
$\overline X_{\gamma,t}^{\,2}$ has dimension three, giving
the asserted support. The nonzero $(3,1)$ part precludes
codimension two.
\end{proof}

\subsection{The sextic character with two triples}
\label{r:sec:hgk3b}

Write the exponents in units of $1/6$. Consider
\[
           R=(0,0,2,2),\qquad S=(1,3,4,5).
\]
Simultaneous translation by $-1$ gives the rational spectra
$R'=(1,1,-1,-1)$ and $S'=(0,2,3,4)$. Their signed difference is
$2\Phi_6-\Phi_3-C_2$. Write $\Gamma$ for its reduced gamma vector.
It has positive entries $6,6,1,1,1$ and negative entries
$-3,-3,-3,-2,-2,-2$. Denote the weight-two normalization by
$P=P_\Gamma(t)(3)$. It is irreducible with connected monodromy
$\SO_4$ by Lemma~\ref{r:lem:hglarge}. The spectrum
at zero has two Jordan blocks of size two with different
eigenvalues, so the monodromy is infinite. Its Hodge numbers
are $1,2,1$ by Proposition~\ref{r:prop:hodge-level-walk}.
The gamma model has dimension eight. Two successive quotients
of curves give a surface source for the two halves of
$\bigwedge^2 P$ after twisting.

\begin{prop}\label{r:prop:hgk3b}
At a very general parameter the normalized summand $P$ is
realized on a K3 surface, and has the split rational form
$U^2$, where $U$ is the hyperbolic plane. Its exterior
square, twisted by one, has an algebraic source of dimension
two. The character of the sextic Dwork fourfold specified
by $R,S$ is $P(-1)$ after extension of coefficients.
\end{prop}
\begin{proof}
Use first the following direct sum $V'$ on the punctured line.
\begin{enumerate}
\item Push $[1-y]^{1/3}$ down by $x=1-y^2$.
\item Use $[1-v]^{\half}$ on the second line.
\item Use $[w]^{1/3}[1-w]^{\half}$ on the third line.
\end{enumerate}
The first term has end lists $(0,2)$ and $(1,4)$ since the
pole at infinity has order two. Its nonzero finite defect
is a single transposition at one. The other end pairs are
$(0,3)$ and $(2,5)$ and both interior exponents are halves.
The total lists are $R,S$, with $I(V')$ three halves.
Corollary~\ref{r:cor:hgcompare} identifies $T_{V'}(t)$ with
$P(t)$ over a splitting field. In the Dwork character
calculation of Proposition~\ref{r:prop:hgcover} we may use
a polynomial of degree six with simple critical points
and distinct critical values. The character on its source
has nontrivial exponents only at zeros, and is trivial at
infinity. Thus the interior list is five halves, and the
same comparison identifies the varying character with
$P(-1)$. There is no constant complement in the primitive
character. The rank of the primitive character at the
Fermat member is the number of translations of the six
entries avoiding zero, here four. This equals the varying
rank.

In the top product for $V'$ exactly one copy of each term
occurs, by the one-dimensional thimble argument of
Lemma~\ref{r:lem:hgsort}. On the ordered open we have
$(1-y^2)vw=t$. Adjoin $z$ with $z^3=(1+y)v$.
The cubic character in the product is that of
$(1-y)w=t/z^3$ in the root notation, i.e.\ a nontrivial
character on this cubic cover. Up to the choice of a
constant root of $t$, the surface for the remaining sign
is
\[
       H^2=z(1-v)(2v-z^3)\big((2z^3-t)v-z^6\big).
\]
$w=tv/(z^3(2v-z^3))$ and one multiplies
$(1-v)(1-w)$ by $z^4(2v-z^3)^2$. Equivalently, on this
open $H=z^2(2v-z^3)\sqrt{(1-v)(1-w)}$. Thus the comparison
gives a nonzero map into the degree-two cohomology of
a smooth model, in one primitive cubic character. Here
one can take $A^3=1-y$, $B^3=w$, $C^2=1-v$, $E^2=1-w$
on the common open, and set $z=\kappa/(AB)$ with
$\kappa^3=t$ and $H=z^2(2v-z^3)CE$. The root quotient is
by the kernel of $(a,b,c,e)\mapsto(ab,ce)$ on
$\mu_3^2\times\mu_2^2$. The pullback of trace is the sum
of its six elements, hence six times the identity on the
chosen character in lowest weight.
One may take the graph closures on any smooth projective
models. In degree two the ambiguity along the boundary
consists of divisor classes, which receive no maps from
the simple varying $P$ at a very general point.

Put $Z=z^3$, $a=-2z(2Z-t)$ and set
\[
                 X=a(v-1)/z^4,\qquad Y=aH/z^6 .
\]
The equation becomes
\[
        Y^2=X(X+2D-4-t)(X+2D-4),\qquad D=Z+t/Z .
\]
The deck transformation $(z,v,H)\mapsto
(\zeta_3 z,v,\zeta_3^2H)$ fixes $X,Y$.
Choose $\kappa^3=t$. The involution $z\mapsto\kappa/z$
fixing $X,Y$ interchanges the two nontrivial cubic characters.
Consequently trace to the quotient is injective on the
chosen summand, since pullback of trace there is $1+\iota$
and its two terms lie in distinct characters. These operations
can be made on an equivariant smooth model, or on degree two
modulo divisors. The quotient has the displayed equation with
\[
                   D=u^3-3\kappa u,\qquad u=z+\kappa/z .
\]

Its minimal resolution is a K3 surface. For details,
compactify the line bundle $\OO_{\PP^1}(4)$ with fibre
coordinate $X$ by the negative section $O$ on $\mathbb F_4$.
The double cover is branched in $O$ and three graphs of
sections of this bundle. With $F$ a ruling fibre the branch
class is $O+3(O+4F)=-2K_{\mathbb F_4}$. At a finite point
only two smooth graphs can meet, giving rational double
points. At infinity use $s=1/u$ and $s^4X$. Two graphs
have contact four, and the third is transverse to both.
The double cover has type $D_{10}$ there. The local
branch is a smooth transverse branch and two branches
with contact four, equivalent analytically to
$x(y^2-x^8)=0$ by taking the transverse equation as $x$
and centring and scaling the other two graphs. Hence the
resolution has trivial canonical bundle and irregularity
zero by the double cover formula.

Expansion in a rational coefficient basis gives a nonzero
rational algebraic map from $P$ to this K3. At a very general
point $P$ is simple, since its connected monodromy acts
irreducibly and fixes its Hodge endomorphisms. Its image
is the transcendental part of the K3, by simplicity of the
latter. The two forms are proportional by the scalar
centralizer. On $P$ itself a suitable power of the local
monodromy at zero is $1+N_{\mathrm{mon}}$ with $N_{\mathrm{mon}}^2=0$ and rank two.
Its image is totally isotropic, since $N_{\mathrm{mon}}$ is skew adjoint.
Thus the rational form is split. The assertion follows by
Lemma~\ref{r:lem:hgk3split}, using the transpose divided by
the scale for the inverse of the comparison.
\end{proof}
\subsection{Combining the supports}

\begin{proof}[Proof of Theorem~\ref{r:thm:hggdwork}]
Proposition~\ref{r:prop:hgmixedgenerators} proves the ordinary
conjecture and identifies the moving modules and their algebraic
comparisons. It remains to realize each constituent at its Hodge
level. The specified toroidal mirrors use the same invariant
modules, along with Tate summands supplied by algebraic cycles.

For the rank-two and rank-three rows the sources are those of
Proposition~\ref{r:prop:hglowlevels}. The standard $\SL_2$
representation comes from a curve. The defining $\SO_3$
representation and the two fundamental $\SL_3$ representations
come from surfaces, using the dual of $T$ for the second
$\SL_3$ weight. In the linked rank-two and rank-three rows
one uses the single $\SL_2$ factor and the comparison with
$\Sym^2 U$. This gives the stated levels also for words in
which both linked rows occur.

For the two rank-four summands use the normalized standard
module of $\SO_4$. Its two simple factors, on the spin
cover, act on it by the tensor product of two planes. Its
Hodge differences $2,0,0,-2$ give dominant cocharacter
$(1,1)$ for those planes. The three basic representations
of highest weights
\[
                        (1,1),\quad (2,0),\quad (0,2)
\]
have level two. The first is on the K3 and the others
are the halves of the exterior square, supplied on surfaces
after twisting as just proved. Every dominant $(a,b)$ in
the tensor category of the vector representation has
$a,b\ge0$ of the same parity. Subtract $\min(a,b)$ copies
of $(1,1)$ and use the even remainder on one side. The
corresponding Cartan component therefore has a support
of level $a+b$, its exact level.

On the invariant module of rank $s$ the group is
$\Sp_s$ for even $s$ and $\SO_s$ for odd $s$. Its dominant
Hodge exponents are $s-1,s-3,\ldots$ down to the last
positive one. In either case all dominant weights occurring
in the tensor powers are sums of the columns
\[
          \epsilon_1+\cdots+\epsilon_k,\qquad
                   1\le k\le\lfloor s/2\rfloor ,
\]
where $\epsilon_i$ are the standard torus coordinates. In
odd orthogonal type the last column is twice the spin weight.
Each column occurs in the corresponding exterior power, with
largest Hodge difference $\sum_{i=1}^k(s-2i+1)=k(s-k)$.
By Lemma~\ref{c:kp:flagsupport} the exterior power has support
of that level. For any sum of columns the Cartan component
attains the sum of their largest differences, and the product
of the supports has the required codimension. This argument
uses no generalized conjecture for the supporting varieties.

All copies of the Cartan components in other tensor words are
reached by the algebraic intertwiners of
Proposition~\ref{r:prop:hgmixedgenerators}.
Keep the constant characters $L,\bar L$ separate and give
each map the Tate twist determined by the two weights. In
particular the truncated flag supplies the column of each
invariant module in arbitrary degree, even when that module
is adjoined to the full cohomology of a different low-degree
hypersurface. No additional constant factor is introduced by
this comparison.

Take an arbitrary rational sub-Hodge structure $B_{\mathrm{Hdg}}$ of a fixed
degree at a very general parameter. Connected monodromy
preserves it by Lemma~\ref{lem:very-general-monodromy}.
Project it onto a word and then onto isotypic
pieces for the moving groups. The projections preserve Hodge
type. In each piece the constant line has one Hodge difference
$u-v$, where $u,v$ count $L,\bar L$. In the moving module
both extreme differences occur, say $\pm \ell_{\mathrm{mov}}$. Every nonzero
projection of $B_{\mathrm{Hdg}}$ to that piece contains a full copy as
a representation. Since the Hodge circle on the moving
module belongs to the group, the two differences
$u-v\pm \ell_{\mathrm{mov}}$ both occur in it. Thus the level of $B_{\mathrm{Hdg}}$ is at
least $\ell_{\mathrm{mov}}+|u-v|$. Cancel opposite elliptic factors by the
pairing and use $|u-v|$ copies of the elliptic curve for
the rest. The preceding products of supports and the
transport rule give support of level at most $\ell_{\mathrm{mov}}+|u-v|$
for the whole piece. Take the union over the nonzero
projections and descend the vanishing after restriction
to rational coefficients. This proves the theorem.
\end{proof}
\section{Proof of the mixed-product theorem}

\begin{proof}[Proof of Theorem~\ref{headline:c}]
For products of quintics and their specified mirrors,
Theorem~\ref{q:powers} gives both conjectures directly. For mixed
products in degrees three through six apply
Theorem~\ref{r:thm:hggdwork}. It also permits the diagonal-invariant
primitive summands in arbitrary degrees as tensor factors. In
both arguments the algebraic generators and the coniveau sources
are constructed without the general CM Hodge theorem.

For arbitrary degrees Corollary~\ref{r:cor:hgdwork} gives the
ordinary conjecture for products of the original hypersurfaces.
Proposition~\ref{r:prop:dworkmirror} identifies the cohomology of
a specified mirror with the invariant primitive part of the
original hypersurface and an algebraic Tate summand. Apply this
comparison in each mirror factor. It transfers both the ordinary
conjecture and the coniveau supports, using the support rule of
Section~\ref{r:sec:hggdwork}. The invariant primitive parts and
Tate summands in this argument allow mirror factors of arbitrary
degrees in the generalized assertion. The original hypersurface
factors there have degrees between three and six.

The statements for a common parameter follow by intersecting the
very general loci for the countably many finite lists of degrees
and multiplicities. With independent parameters one uses the
complement of the countably many exceptional loci in the
corresponding finite product of parameter curves.
\end{proof}

\part{Consequences for the quintic}

\section{Standard conjectures and the Betti category}

\begin{proof}[Proof of Theorem~\ref{headline:d}]
Fix a very general Dwork quintic \(X\) and put \(Y=X^m\).
For a rational Hodge map between two cohomological degrees of
\(Y\), with a Tate twist to equalize the weights, use Poincaré
duality to write the map as a rational Hodge tensor on \(Y^2\).
Theorem~\ref{headline:c} represents that tensor by an algebraic
cycle. Apply this to the cohomological Künneth projectors and
to the inverses of hard Lefschetz. These are the Künneth and
Lefschetz standard conjectures for \(Y\).

To compare homological equivalence with numerical equivalence,
take a nonzero rational class of an algebraic cycle on \(Y\).
Semisimplicity of polarizable rational Hodge structures and
Poincaré duality give a rational class of complementary type pairing
nontrivially with it. The complementary class is algebraic by
Theorem~\ref{headline:c}. Thus the original class is numerically
nontrivial. Positivity on primitive algebraic classes is the
Hodge--Riemann bilinear relation with its usual sign. This gives
the standard conjecture of Hodge type for the numerical pairing.

Take the rigid tensor category of numerical motives generated
by \(h(X)\) and Tate objects. We correct its commutativity by the
algebraic cohomological parity projectors so that the Betti fibre
functor takes values in ordinary vector spaces. The comparison of
equivalences on the powers of \(X\) makes Betti realization faithful.
The same Poincaré duality argument realizes every Hodge morphism
between tensor constructions on \(H^*(X,\Q)\) and Tate objects by an
algebraic correspondence. This remains true on taking images of
projectors. Realization is therefore fully faithful and its essential
image is the tensor category generated by the corresponding rational
Hodge structures. The Betti fibre functor identifies their Tannaka groups.

To lift a Hodge decomposition of \(H^*(Y,\Q)\), first lift one
projector to an endomorphism \(e\) of the Chow motive \(h(Y)\).
Kimura's nilpotence theorem applies by Theorem~\ref{headline:a},
so \((e^2-e)^N=0\) for some \(N\geq1\). Choose \(p(t)\in\Q[t]\)
congruent to \(0\) modulo \(t^N\) and to \(1\) modulo
\((t-1)^N\). Then \(p(e)\) is a Chow idempotent and has the
same Betti realization as \(e\). Project onto its complementary
corner and repeat this operation for the remaining projectors.
The sum of the lifted projectors is the identity by taking the
last projector to be the remaining complement.

Finally let \(X\) be any smooth Dwork quintic. Laterveer defines
\(R^*(X^m)\) to be the rational subalgebra generated by the classes
\(\operatorname{pr}_i^*H\) and \(\operatorname{pr}_{ij}^*\Delta_X\),
where \(H=c_1(\mathcal O_X(1))\). His criterion for quintics
identifies injectivity of the cycle class map on these rings for
all \(m\) with finite-dimensionality of \(h(X)\)
\cite[Theorem 2.18 and Corollary 2.21]{Laterveer}. Apply
Theorem~\ref{headline:a} at the given smooth fibre.
\end{proof}

\begin{cor}\label{c:cor:chow-isom}
Let \(X\) be a very general Dwork quintic. For rational Chow summands
\(M\subset h(X^a)\) and \(N\subset h(X^b)\), every isomorphism between
their graded rational Betti Hodge structures lifts to a Chow
isomorphism \(M\simeq N\).
\end{cor}
\begin{proof}
Extend a Hodge isomorphism and its inverse by zero on the complementary
summands. Poincar\'e duality and the K\"unneth decomposition identify
the resulting graded Hodge maps with Hodge classes on \(X^{a+b}\).
Theorem~\ref{headline:c} gives algebraic representatives. Composing
these correspondences with the two Chow projectors gives morphisms
\(f:M\to N\) and \(g:N\to M\) with the required Betti realizations.
The endomorphisms \(gf-1_M\) and \(fg-1_N\) are homologically trivial.
Both motives are finite-dimensional by Theorem~\ref{headline:a}, so
the two differences are nilpotent \cite[Proposition~7.5]{Kimura}.
Thus \(gf\) and \(fg\) are invertible. The resulting left and right
inverses of \(f\) coincide.
\end{proof}

\appendix\part{Algebraic comparison of convolution fibres}
The determinant formula in Appendix~\ref{r:sec:mellin} identifies
the constant lines that occur in the hypergeometric comparisons.
Appendices~\ref{r:sec:compsum}--\ref{r:sec:universal} construct the
central correspondences and the projectors that remove classes from
the multiplicative boundary. Appendix~\ref{r:sec:fibrefunctor} relates
the two end filtrations of a product to those of its factors.
Proposition~\ref{r:prop:endformula-nosusp} gives the comparison used
in \eqref{r:eq:unsuspended}.

\section{The determinant of parabolic cohomology with finite coefficients}
\label{r:sec:mellin}

We enlarge the cyclotomic field \(K\) when needed to split the
finite representations and character projectors. A finite local
system has finite monodromy. The character list in this section
includes every puncture, including infinity. We write products of
local characters multiplicatively and their exponents additively
in \(\Q/\Z\). For \([v]^a\) we use the positive monodromy convention
of Section~\ref{sec:conventions}.

Let $B$ be a smooth projective connected curve of genus $b$,
$j:B^\circ\hookrightarrow B$ a nonempty open immersion, and $V$
a finite local system of rank $n$. Write $n_0=\dim H^0(B^\circ,V)$.
For each positive local monodromy, list its eigenvalues other
than one with multiplicities, viewed as characters of roots of
unity. Denote the resulting multiset by $A(V)$. Its product is
one by the surface relation. For a nonempty list $A$ of length
$s$ with product one, put
\[
 F_{A,m}=\left\{\sum_{i=1}^s X_i^m=0\right\}\subset\PP^{s-1},
 \qquad \mathcal J(A)=h(F_{A,m})_{A}(-1).
\]
Here $m$ is a common multiple of the character orders and the
subscript denotes the product character for coordinate scaling,
with the action $(g^{-1})^*$. Put $\mathcal J(\varnothing)=
\mathbf1$. This normalization gives $\mathcal J(A)$ weight $s$.
We use the same notation for a list of exponents with sum zero by
taking the corresponding multiplicative characters.
The determinant of $H^1(B,j_*V)$ has a Chow realization $D_B(V)$.
On a finite Galois cover trivializing $V$, take the
appropriate multiplicity space of $h^1$ by the finite group
projector. Take its tensor power of order $\dim H^1(B,j_*V)$
and use the geometric symmetrizer, which gives the exterior
power on degree-one realizations. The degree-one projector on
the curve uses an invariant zero-cycle of degree one.

\begin{thm}\label{r:thm:mellin}
There is an isomorphism of Chow motives with $K$ coefficients
\begin{equation}\label{r:eq:mellin}
   D_B(V)\ \simeq\ \mathcal J(A(V))\bigl(n(1-b)-n_0\bigr).
\end{equation}
In particular this applies to any finite local system on an
open subset of the affine line twisted by a Kummer character of $x-t$.
At $t$ multiply the inertia eigenvalues by the twisting scalar
and at infinity by its inverse, retaining the original eigenvalues
$1$ until after this operation. The formula also applies when
$t$ is already a puncture.
\end{thm}

For the rank-one case we use the exceptional fibre of the Abel
map as in Schoen \cite{Schoen} and the ramified construction of
OpenAI \cite[Lemma~3.4]{OpenAIGale}. See Patel and Zhang \cite{PZ}
for the unramified variant. The passage to higher rank compares
Jacobi factors under induction. Otsubo and Yamazaki give motivic
Davenport--Hasse relations in \cite[Theorem~7.2]{OY}.

\subsection{Multiplication of Jacobi factors}

We first work modulo homological equivalence. All the lines below
have algebraic duals. Poincar\'e duality pairs the indicated
projectors with the inverse characters, and the coevaluation is
given by the projected diagonal. A correspondence inducing an
isomorphism between two such lines has an algebraic inverse in
this category. Its conjugate transpose under the pairings
is nonzero in the reverse direction, and one divides by the
resulting scalar.

For $s>0$ the selected part of $H^*(F_{A,m})$ occurs in degree
$s-2$ and is a line, as can be seen from the affine fibre
$M_A=\{\sum X_i^m=1\}$. Its selected cohomology is a line in
degree $s-1$ by the join of the reduced sets of $m$ roots.
On homogenizing, the extra coordinate has trivial character,
so the selected cohomology of the compactification vanishes
by quotienting out that coordinate, which gives $\PP^{s-1}$.
The Gysin sequence identifies the affine line with the projected
cohomology of $F_{A,m}$ twisted by $(-1)$. In particular it has
weight $s$. A coordinate power map and normalized trace give
independence of $m$.

For lists $A,A'$ each with product one we have
\begin{equation}\label{r:eq:mellinjoin}
  \mathcal J(A\sqcup A')\simeq\mathcal J(A)\otimes\mathcal J(A').
\end{equation}
For nonempty lists of lengths $s,s'$ use the join of the two
projective Fermat varieties inside $F_{A\sqcup A',m}$, in the
spirit of Shioda and Katsura \cite{SK}.
Off the join, normalizing the two partial sums to $1,-1$
identifies the open with $(M_A\times M_{A'})/\mu_m$ after a
constant rescaling. Its selected cohomology has weight $s+s'$
and receives zero from the middle cohomology of the projective
variety. Remove the two vertices of the join. Their cohomology
with supports is killed by the missing coordinate characters.
The remaining join is a smooth divisor, a $\Gm$-bundle over
$F_{A,m}\times F_{A',m}$. Its selected cohomology in degree
$s+s'-4$ is the pullback of the tensor product, since all
lower selected degrees on the base vanish. Localization therefore
makes Gysin from this tensor product surjective onto the middle
line. The projective bundle of joining lines realizes this map
by a proper correspondence. In particular a pair of inverse
characters contributes $K(-1)$, since the corresponding Fermat
variety is a finite set.

\subsection{The rank-one comparison}

For a finite character $\theta$ on a punctured curve $C$ of
genus $g$ let $T$ be its reduced ramification divisor and
$\Gamma$ its nontrivial local character list. For $\theta\ne1$
we claim
\begin{equation}\label{r:eq:mellinone}
 D_C(\theta)\simeq \mathcal J(\Gamma)(1-g).
\end{equation}
Put $r=\deg T$ and $d=2g-2+r$. For $d=0$ the assertion is
immediate. Otherwise take the normalized cyclic cover
$Y\to C$ of $\theta$. The character summand of $Y^d$ with
geometric permutation invariants descends to a rank-one system
on $\operatorname{Sym}^d C$ away from divisors meeting $T$,
extended by zero there. On the unmarked open the stabilizers are permutation subgroups, on which the product character is trivial. On a divisor meeting a mark a stabilizer contains nontrivial inertia in one factor. The selected stalk there is zero. Its entire cohomology is the desired
line in degree $d$, since the nontrivial character removes
$H^0$ and $H^2$ on the curve.

Suppose $r>0$, hence $r\ge2$. Under the Abel map to
$\operatorname{Pic}^d C$, only the fibre $L=|\omega_C(T)|$
contributes. For a different line bundle $M$ of degree $d$,
evaluation at $T$ is surjective since $H^1(M(-T))=0$.
The complement of the evaluation hyperplanes is an affine bundle
over $(\Gm)^{r-1}$ with nontrivial Kummer coefficients, whose
compactly supported cohomology vanishes. For $g=0$ there is
only one Abel fibre. Thus proper base change identifies the
line by restriction to $L$.

On $L$ the residue map has kernel $H^0(\omega_C)$ and image
$\sum_i w_i=0$. On removing the evaluation hyperplanes it
gives an affine bundle of rank $g$ over
\[
             \left\{\sum_i w_i=0,\ \prod_i w_i\ne0\right\}
                   \subset\PP^{r-1}.
\]
The coefficients are pulled back from the system of the list
$\Gamma$. For $r\ge3$, a small loop around $w_i=0$ moves the
product of the root coordinates at that mark once around zero,
by evaluation of the local defining polynomial. Such meridians
generate the abelianized fundamental group. For $r=2$ the base
is a point. Integration on the affine bundle identifies the
compactly supported cohomology with the Fermat character line
twisted by $(-g)$, giving \eqref{r:eq:mellinone}.

To see the correspondence on projective models, pull back the
residue coordinates by $w_i=X_i^m$ on $F_{\Gamma,m}$ and use
the projective bundle of lines in
\[
  H^0(\omega_C)\otimes\mathcal O\ \oplus\ \mathcal O(-m)
             \quad\text{over } F_{\Gamma,m}.
\]
After choosing a linear splitting it maps to $L$. Over the open
just used the cyclic quotient of $Y^d$ by the kernel of the
product character, including permutations, becomes trivial on
this bundle by the meridian calculation. A lift extends by
finiteness and normality. Take the pullback to the ordered cover
with finite traces divided by the generic degree,
then integrate over the projective bundle. On the open this is
the compactly supported calculation above. The input on $L$
is extension by zero and the preimage of the open is precisely
the affine bundle over the open Fermat variety. Thus the same
calculation gives the map on projective cohomology by naturality
of extension by zero and proper pushforward. If $r=2$, take
one component and project the resulting point class to the
prescribed character.

If $r=0$, the quotient is an \'etale cyclic cover of the
symmetric power and splits into disjoint copies over
$|\omega_C|=\PP^{g-1}$. Each copy has self-intersection
$(-1)^{g-1}$. In fact the normal bundle of the linear system
fits into
\[
 0\longrightarrow N\longrightarrow
 H^1(\mathcal O_C)\otimes\mathcal O\longrightarrow
 H^1(\omega_C)\otimes\mathcal O(1)\longrightarrow0
\]
by the divisor exact sequence for the universal canonical
section. Its top Chern number is as claimed. Hence the
character projection of a single copy pairs nontrivially with
that copy. Pull back by the ordered finite map. For the trivial
character the determinant is $K(-g)$ by the polarization.

\subsection{Local spectra under induction}

Let $p:C\to B$ be a finite map of degree $k$ and push forward
the character $\theta$ over the common unramified open to give
$V$. At $y\in C$ write $e=e_y$ and $\alpha=\theta_y$, taking
$\alpha=1$ at unmarked points. The corresponding part of the
inertia list on $B$ is
\[
        R_e(\alpha)=\{\beta:\beta^e=\alpha,\ \beta\ne1\}.
\]
The action in this orbit is a cyclic shift with scalar
product $\alpha$. Put $E_e=R_e(1)$. Only points with $e>1$
or $\alpha\ne1$ need be used.

For $\alpha\ne1$, choose
$\delta^e=\alpha^{-1}$ and let $\delta^{[e]}$ denote $e$
copies of $\delta$. Write $a,c\in\Q/\Z$ for the exponents of
$\alpha,\delta$. On the $x$-line take the Kummer system
$[x]^a[x^e-1]^c$ and push forward by $t=x^e$.
The source has trivial inertia at infinity. Its direct image
splits as the sum of $[t]^b[t-1]^c$ over the $e$ exponents $b$
with $eb=a$. Their nontrivial characters at infinity are
exactly $E_e$. Taking the determinants of $H^1$ on the two
lines, \eqref{r:eq:mellinone} and \eqref{r:eq:mellinjoin} give
\begin{equation}\label{r:eq:mellindh}
 \mathcal J\bigl(R_e(\alpha)\sqcup\delta^{[e]}\sqcup E_e\bigr)
   \simeq
 \mathcal J\bigl(\{\alpha\}\sqcup\delta^{[e]}\bigr)(1-e).
\end{equation}
The splitting uses only finite projectors on the covering curves.
For $\alpha=1$ the left list without the $\delta$ entries is
$E_e\sqcup E_e$ and its factor is $K(1-e)$ by inverse pairing.

Multiply these identities over $y$. The combined auxiliary
$\delta$ list has product one since $\prod_y\theta_y=1$.
The combined $E_e$ list consists of inverse pairs by
Riemann--Hurwitz, since $\ell=\sum_y(e_y-1)$ is even.
Using \eqref{r:eq:mellindh} and \eqref{r:eq:mellinjoin} and cancelling the auxiliary
Jacobi factor against its dual gives
\[
                   \mathcal J(A(V))\simeq
                         \mathcal J(\Gamma)(-\ell/2).
\]
Finite pushforward identifies the parabolic spaces, including
at branch points by taking inertia invariants. Since
$1-g=k(1-b)-\ell/2$ and $n_0=\dim H^0(C^\circ,\theta)$,
this proves \eqref{r:eq:mellin} for an induced character.

Both sides multiply under direct sums. On determinants the
maps are exterior multiplication and the corresponding
projections, given by shuffles. Brauer induction gives
$V\oplus Q\simeq P$ with $P,Q$ sums of
induced characters. On a common Galois cover all of these
maps are finite group correspondences on the curve factors.
Cancel the determinant for $Q$ using the dual projection and
the perfect intersection pairing. This proves the formula
modulo homological equivalence.

Finally both sides have finite-dimensional Chow motives in
the sense of Kimura. For Fermat varieties this follows also
by induction using the Shioda--Katsura map. A degree-$m$
Fermat variety of dimension $a\ge2$ is dominated generically
finitely by the blowup of the product of the Fermat varieties
of dimensions $a-1$ and $1$ along the product of their last
coordinate sections. The blowup formula and trace reduce to
curves and points. Thus the two inverse compositions differ
from the identity by nilpotents by
Kimura's nilpotence theorem \cite[Proposition~7.5]{Kimura}. This remains true with $K$ coefficients by
scalar extension of the nilpotent ideal. Inverting the two
compositions gives the asserted Chow isomorphism.

If $A(V)$ is stable under inversion, the sign character occurs
an even number of times by the product relation. Consequently
$D_B(V)$ is Tate by explicit inverse pairing. More generally
the same conclusion holds for a tensor product of determinants
when their \emph{combined} lists are stable under inversion.
These statements apply to finite local systems, including a
single Kummer middle convolution evaluated in parabolic degree
one. They do not replace the calculation for a coefficient with
infinite monodromy such as the relative $H^1$ of the Legendre
family.

\begin{cor}\label{r:cor:mellinsquare}
Let $D$ be any tensor product of the determinants in
Theorem~\ref{r:thm:mellin}, allowing different curves, duals and
Tate twists. If the Betti line of $D$ has type $(j,j)$ at
every embedding of the coefficient field, then
$D^{\otimes2}\simeq K(-2j)$ by algebraic correspondences.
\end{cor}

\begin{proof}
By duality and \eqref{r:eq:mellinjoin} we may write $D$ as one
Jacobi factor up to twist. Its tuple is a Hodge tuple by
the hypothesis on all embeddings. Use the classical
Kubert--Aoki two-torsion theorem, in the notation of
Miranda, Movasati, Rufino and Villaflor \cite[\S\S3.5, 4.1--4.2 and Theorems~4.2 and~4.3]{MMRV}. Twice the tuple is
an integral combination of algebraic tuples in the free module
on $(\Q/\Z)\setminus\{0\}$. In their odd-length convention one
appends the sign entry to obtain an ordinary algebraic tuple.
The resulting discrepancy is an even multiple of the sign entry
by length parity, hence consists of inverse pairs. Move all
negative terms to the other side and take a common Fermat degree.
Equation~\eqref{r:eq:mellinjoin} now identifies the square, tensored
with Tate lines, with a Tate line. Cancel the added factors by
duality and use finite-dimensionality as above.
\end{proof}

\section{Complementary sums and geometric supports}
\label{r:sec:compsum}

The correspondence comes from a cycle on the central fibre of
an additive convolution. Splitting its coordinates produces a
correspondence between regular fibres of two shorter sums.
Intersection with thimbles on opposite sides of a disc tests the
correspondence locally. Brauer induction reduces the finite
coefficients to rank-one systems on auxiliary curves.

\subsection{Additive convolution with finite coefficients}

Let $f:C\to\PP^1$ be a connected finite Galois cover of smooth
projective complex curves with group $G$, unramified at infinity.
Write $P=f^{-1}(\infty)$ and $U=C-P$. Let $V$ be a finite-dimensional
representation of $G$ over a sufficiently large cyclotomic splitting
field $K$. Fix a nontrivial character $\xi$ of $\mu_N$. For each
finite branch value $b$ write $I_b$ for a chosen inertia group,
$m_b=\dim V-\dim V^{I_b}$ and
\[
             d=\sum_b m_b,\qquad c=\sum_b m_b b.
\]
Assume the combined list of nontrivial eigenvalues of positive
inertia generators on $V$ is stable under inversion, with
multiplicities. This holds for any self-dual $V$. Since the
product of the list is one, $d=2h$ is even. Take $d>0$.
For $k\ge0$ use
\[
 X_{k,t}:\quad f(x_1)+\cdots+f(x_k)+w^N=t,\qquad
                   (x,w)\in U^k\times\A^1 ,
\]
and the projectors
\[
 {\cal P}_{k,V,\xi}(H)=
   \operatorname{Hom}_{G^k\times\mu_N}(V^{\boxtimes k}\boxtimes\xi,H)^{S_k}.
\]
The permutations act simultaneously on the coefficient and on
the geometric factors. The action on cohomology is inverse pullback.
Finite projections with coefficients are understood on direct sums
of copies, using matrix entries of group averages.

\begin{thm}\label{r:thm:compsum}
There are equivariant smooth projective models $\overline X_{k,t}$
over the regular locus. Put
\[
         M_k(V,\xi,t)={\cal P}_{k,V,\xi}H^k(\overline X_{k,t},K).
\]
The same projector kills every other cohomological degree.
One has
\[
    \sum_{k\ge0}\dim M_k(V,\xi,t)\,z^k=(1+z)^d
\]
where one can take a common regular $t$ for any finite truncation.
For $0\le k\le d$, at every $t$ such that $X_{k,t}$ and
$X_{d-k,c-t}$ are smooth
there is an isomorphism by algebraic correspondences
\begin{equation}\label{r:eq:compsum}
        M_k(V,\xi,t)(k-h)
              \ \simeq\ M_{d-k}(V^\vee,\xi,c-t).
\end{equation}
The correspondences are relative on the common regular locus
and the inverse identities are for homological equivalence.

For $0\le k\le h$ the right hand side is supported in codimension
$h-k$, and at every embedding of $K$ has level $k$ with extreme
Hodge number $\binom hk$. In particular the entire projected
piece has the predicted geometric coniveau. Here for a coefficient
projector we take all conjugates when passing to rational cohomology.
\end{thm}

\begin{ex}
For the deleted permutation representation of a
doubly transitive rational function of degree $a$, one may work
directly on the rational source. Finite pushforward gives the
permutation representation and its constant part has zero finite
defect. Thus the same result holds on the projected sums with
geometric permutation invariants and the $\xi$-character.
Here $h=a-1$. The sum with $2a-3$ arguments comes from a curve,
while the sum with $2a-4$ arguments comes from a surface with
extreme multiplicity $\binom{a-1}{2}$. The case of the quintic
uses ranks $8$ and $28$ on sums of seven and six arguments
respectively. These examples concern additive suspensions.
\end{ex}

\subsection{Projective compactification of the sums}

For a sum $g=\sum u_i$ of finite functions on smooth affine
curves, include the individual values as $U_i/U_0$ on
\[
           \sum_i U_i=tU_0\quad\text{in }\PP^s\times\A^1_t,
\]
where $s$ is the number of functions. Normalize in the product of
the covering curves on the affine chart. At infinity at least two
of the value coordinates are nonzero. Varying one of these by
$(t-t_0)U_0$ trivializes the family near the boundary in the
\'etale topology. The cover in that coordinate has the
form $v^e=U_0/U_i$ there and the change lifts by extracting a
root of a unit. The other covering equations are unchanged.
Normalization respects these local identifications. Functorial
resolution followed by principalization of the boundary gives a
smooth total space proper over the affine line with boundary
strata smooth over that line. We use resolution functorial for
smooth maps, as in Bierstone and Milman \cite[Theorems~1.1 and~1.3]{BM}.
For a single function the original finite map suffices.

For $X_{k,t}$ the action of $\mu_N$ on the cohomology of the
boundary in a regular fibre is trivial. To verify this, work over
one point of the projective hyperplane at infinity. At nonzero
value coordinates other than $U_w$ the corresponding covers
split \'etale locally, by the assumption on the poles of $f$.
Fix a branch for each. If $U_w\ne0$, set $U_w=1$ and eliminate
another nonzero coordinate by the hyperplane equation. Retain
the equations for the coordinates $U_i$ vanishing at the chosen
point. On this local model multiply $U_0$ and all these $U_i$
by $\lambda^N$, leave their covering points $x_i$ fixed and take
$w$ to $\lambda^{-1}w$. All other independent coordinates are
fixed. If $U_w=0$, use two other nonzero coordinates to choose
the chart and eliminate a variable. Multiply $U_w$ alone by
$\lambda^N$ and send $w$ to $\lambda w$. In each case this is
an action of the connected torus on the model obtained by
dropping the split covers, fixing the chosen base point. The
model can be taken over the full affine coordinate chart, and
its normalization and the resolved pair inherit the action.
The original pair near each chosen branch is obtained by
\'etale base change from this model. Thus the action of $\mu_N$
on each geometric fibre over the chosen boundary point is the
restriction, up to inversion, of a connected action.
Proper base change and Leray now give triviality on the whole
boundary, since the finite action is semisimple. The same
argument on any finite quotient source curve applies when its
poles are simple.

The exact sequence of the pair and duality therefore give
isomorphisms in every degree
\begin{equation}\label{r:eq:cleanjet}
     H_c^*(X_{k,t})_\xi
       \simeq H^*(\overline X_{k,t})_\xi
       \simeq H^*(X_{k,t})_\xi .
\end{equation}
In auxiliary constructions we allow poles of higher order.
There we only use the relative cohomology over a disc with
smooth boundary, for which the local product at infinity already
suffices.

\subsection{Intersection pairings on relative thimbles}

Let $g_i:Y_i\to\A^1$, $i=1,2$, be two such compactified maps
of complex total dimensions $n_i$. Let $D$ be a large closed
disc containing all the finite critical values in its interior
and take closed complementary semicircles $J_+,J_-$ on its
boundary. Write $Y_{i,D}$ and $Y_{i,\pm}$ for their respective
inverse images. We use
\[
          T_i^\pm=H_{n_i}(Y_{i,D},Y_{i,\pm},K).
\]
Choose nonintersecting paths from a regular boundary point to
the distinct finite critical values. Over their complement the
family is a bundle, and the compactification is a product along
its horizontal boundary. Excision in each Milnor ball computes the
relative group of the total space and the chosen end as a direct
sum of the reduced homology of the local Milnor fibres, shifted
by one. In particular it is concentrated in degree $n_i$.
The pair of complementary arcs gives the dual relative group by
Poincar\'e--Lefschetz duality. One can use the same local groups
in the affine interior because excision removes the locally
trivial boundary.

For a one-coordinate branch of order $e$, write its equation as
$z^e=u$. A transverse fibre consists of $e$ points, cycled by the
inertia generator. Differences of points give the augmentation
module in reduced degree zero. A thimble is the cone on such a
difference along the chosen radial path. For a local sum of these
functions the corresponding chain has radial parameters $u_i\ge0$
with $\sum u_i\le\epsilon$, with the appropriate rescaling if the
chosen ray is not the positive real ray. On $u_i=0$ the $i$-th
reduced chain collapses, and the face $\sum u_i=\epsilon$ is
the join cycle in the nearby fibre. This is the local join
description of Sebastiani and Thom \cite{SebastianiThom}.
It places the product of $q$ single-coordinate thimbles in
relative degree $q$. A permutation of any two of their radial
coordinates changes the orientation by a minus sign. Thus on
the joint local relative module a transposition acts by the usual
exchange on the augmentation factors with the interchange sign
of degree-one chains. This accounts for the exterior powers in
\eqref{r:eq:jettally}; the distinguished suspension coordinate
is held fixed by these permutations.

For the projected sum $X_{k,t}$, the ambient affine product has
zero $\xi$-part in homology. The exact sequence of the pair
and \eqref{r:eq:cleanjet} identify the projected thimble spaces
with the projected middle homology of the corresponding regular
fibres, by boundary and transport. For a finite group $I$ put
$A_I=K[I]/K\sum_{g\in I}g$ and let
\[
           L_b=\operatorname{Hom}_{I_b}(V,A_{I_b}).
\]
For each path terminating at $u$ the projected contribution is
\begin{equation}\label{r:eq:jettally}
 \operatorname{Hom}_{\mu_N}(\xi,A_{\mu_N})\otimes
 \bigoplus_{\sum n_b=k,\ \sum n_bb=u}
                          \bigotimes_b\bigwedge^{n_b}L_b .
\end{equation}
Here induction from inertia counts all points of a given orbit.
Transposing two thimbles changes the orientation of the join
simplex, giving the exterior power by taking geometric permutation
invariants. This proves the dimension and concentration statements.
For a direct sum of coefficients assigned separate blocks of
variables, apply this calculation to each block with its own
permutations. At the top degree of a block every multiplicity
must equal the local defect. Thus the block contributes a
determinant line at its centre, even when other blocks are taken
in intermediate degrees.

Consider now a cycle $\Gamma$ of complex dimension
$(n_1+n_2)/2$ on $Y_1\times_{\A^1}Y_2$. It gives a pairing
\[
                   T_1^+\times T_2^-\longrightarrow K .
\]
Take the Poincar\'e--Lefschetz duals, relative to the
opposite semicircles, and integrate their external product on
$\Gamma$ over $D$. This is defined since on $\Gamma$ the union
of the two corresponding relative boundaries covers its whole
boundary. Equivalently, capping the pullback of the first dual
with the relative fundamental class of $\Gamma$ and pushing to
$Y_2$ gives the corresponding map $T_1^+\to T_2^+$.
It commutes, up to orientation sign, with the boundary maps
to homology over $J_+$. To see this, restrict the cap product
to the boundary over that semicircle. The dual restricted there
is a relative class for the two endpoints of the arc, hence
is the dual of the boundary of the input times the orientation
class of the arc. Pushing forward therefore gives the ordinary
fibre correspondence in homology under parallel transport.
One may take the boundary circle disjoint from all additional
exceptional parameters of the cycles. These assertions also
follow by taking resolutions of the horizontal components and
applying the boundary formula for a cap product on each.
All correspondences used below have proper closure over the
common base. The calculation of the pairing only uses their
restrictions to Milnor balls.

Choose paths for $T_1^+$ from the positive semicircle and for
$T_2^-$ from the negative one. They may be chosen so that the
two systems only meet at the common critical values and arrive
there on opposite rays. For instance, straighten the distinct
critical values to a horizontal line by a diffeomorphism locally
a translation near each value, and approach them from above
and below. Thimbles at different values have zero pairing.
At a common value $u$, the intersection being computed is the
intersection of $\Gamma$ with the product of opposite thimbles
in the two Milnor balls. In the germ this product is a thimble
for $g_1-g_2$ on a single ray. In fact restricting the product
of the two radial cones to a sufficiently small total radius
gives the cone on their join. The local pairing is consequently
the functional of the central cycle on this join. This also
proves the product rule for extra independent coordinates in
the two equations, by taking external products of thimbles
and restricting to a smaller total radius.

\subsection{Central cycles from meromorphic differentials}

For a finite map $p:D\to\PP^1$ from a smooth projective curve,
use a character on the affine part of $D$ with finite monodromy.
Mark precisely its nontrivial finite inertia points $b_i$, with
characters $\alpha_i$ of orders $a_i$. A block consists of
\[
 R=\sum_{x\text{ finite}}(e_x-1)x,\quad
 Z=R+\sum_i b_i,\quad d_D=\deg Z,\quad c_D=\sum_{x\in Z}p(x),
\]
and the sum of $d_D$ copies of $p$ on the finite cyclic
cover trivializing the character. Select the given character
in each factor and take permutation invariants. At a finite point
of index $e$ the contribution to the number of thimbles before
exterior power is $e-1$ for an unmarked point and $e$ at a mark,
as follows by restricting the augmentation of $\mu_{ea_i}$ to
$\mu_{a_i}$ in the second case. Thus on relative thimbles this
block has a single top exterior line at $c_D$.

\begin{lem}\label{r:lem:centraljet}
Take several such blocks with a common sum of the potentials.
Suppose the full list of marks can be partitioned into pairs of
inverse characters, and the total number of even-order poles of
the maps $p$ on their source curves is even. On the central fibre
at $\sum c_D$ there is an algebraic cycle of half the dimension of
the ambient product of curves having nonzero intersection with
the product of the selected local thimbles. The two partitions
into pairs need not respect the individual blocks.
\end{lem}

\begin{proof}
For each block use the divisors of $dp+\eta$ in the affine
symmetric power of degree $d_D$, with
\[
 \eta\in H^0\Big(D,\omega_D\Big(\sum_{\nu\text{ pole}}
       (1+\lfloor l_\nu/2\rfloor)\nu+\sum_i b_i\Big)\Big),
            \qquad l_\nu=\operatorname{ord}_{\nu}(1/p).
\]
View $dp+\eta$ as a section with poles allowed up to $l_\nu+1$
at $\nu$ and simple poles at the marks. The resulting affine
linear system is closed there, since a section at infinity
in the projective system has a zero at each pole. Take
coordinates $r_i=\operatorname{res}_{b_i}\eta$ and
$\lambda_\nu=[x^{-1-l_\nu/2}dx]\eta$ at each even pole,
in parameters with $p=x^{-l_\nu}$. These are independent, as
the kernel sheaf $\omega_D(\sum_\nu\lceil l_\nu/2\rceil\nu)$
has vanishing $H^1$. Complete by coordinates $v$ on that kernel.
If $q$ is the number of even poles and $s$ the number of marks,
then $2\dim(v)+q+s=d_D$ by Riemann--Roch. By the residue theorem
applied to $p\,d\log((dp+\eta)/dp)$ the sum of values is
\[
                 c_D-\sum_i r_i+\sum_{\nu\text{ even}}
                                  \frac{\lambda_\nu^2}{2l_\nu}.
\]
At a pole only the linear and quadratic terms of the
logarithm can contribute, and the quadratic term contributes
only at even poles. The sum of the linear contributions uses
the residue theorem for $\eta$.

Put $r_i=u_i^{a_i}$. In the quotient of the ordered covering
product by the kernel of the product character extended trivially
over permutations, choose one lift of this affine system. Such a
lift exists because off the mark hyperplanes the cyclic quotient is
\'etale and its meridians are the $\alpha_i$. The condition that a
divisor contain $b_i$ is the reduced hyperplane $r_i=0$. Collisions
away from the marks have stabilizers conjugate into permutations.
The substitutions kill all these meridians and the lifted section
extends by finiteness and normality. In the product of the lifted
systems identify each pair of $u$ coordinates by
$u'=\exp(\pi\sqrt{-1}/a_i)u$. For each pair of even poles take
an isotropic line for the two quadratic terms. Keep all coordinates
$v$ free. Pull to the ordered covers by finite trace over the
generic points and close. Use the character projectors and
permutation averages. The identity of sums and the dimension
assertion follow at once.

For the local index, choose coordinates $p=p(x_0)+x^e$ at each
finite point in $Z$. In the elementary symmetric functions of
the $e-1$ coordinates there, the power sum has nondegenerate
quadratic part, with coefficients on the antidiagonal, by Newton's
identities. At a mark the extra elementary symmetric coordinate
$\sigma_e$ occurs only through $(-1)^{e-1}e\sigma_e$. Thus before
the Kummer lift the potential has local form $c_D+z\cdot z-
\sum_i\bar r_i$, with $\bar r_i=(-1)^e e\sigma_e$. On the system
$\bar r_i$ equals $r_i$ times a unit with constant term one, by
the constant term of $x(dp+\eta)/dx$. The prescribed local
summand may be tested on the Kummer cover
$\bar u_i^{a_i}=\bar r_i$ by finite pushforward. Both descriptions
give the same rank-one local system off the mark divisors and
have zero stalks on them after projection to characters. In
particular each choice of lift acts on the character by a
nonzero scalar.

Scale $z,v,\lambda$ by $\epsilon$ and $u_i,\bar u_i$ by
$\epsilon^{2/a_i}$. The lifted inclusion tends on compact sets
in these coordinates to its linear part in $v,\lambda$ and
the identity on the Kummer coordinates, up to roots of unity.
The linear part is injective since the system is an affine
chart of a complete linear subsystem. On the chosen paired
subspace of $v,\lambda$ its image is maximal isotropic by the
sum identity and the dimension count. It therefore meets the
real quadratic thimble transversely at the origin. For a pair of
degree $a$ put $\omega=\exp(2\pi\sqrt{-1}/a)$. Take the difference
of the positive ray and its $\omega$-rotate in each coordinate
after absorbing a common phase. The product meets the line of
slope $\exp(\pi\sqrt{-1}/a)\omega^j$ with index zero except for
$j=0,-1$ modulo $a$, where the indices are opposite units.
On a small circle the two broken lines have interlacing
endpoints exactly for those two rotates, with opposite orders.
The coefficient of each pair of inverse nontrivial characters
is therefore a nonzero multiple of $1-\alpha_i(\omega)^{\pm1}$.
These indices multiply under the join test. They persist under
the indicated scaling, since the compact boundary of the test
chain lies in a nearby fibre disjoint from the central cycle.
This proves the lemma, including an empty list with the unit
convention.
\end{proof}

\subsection{Cancellation of auxiliary factors}

To remove the auxiliary coordinates for an arbitrary $V$ satisfying
the inversion hypothesis, let $B$ be a sum of $\ell$ auxiliary
coordinates in top exterior blocks, with centre $c_B$ and a single
selected thimble line. We construct two cycles.
\begin{enumerate}
\item On the central fibre of
$\sum_{i=1}^{d} f(x_i)+B(y)=c+c_B$ we need a cycle $Z$ of
dimension $(d+\ell)/2$ giving a nonzero functional on the top
exterior line for $V$ times the selected line for $B$.
\item On $B(y)=c_B$ we need a cycle $Z_B$ of dimension $\ell/2$
giving a nonzero functional on the selected line, and the same
for the dual coefficients.
\end{enumerate}
The cycles here and below may be matrices of cycles with finite
coefficient projections. A functional is evaluated on the
indicated projected thimbles. The duality convention for such
evaluation uses the contragredient character on the cycle.

We recall two elementary rules on the relative thimbles. First,
to implement a character induced from a subgroup, pass to the
intermediate curve and apply its rank-one character projector.
This is Frobenius reciprocity for the finite maps of curves,
given by graph pullback and trace. Locally, if the intermediate
index is $e$ and the scalar character is $\alpha$ (possibly
trivial), the list in the induced thimble is
\[
             \{\beta:\ \beta^e=\alpha,\quad\beta\ne1\}.
\]
It is the cyclic permutation representation with the scalar
at the end of one circuit, with its constant part removed.
Passing through a further Galois cover gives the same
identification. On a reduced fibre of a local power map,
lifting a point to the sum of its inverse images and taking
trace multiplies by the degree. This computation on differences
of points gives the thimble statement by the cone description.
All maps commute with the sum operation and the corresponding
exterior projections. Equivalently, on cycles one can use
finite flat pullback of products of curves followed by normalized
trace. The local pairing uses the projection formula.
Second, the top exterior line for a direct sum is identified
with the product of the constituent top lines by projecting
to the ordering grouped by summand. The inverse uses shuffle
and exterior projection with a nonzero multinomial factor.
This follows in the augmentation spaces before passing to the
thimbles, hence is realized by the finite matrices and geometric
permutations. Both rules apply in the presence of coincident
critical values.

By Brauer induction write $V\oplus Q\simeq P'$ with $P'$ and
$Q$ genuine sums of induced characters of $G$. Set
$A=P'\oplus Q^\vee\simeq V\oplus Q\oplus Q^\vee$.
Use the intermediate curves of the induced characters of $A$.
All their poles are simple. For every finite orbit with scalar
$\alpha$ and index $e$ having nonempty local list, append the
block for $z\mapsto z^e$ with Kummer character $\alpha^{-1}$
at zero, trivial if $\alpha=1$. Denote the sum of the appended
blocks by $B_0$. Its centre is zero. In the combined list of
blocks for $A$ and $B_0$ all marks are paired by construction.
The number of even poles is even, since on each original
intermediate curve $\sum_{x\text{ finite}}(e_x-1)$ is even by
Riemann--Hurwitz. Lemma~\ref{r:lem:centraljet} therefore gives
the first cycle, using the two rules to separate $V$ from
$Q,Q^\vee$. The extra sum $B$ consists of $Q,Q^\vee$ and $B_0$,
with
\[
       c_B=2c(Q),\qquad \ell=2d(Q)+d(A),
\]
where $c(\cdot),d(\cdot)$ denote the centre and finite defect.

For $Q,Q^\vee$ the second cycle follows directly from
Lemma~\ref{r:lem:centraljet}. For $B_0$ alone project each
ordered power block to the distinct characters in its local
list. This amounts to projections of powers $u^{e m}$ to
characters of $\mu_{e m}$, where $m$ is the order of $\alpha$.
The union of the lists is the inverse of the finite list for
$A$, which is inversion-stable. Identify paired powers by first
passing to their common character order via finite power maps,
then using the lines of paired coordinates in the proof of
Lemma~\ref{r:lem:centraljet}. Pulling back these lines and applying
the ordering rule gives the required central cycle for $B_0$.
Taking products completes $Z_B$. Conjugate coefficients give
the corresponding dual cycle.

\begin{proof}[Proof of Theorem~\ref{r:thm:compsum}, comparison]
Put $k'=d-k$. Consider the three maps
\begin{align*}
 g_1&=\sum_{i=1}^k f(x_i)+w^N,\\
 g_2&=c+c_B-\sum_{i=1}^{k'}f(x'_i)-B(y)+v^N,\\
 g_3&=c-\sum_{i=1}^{k'} f(x'_i)+v^N.
\end{align*}
Between $g_1$ and $g_2$ use $Z$ on $(x,x',y)$ and the diagonal
$w=v$. Between $g_2$ and $g_3$ use $Z_B$ on $y$ and the diagonal
on the remaining variables. Both have the required dimensions
for the intersection test. Take closures over the finite line.

Pair the positive thimbles for $g_1$ in the $(V,\xi)$ summand
against the negative thimbles for $g_2$ with coefficients
$(V,\xi^{-1})$ and the prescribed top blocks for $B$.
Use the same arrival ray for $g_1$ at every critical value.
The diagonal on the last coordinates pairs their opposite
thimbles perfectly. The rest of the pairing is the functional
of $Z$ applied to the exterior product of the two sets of
labels in \eqref{r:eq:jettally}, together with the top line for
$B$. To see this, order the join factors first by the two
groups of factors, then project to full permutation invariants
on the $d$ factors of $V$. This acts on the local thimbles by
the exterior product up to a nonzero factorial factor. All
occurrences of a given branch value use the same local ray,
since $g_2$ contains the negatives of the potentials.
In particular, at each $b$ the pairing is
\[
      \bigwedge^{n_b}L_b\otimes\bigwedge^{m_b-n_b}L_b
                         \ \longrightarrow\ \det L_b .
\]
This pairing is perfect. The complementary multiplicities
automatically give the same total critical value on the two
sides. All noncomplementary terms vanish, even when their
critical values coincide. The functional on the product of
the determinant lines and the line for $B$ is nonzero by
construction. This proves that the induced map of positive
thimbles to the dual coefficient summand for $g_2$ is an
isomorphism. It does not depend on equality of dimensions of
individual Milnor balls.

Between $g_2$ and $g_3$ the diagonal gives the ordinary perfect
opposite-thimble pairing on all the shared coordinates. On the
remaining line the second central cycle has nonzero pairing
with the required dual coefficients. Changing the sign of
an entire potential merely rotates the test ray. The second
map on relative thimbles is therefore an isomorphism as well.
Parallel transport permits different choices of paths in these
two tests. The composition commutes with the maps to homology
of the smooth boundary fibres. At the two outer ends these
maps are isomorphisms by \eqref{r:eq:cleanjet} and the affine
pair calculation. No such assertion is needed for $g_2$.
The fibre of $g_3$ is the indicated complementary sum after
rescaling $v$ by a constant with $N$-th power $-1$.

Thus the composition of projective fibre correspondences is an
isomorphism in middle homology. Middle Poincar\'e duality gives
the asserted cohomology statement, with shift $h-k$ in each
Hodge index. Transposing the construction for the dual
coefficients gives a reverse isomorphism by perfect duality.
Composing and using the characteristic polynomial of the
invertible endomorphism gives the inverse on cohomology by
cycles. The finite projectors already isolate the middle
degree, so these inverse identities hold modulo homological
equivalence. Over the common regular locus the maps extend
by taking the closure of the composite correspondence from
the open where all intermediate fibres and cycle restrictions
are regular. Compatibility of the cycle class of the closure
with fibre restriction gives precisely the transported map at
every common regular value. For rational $V$ and $\xi$ one
can obtain a rational isomorphism by taking a generic rational
linear combination of the coefficient components of the map,
since invertibility is open and some combination is invertible.
\end{proof}

\subsection{The extreme Hodge numbers and supports}

\begin{proof}[Proof of Theorem~\ref{r:thm:compsum}, coniveau]
Write $\xi(\zeta)=\zeta^j$ with $0<j<N$. On the regular sum
a rational top form in the $\xi$-part has the form
$\pi^*\omega/w^j$, where $\pi$ forgets $w$ and $\omega$ is a
rational top form on $C^k$. For it to be regular on the smooth
projective model it is necessary that
\[
             \omega\in H^0(C,\omega_C(P))^{\otimes k}.
\]
On the finite branch divisor the order on pullback is
$Na+N-1-j$ for order $a$ downstairs, forcing $a\ge0$. At a
generic pole in one argument it is $Na+N-1+j$ instead, forcing
$a\ge-1$. Here we use simple poles at infinity.

These conditions suffice. It is enough to prove local square
integrability of the resulting top forms, which excludes any
divisorial pole on a resolution. The finite branch is smooth
on the regular fibre and the exponent $2j/N$ is less than
two. At a corner with $r$ pole coordinates set $z_i=f(x_i)$
in these arguments, so $|z_i|$ is large. Up to a bounded
density in the remaining coordinates we have to integrate
\[
             |z_1+\cdots+z_r+a|^{-2j/N}
                          \prod_{i=1}^{r}\frac{d^2z_i}{|z_i|^2}
\]
with $a$ bounded. On a shell $R\le\max |z_i|\le2R$ choose
a largest coordinate and integrate it first. Its integral
is bounded uniformly in the translate by a constant times
$R^{-2j/N}$, since the singularity is locally integrable in
the plane. The other integrals give $O((1+\log R)^{r-1})$.
The sum over dyadic shells converges.

Taking permutation invariants on top forms introduces the
alternating sign from the differentials. Consequently, with
$p(V)=\dim\operatorname{Hom}_G(V,H^0(C,\omega_C(P)))$, we have
\[
                  h^{k,0}(M_k)=\binom{p(V)}{k}.
\]
This holds also in degree zero by the finite fibre description.
By the comparison at $k=h-1$ the holomorphic forms at
$k'=h+1$ vanish for both $V$ and $V^\vee$. Hence $p(V)$
and $p(V^\vee)$ are both at most $h$. In degree one complex
conjugation and the dimension formula give
$p(V)+p(V^\vee)=2h$. Both numbers therefore equal $h$.
The argument applies after any coefficient embedding.

For $k\le h$ the composite fibre correspondence has dimension
$h$ in the product of the $k$-fold and the $(2h-k)$-fold.
Its image in the latter has codimension at least $h-k$.
The extreme Hodge numbers just proved and the Tate shift in
\eqref{r:eq:compsum} preclude larger coniveau. This gives geometric
supports of the claimed codimensions.
\end{proof}

\section{Central correspondences from algebraic Fermat classes}\label{r:sec:conebridge}

\begin{lem}\label{r:lem:conetest}
Let $s=2a>0$, $F=\sum_{i=1}^{s} x_i^m$ and
$Z=(F=0)\subset\PP^{s-1}$. Fix a character of coordinate
scalings, nontrivial in each position and trivial on simultaneous
scalars. If an algebraic cycle of dimension $a-1$ on $Z$ has
nonzero class at this character, its affine cone gives a
nonzero thimble functional at the dual character for $F$.
\end{lem}
\begin{proof}
Put $U=\PP^{s-1}-Z$. On the indicated character the residue
map gives an isomorphism
\[
       H^{s-1}(U)\ \longrightarrow\ H^{s-2}(Z)(-1)
\]
because the projective space has trivial action on cohomology.
Remove the origin from affine space and pull the inverse residue
class back along the punctured tautological line. The residue now
gives the pullback of the cycle on the punctured cone. This is
also the restriction of the relative class of the affine cone
in $H^s(\A^s,\A^s-F^{-1}(0))$. The connecting homomorphism
is the residue on the complement of the vertex, and cohomology
supported at the vertex has trivial character. Restrict the
class on the complement further to $F=1$. The composite to
$U$ is the finite \'etale quotient by simultaneous $m$-th roots
of unity, so the restriction is injective by trace. The connecting
homomorphism for $(\A^s,F^{-1}(1))$ is an isomorphism in the
degrees in question. Thus the relative class pairs nontrivially
with the dual thimbles. Shrinking by homogeneity gives the
same result on a Milnor ball.
\end{proof}

\begin{prop}\label{r:prop:conebridge}
In Theorem~\ref{r:thm:compsum} one can replace inversion stability
by the following assumption. The determinant of
$H^1(\PP^1,j_*V)$ is algebraically Tate over the coefficient
field. This includes every constituent of the permutation
representation of a rational function with simple poles.
\end{prop}
\begin{proof}
The same assumption holds for $V^\vee$ by duality. In the proof
of Theorem~\ref{r:thm:compsum} only the construction of the second
cycle on the auxiliary power blocks $B_0$ needs changing.
Their total list after separation into individual powers is
the inverse of the list of $A=V\oplus Q\oplus Q^\vee$.
Since infinity is unramified this is its full list.
By Theorem~\ref{r:thm:mellin}, the line for $V$ is Tate up
to the indicated twist. The extra terms from $Q,Q^\vee$
are inverse pairs and contribute Tate factors by
\eqref{r:eq:mellinjoin}. Thus the list has even length, and the
projective Fermat summand for either character has an algebraic
generator. Use Lemma~\ref{r:lem:conetest} and the maps of powers,
with the shuffle projection just as for inverse pairs. This
supplies the two required functionals.

For a rational intermediate curve the parabolic cohomology
of each constituent is zero, by finite direct image and
$H^1(\PP^1)=0$. Its determinant is the unit.
\end{proof}

\subsection{Central cycles on the inducing curves}

There is a shorter construction which applies also when both
end fibres have to remain ordinary. In the notation
$A=P'\oplus Q^\vee$ above, use just the intermediate curves of
$P',Q^\vee$, with their inducing characters. Let $I$ be the
combined list of nontrivial local characters on these curves,
before induction. The determinant of the parabolic cohomology
of this collection is the determinant for $V$ times the two
dual determinants for $Q,Q^\vee$. Finite direct image
commutes with middle extension on curves, and the identification
is given by pullback, normalized trace and finite group matrices.
Hence this determinant is algebraically Tate. By the rank-one
case of Theorem~\ref{r:thm:mellin} on the individual curves and
the join formula, $\mathcal J(I)$ and its conjugate are Tate
with algebraic generators. This reasoning does not compare
the two lists before and after induction.

In Lemma~\ref{r:lem:centraljet}, with all poles simple, replace
the paired lines on the $u_i$ by the image of the affine cone
of Lemma~\ref{r:lem:conetest} under
\[
           (x_i)\longmapsto (u_i=x_i^{m/a_i}),\qquad
                   \sum_i x_i^m=0 .
\]
Use the character or its inverse as required by duality.
The map of Milnor fibres is a finite quotient by the kernels of
the corresponding characters, so on this component normalized
transfer is inverse to pullback. The weighted rescaling in the
local test preserves the cone. The limit pairs a maximal
isotropic plane on the quadratic variables with the cone on the
other variables. Their indices multiply by the join calculation.
If a cone is singular, one tests its relative class, equivalently
the images of fundamental chains from a resolution, throughout
the deformation. Explicitly one may truncate the common source
of the scaled parametrizations in a small ball. The outer
boundary stays outside a smaller ball because the limit is a
linear embedding on the free variables and a finite power map
on the cone. Inside the smaller ball the family thus defines
a homotopy of locally finite cycles on the central level.
The thimble boundary is disjoint from that level. This proves
invariance of the local test without requiring a transverse
intersection at the vertex.

For an empty list one simply keeps the isotropic plane. In
passing to an ordered cover use the closures of all generic
branches with normalized finite transfer. The nontrivial
character on each coordinate of the Fermat equation kills
any component supported in a coordinate hyperplane. On the
open with these coordinates nonzero the character summand
is the same rank-one local system on both quotient descriptions.
It extends by zero over the missing coordinate hyperplanes,
as is seen on a finite cyclic chart by taking inertia invariants.
This justifies the transfer even when the intermediate quotient
is singular.

It follows that the only auxiliary blocks needed in this
construction are $Q,Q^\vee$. Their joint inducing list already
pairs by inversion. The same replacement applies to logarithmic
differentials when both end fibres are ordinary. The residue
equation there is again $\sum r_i=0$ and the normalized local
coordinates differ from $r_i$ by units with constant term one.
The proof therefore works for products as well as sums.
\section{Signed sums and the dimension of geometric sources}\label{r:sec:words}

In a sum, a pair of entries $f,-f$ can be inserted or removed on
the diagonal. Section~\ref{r:sec:compsum} gives a second operation.
One can insert a full alternating block of entries $f$, at the cost
of translating the parameter. These two operations suffice for
arbitrary Young diagrams, including tensor products of diagrams
and their duals. We describe the translation because it specifies
which two fibres the correspondence relates.

\subsection{The geometric objects}

Fix finitely many data $(C_i,f_i,G_i,V_i)$ as in
Section~\ref{r:sec:compsum}. For each colour $i$ suppose the list of
inertia eigenvalues is stable under inversion or the determinant condition of Proposition~\ref{r:prop:conebridge} holds. Put
\[
  d_i=2h_i>0,\qquad c_i=\sum_b m_{i,b} b.
\]
Use the same nontrivial suspension character $\xi$ throughout.
A word $a$ is an ordered list of pairs $(i,\epsilon)$ with
$\epsilon=1$ or $-1$. Denote its length by $n(a)$ and its signed
multiplicity at $i$ by $s_i(a)$. Use different curve coordinates
at different occurrences, even those of the same colour. Put
\begin{equation}\label{r:eq:word}
 X_a(t):\quad
      \sum_{j=1}^{n(a)}\epsilon_j f_{i_j}(x_j)+w^N=t.
\end{equation}
For a positive occurrence use the coefficient $V_i$, for a negative
one use $V_i^\vee$. On the smooth projective model take the
multiplicity of their external product and of $\xi$, without any
permutation projector for now. Denote the resulting homological
motive by $H_a(t)$. A multiplicity space is understood as a
summand with coefficients in a splitting field. We include
the empty word, represented by the $\xi$-line of $w^N=t$.
The construction of \eqref{r:eq:cleanjet} applies to \eqref{r:eq:word}
and puts the entire summand in degree $n(a)$.

For the linear algebra take $D_i$ of dimension $d_i$ and put
\[
     D_a=\bigotimes_j D_{i_j}^{\epsilon_j},
       \qquad D_i^+=D_i,\qquad D_i^-=D_i^\vee,\qquad
     G_D=\prod_i\GL(D_i).
\]
Choose a nonzero volume on each $D_i$. These are spaces of local
thimbles with fixed rays. No identification of $H_a(t)$ with an
ordinary tensor product of Hodge structures is understood.

\begin{thm}\label{r:thm:word}
Suppose $s_i(a)-s_i(b)=l_i d_i$ for integers $l_i$. Put
$t'=t-\sum_i l_i c_i$ and suppose both fibres are regular.
Every map in
\[
  \operatorname{Hom}_{G_D}\left(D_a,\,
           D_b\otimes\bigotimes_i(\det D_i)^{l_i}\right)
\]
is realized, after trivializing the determinant factors, by an
algebraic correspondence. The corresponding two motives are
\[
                H_a(t),\qquad
                H_b(t')\big((n(b)-n(a))/2\big).
\]
Realization means equality of matrices in compatible thimble
bases on homology, using middle Poincaré duality to give the covariant maps on cohomology. The ordinary vector-space duality would instead switch to the dual coefficients and the inverse suspension character.
For any finite calculation these bases may be fixed simultaneously.
The maps respect compositions and linear combinations modulo
homological equivalence. The assertion includes coincidences
among finite critical sums.
\end{thm}

\begin{proof}
Translate each total potential by the appropriate constant to
use a single base coordinate. Take a large disc and all finite
critical values of all maps in the calculation, including auxiliary
maps. Choose one pair of opposite systems of paths as in
Section~\ref{r:sec:compsum}. Use the same final ray at every
critical value on the positive side, and its negative on the
other side. The choices can be made simultaneously by straightening
the finite marked set. The join description identifies the positive
thimbles with the tensor product of the individual local spaces,
summed over assignments of critical values to the positions.
For a single positive occurrence this gives
\[
 D_i=\bigoplus_b\operatorname{Hom}_{G_i}
   \left(V_i,\bigoplus_{x\mid b}\widetilde H_0(F_{i,x})\right)
\]
with $F_{i,x}$ the local Milnor fibre, using the specified ray.
A negative occurrence has the opposite ray for $f_i$ and
dual coefficients. Identify its space with $D_i^\vee$ by local
intersection. Fix a generator for the common thimble of $w^N$
in the character $\xi$. This identifies all the positive
thimble spaces as claimed. The corresponding negative thimble
spaces, with dual coefficients, are their duals. The
diagonal of a sum pairs the opposite thimbles by the product of
the local pairings. This follows by the product of radial cones
in the intersection test. The orientation sign is determined by
the order of the real factors and their dimensions. In particular
it is independent of the branch labels.

A permutation of factors acts by its signed permutation on the
tensor product since each real factor has dimension one. We
multiply by the same sign to obtain ordinary permutations.
For a pair of opposite factors insert the diagonal of their
curve in $f_i(x)-f_i(x')=0$. On all shared factors, including the
suspension, use the diagonal between the two words. The resulting
cycle over the line has half the sum of the two total dimensions.
The intersection test gives evaluation or coevaluation according
to the direction. At different critical points the two entries
do not meet the diagonal. At the same point the local pairing
is exactly the one used to define $D_i^\vee$. For the reverse
direction the inverse matrix is obtained by duality. Equivalently,
when the two opposite rays are interchanged, the intersection
of the two real one-chains is the negative transpose. The
fixed global orientation sign can be absorbed in the cycle.

For deletion of $d_i$ positive factors first alternate the tensor
labels. This is the unsigned geometric projector. Apply the two
central correspondences of Section~\ref{r:sec:compsum} with
$k=d_i$, keeping all other positions by the diagonal. The shared
positions introduce only their perfect pairings in the local test.
The changed positions have a single surviving line, at total
value $c_i$. The two nonzero scalar pairings on the auxiliary
lines and the determinant line can be normalized over the
coefficient field. This realizes deletion of a volume and
decreases the parameter by $c_i$. Using the reverse construction
realizes insertion of the dual generator of the line. For
negative factors apply the same procedure to $-f_i,V_i^\vee$.
One may normalize its generator independently to be dual to
the positive generator.

Finally, expand each determinant or its dual by antisymmetrization.
The assertion for linear maps follows from Schur--Weyl duality
after moving all dual factors to the other side. The two sides
then have equal tensor degree for each colour and all maps are
spanned by permutations. Thus the preceding operations realize
every required matrix. Their compositions are matrix
compositions because we used the same positive bases at intermediate
stages and the opposite bases were dual to these. The perfect
identification of thimbles and regular fibre homology at the ends
follows from \eqref{r:eq:cleanjet}.

The construction applies first with all intermediate fibres
regular and all restrictions of cycles defined. Over the common
regular locus of the two ends take the closure of the composite
correspondence. Its class restricts to the transported classes
also at points omitted in the calculation. One can use the same
procedure for any finite list of identities, transporting all
ends along the same paths in the translated base. Since the
summands have only one cohomological degree, equality of maps
there is precisely equality modulo homological equivalence
after projection.
\end{proof}

\subsection{The median and the Hodge level}

Let $L_\mu$ be a simple constituent of $D_a$ for $G_D$, with
integer highest weights $\mu_{i,1}\ge\cdots\ge\mu_{i,d_i}$.
A rank-one matrix idempotent on its multiplicity space gives
a summand $H_\mu(t)$ of $H_a(t)$ by Theorem~\ref{r:thm:word}.
Different choices are isomorphic for homological equivalence.
Set
\[
 b(\mu)=\sum_i\left(\sum_{j=1}^{h_i}\mu_{i,j}
                 -\sum_{j=h_i+1}^{2h_i}\mu_{i,j}\right).
\]
Choose any integers $\mu_{i,h_i+1}\le u_i\le\mu_{i,h_i}$.
Let $\alpha_i$ be the partition of the positive entries of
$\mu_i-u_i{\bf 1}$ and $\beta_i$ the partition of the absolute
values of its negative entries in reverse order.

\begin{thm}\label{r:thm:median}
At every regular $t$ the Hodge level of $H_\mu(t)$ is $b=b(\mu)$.
Its geometric coniveau inside the chosen projective model is
$(n(a)-b)/2$. Its Hodge number at the upper extreme is
\begin{equation}\label{r:eq:extremeword}
 h^{(n(a)+b)/2,(n(a)-b)/2} =
 \prod_i \dim\mathbb S_{\alpha_i}K^{h_i}\,
         \dim\mathbb S_{\beta_i}K^{h_i}.
\end{equation}
There is a smooth projective geometric source of dimension $b$,
allowing finite disjoint unions. When the shorter fibre is
regular, one can take the sum with $|\alpha_i|$ positive and
$|\beta_i|$ negative positions of each colour, at
$t-\sum_i u_ic_i$.
\end{thm}

\begin{proof}
For each colour the identity
\[
 \min_{u\in\Z}\sum_{j=1}^{2h_i}|\mu_{i,j}-u|
       =\sum_{j=1}^{h_i}(\mu_{i,j}-\mu_{i,2h_i+1-j})
\]
follows by pairing the outermost entries. All the indicated
medians attain equality. The shorter word thus has length $b$.
Inside the tensor product of its indicated Schur powers take
the Cartan component, of highest weights $\mu_i-u_i{\bf 1}$.
Theorem~\ref{r:thm:word} gives an isomorphism, with twist
$(b-n(a))/2$, from this summand to $H_\mu(t)$ when the shorter
fibre is regular.

We recall the effect of this projection on holomorphic forms.
Before the Cartan projection the calculation with simple poles
at the end of Section~\ref{r:sec:compsum} gives the right hand
side of \eqref{r:eq:extremeword} for the dimension of top forms.
The permutation sign on differentials cancels the sign used
to realize ordinary permutations of thimbles. Both $V_i$ and
$V_i^\vee$ give $h_i$ available forms. The number in
\eqref{r:eq:extremeword} is positive since both partitions have
length at most $h_i$.

Every other component of this Schur product factors through
a word of length at most $b-2$. For each colour the weight of a
tableau pair is the content of the positive tableau minus that of
the negative tableau.
If a highest weight has absolute sum smaller than the total size,
the difference is at least two. Such a weight occurs in the word
given by its positive and negative parts, by the Cartan
construction. In the equality case the contents are disjoint.
Dominance puts the positive support first and the negative support
last. In the subspace at that weight every tableau pair therefore
belongs to the product on two disjoint alphabets. The raising
operators internal to each alphabet force the highest vector
in each factor, giving just the Cartan component with multiplicity
one. The other colours work independently. By Theorem~\ref{r:thm:word}
the shorter factorizations are algebraic with positive shifts in
both Hodge indices on return. They make no contribution to top
forms. This proves \eqref{r:eq:extremeword} at a common regular
parameter. Constancy for the projected variation proves it at
all regular parameters of the original family.

To specialize the geometric source, work over a smooth curve $B$ around the chosen parameter $t_0$
of the original smooth projective family $\mathcal X$. Complete
the shorter family over $B$ and resolve, with total space
$\mathcal Y$ smooth and special fibre $\sum_j m_jY_j$ a divisor
with smooth components. One need only preserve the chosen shorter
family over a dense open. Write $n=n(a)$ and $p=(n-b)/2$.
Take closures of a pair of correspondences giving the projection
through the shorter family, of codimension $b+p$ in both directions.
In
\[
          \mathcal X\times_B\mathcal Y\times_B\mathcal X
\]
intersect their pullbacks and push to the two outside factors.
This total space is smooth by smoothness of $\mathcal X/B$.
The resulting class on the outside factors acts by the desired
projector at $t_0$ since it does on a dense open. Restriction
commutes with proper pushforward. Capping the product with the
special fibre amounts to summing, with coefficients $m_j$, its
restrictions to $X_{t_0}\times Y_j\times X_{t_0}$. On each
smooth component restriction respects products. This gives
the required factorization on cohomology through
$\bigoplus_j H^b(Y_j)(-p)$, without inverting a Lefschetz operator.

The correspondence from a $b$-dimensional source has dimension
$b+p$ and hence image of codimension at least $p$ in $X_{t_0}$.
The extreme Hodge number excludes larger coniveau. It also excludes
a source of dimension less than $b$ with arbitrary Tate shifts.
The same reasoning applies to the sum of coefficient conjugates.
\end{proof}

\begin{cor}\label{r:cor:wordTate}
If every highest weight is constant, the associated summand
is generated by algebraic cycles at every regular parameter.
For any word the multiplicities of these summands in its
thimble representation are the multiplicities of the determinant
characters of $G_D$.
\end{cor}

\begin{proof}
The source in Theorem~\ref{r:thm:median} has dimension zero.
The median formula vanishes exactly when each highest weight
is constant.
\end{proof}
\section{Multiplicative convolution and its boundary}
\label{r:sec:multjet}

The additive comparison also holds with several types of
factors. Take a finite list of covers $f_i:C_i\to\PP^1$ with
finite group coefficients $V_i$ as in Appendix~\ref{r:sec:compsum}. Use
$d_i=2h_i$, $m_{i,b}$ and $c_i$ for their data, imposing the
inversion assumption separately for each $V_i$. Put
\[
  \boldsymbol k'=(d_i-k_i)_i,\qquad
  k=\sum k_i,\qquad h=\sum h_i,\qquad c=\sum c_i .
\]
Use the sums with $k_i$ copies of $f_i$ and a single $w^N$.
Take each coefficient projection and take permutations within
each block. Then
\begin{equation}\label{r:eq:mixedadd}
     M_{\boldsymbol k}(\boldsymbol V,\xi,t)(k-h)
       \simeq M_{\boldsymbol k'}(\boldsymbol V^\vee,\xi,c-t).
\end{equation}
Use the product of the central cycles for the distinct
blocks and place every auxiliary variable on the second side.
The diagonal on the single suspension is used once. All local
pairings are exterior pairings separately for each block.
The dimension is $\prod_i\binom{d_i}{k_i}$ and the holomorphic
multiplicity is $\prod_i\binom{h_i}{k_i}$ by the same arguments
on forms.

\subsection{The non-Kummer summand}
\label{r:subsec:non-kummer}

Assume now that all $f_i$ are unramified at zero as well, and
that $V_i$ has no trivial constituents. Write
\[
      C_\times=\prod_{i,b} b^{m_{i,b}},\qquad
      F_{\boldsymbol k}=\prod_i\prod_{\ell=1}^{k_i}
                                      f_i(x_{i,\ell}).
\]
Use the equation
\[
      Y_{\boldsymbol k,t}^{\epsilon}:\quad
                F_{\boldsymbol k}(1-w^N)^{\epsilon}=t,
      \qquad t\in\Gm,\qquad \epsilon=\pm1 ,
\]
where the factors are all required to be finite and nonzero.
Let $\overline Y$ be the equivariant projective model described
below. Write $B^j$ for the kernel of restriction to $Y^\epsilon$
in $H^j(\overline Y)$, using the same coefficient projections as
for the sums throughout. Define
\[
     L_{\boldsymbol k}^{\epsilon}(\boldsymbol V,\xi,t)
                  =(B^k)^\perp\subset H^k(\overline Y)
\]
using the dual coefficient on the kernel side in the Poincar\'e
pairing. We call a summand Kummer if after a finite covering
$t=s^m$ its monodromy becomes trivial.

\begin{thm}\label{r:thm:multjet}
The Kummer part of the projected projective cohomology is
exactly $B^*$, and its orthogonal complement is concentrated
in degree $k$. The latter has a projector given by algebraic
correspondences modulo homological equivalence. There are
isomorphisms by algebraic correspondences
\begin{equation}\label{r:eq:multjet}
 L_{\boldsymbol k}^{\epsilon}(\boldsymbol V,\xi,t)(k-h)
       \ \simeq\
 L_{\boldsymbol k'}^{-\epsilon}(\boldsymbol V^\vee,\xi,C_\times/t)
\end{equation}
at every common regular parameter, relative on the common open.
If $k_i\le h_i$ for every $i$, the right hand side is supported
in codimension $h-k$, has level $k$ and has extreme multiplicity
$\prod_i\binom{h_i}{k_i}$.
\end{thm}

The non-Kummer part contains the transports of the local
thimbles around zero as well as around the interior critical
values. For products, the local thimble dimensions alone do
not determine its rank.

\subsection{Algebraic projectors for the boundary}
\label{r:subsec:mult-boundary}

Compactify the product of open curves in
$\prod_i C_i^{k_i}\times\PP^1_w$. Take the normalized graph of
the product map to $\PP^1$ and an equivariant toroidal resolution,
restricted to $\Gm$ in the target. A boundary stratum records
which coordinates are zeros or poles of their factor maps, and
their values in the source curves. Over $\Gm$ a boundary stratum requires both a zero and a
pole. At least one of these coordinates belongs to
some $f_i$, hence has multiplicity one. Choose uniformizers in
the constrained factors at the corresponding points. The
graph equation is monomial in these coordinates up to units.
The unit from the remaining, free coordinates can be absorbed
into a uniformizer of multiplicity one. A unit depending on the
constrained coordinates is absorbed in the same
way, giving an \'etale chart along the stratum. Thus locally
one has a torus equation with primitive signed exponent vector.
These charts realize the graph by the subdivisions of orthants
at the hyperplane of exponent zero. One may use functorial
resolution of the normalized graph and its boundary. On the
toric charts the resolution is toric by equivariance for the
torus, and is compatible with the smooth parameters of the
stratum. In particular there is a smooth projective
compactification over regular $t$ with no new critical points
over $\Gm$.

For every orbit meeting a fibre over $\Gm$ the exponent
character vanishes on the rays of its cone and remains primitive
on the quotient lattice. Its fibre on that orbit is a split
torus. Over the initial stratum the splitting is global.
The zeros and poles in the stratum are fixed points on individual
curves, so their uniformizers can be chosen on those curves. The
unit from the free coordinates is a global invertible function
on their product. The torus equation can be split by an
integral cocharacter with pairing one, also absorbing $t$.
Consequently the boundary over $\Gm$ is stratified by products
of open curves and tori times $\Gm$, with projection to the
last factor. This assertion concerns the strata and requires
no trivialization of their gluing.

It follows that each $B^j$ is generated by relative
correspondences from products of smooth projective curves,
including copies of $\PP^1$. By duality the kernel is the image in homology of
the proper boundary. Filter it by closed unions of strata.
For a stratum $S$ in a fibre, the part of weight $-a$ in
Borel--Moore homology $H_a^{\rm BM}(S)$ is the image of
$H_a(\overline S)$ for the product compactification. This
follows by the exact sequence of that compactification and
strictness of weights. The graph closure of the map from
$S$ to its image stratum realizes those lifts on the ambient
fibre. Its restriction over the stratum is the original
graph, by the separated compactification of $S$. Subtract
the lifts and proceed on the closed remainder by the same
exact sequence. Only weight $-a$ can contribute to the smooth
projective target. In cohomology the resulting maps for a
stratum of codimension $b$ have source
$H^{j-2b}(\overline S)(-b)$. These graph closures can be
taken relatively over the regular base and commute with
cohomological restriction. In particular $B^j$ has trivial
monodromy.

Conversely, any Kummer constituent of degree $j\le k$ restricts
to zero on the affine fibre. Pull back by $t=s^m$ so that such
a class is invariant. By the global invariant cycle theorem
it lifts to a compactification of the total space. The open
total space before the base change was the product of the
open curves. The pullback of that product under $t=s^m$ is
finite \'etale there. Its cohomology is the direct sum over
characters of $\mu_m$ of the cohomology of the product twisted
by the corresponding Kummer system on each factor, using the
appropriate signs. Every factor has zero projected $H^0$.
For $f_i$ a nontrivial Kummer twist has nontrivial inertia at
a simple zero, and the trivial twist has no $V_i$-multiplicity
on constants. On the $w$ curve there is a simple zero or
pole at each $N$-th root of unity, and $\xi\ne1$ removes constants.
K\"unneth gives vanishing in degrees $j<k+1$. Restricting the
lifted class proves the assertion. This step explains why one
removes trivial constituents in the product calculation.

Finite nonzero degenerations have isolated hypersurface
singularities in the interior, so their local monodromy is
trivial outside middle degree. Thus away from the middle degree
we only have systems on $\Gm$. Semisimplicity of geometric
monodromy for the smooth projective family and quasi-unipotence
at the ends imply that these are Kummer. Hard Lefschetz with
an invariant relatively ample class gives the same conclusion
about $B^j$ for $j>k$ by cup product from $j<k$. The pairing
on the Kummer sector is nondegenerate by semisimplicity and
duality. In particular $L$ is the sum of the irreducible
constituents on which some local monodromy away from $0,\infty$
acts nontrivially.

The finite coefficient summands can be treated together with
their duals on a rational direct sum, with an invariant positive
form on the coefficient spaces. In degree $k$ use the sum $A$
of the graph correspondences from product compactifications
onto $B^k$, with the appropriate source degree projectors.
The source polarization $b_{\mathrm{src}}$ and its inverse are
algebraic by the point and diagonal projectors on each curve and
the tensor product polarization. The map
$A b_{\mathrm{src}}^{-1} A^t$, with the target identified with
its dual by Poincar\'e duality, has image $B^k$ and kernel its
orthogonal complement, since the kernel of $A$ is a Hodge
substructure and is nondegenerate for $b_{\mathrm{src}}$.
Since $B^k$ itself is nondegenerate, the image
projector is a polynomial with zero constant term in this map
by Cayley--Hamilton on the image. In lower degrees use the
same argument with target pairing given by cup product with
the power $k-j$ of the ample class. The target there is all
of the projected cohomology in that degree and the pairing
is nondegenerate. This gives the lower-degree projectors,
zero on all other degrees by the source degree projectors.
Their transposes give the higher-degree projectors. Subtract
all these from the finite projector to get the claimed
projector onto $L$. The construction uses relative cycles
on a dense open, and taking closures specializes the projector
over the regular locus. In particular the orthogonal complement
here is realized as a projective direct summand for homological
equivalence.

\subsection{Pairing the marks before and after induction}

For products we need a central cycle with no suspension,
again allowing auxiliary variables. We describe a way to
pair every mark while keeping zero and infinity unramified.
For a block induced from a finite character on a curve
$p:D\to\PP^1$ let $P_j,Q_j$ be the simple zeros and poles
of $p$, in a chosen pairing, $1\le j\le n$. Let the character
be unramified at those points and have marks $b_i$ of orders
$a_i$ elsewhere. Use logarithmic differentials $s$ with
at most simple poles at these points and marks. Their zero
divisors as sections of this bundle have degree
$2g(D)-2+2n+\#\{b_i\}$. As long as the residues at $P_j,Q_j$
are nonzero, Weil reciprocity gives
\[
  \frac{\prod_{x\in Z_s}p(x)}
       {\prod_{x\in Z_{d\log p}}p(x)}
       =\prod_{j=1}^n
           \frac{\operatorname{res}_{P_j}s}
                {-\operatorname{res}_{Q_j}s}.
\]
Order the blocks by $\nu$. Starting with $A_1=1$, prescribe
residues $(v_j,-v_j)$ at $j<n$ and
$(A_\nu,-A_{\nu+1})$ in the last pair of block $\nu$, with
\[
       r_i=\operatorname{res}_{b_i}s,\qquad
       A_{\nu+1}=A_\nu+\sum_{i\text{ in block }\nu} r_i.
\]
Use the open where $v_j,A_\nu$ are nonzero. These are valid
residue data with $g(D)$ free holomorphic coordinates in each
block, fixing the scalar of $s$ successively. On the cyclic
character quotient use $r_i=u_i^{a_i}$, as in
Lemma~\ref{r:lem:centraljet}. The finite lift exists by the same
meridian calculation on the affine cone of sections. Meridians
of end hyperplanes have trivial character. Mark meridians have
the characters at the marks and coincidences give their product.
This calculation follows by tracking the zero divisor at the
specified points. One can first use the full space of sections
before imposing the residue rules. Its evaluation hyperplanes
are reduced since the logarithmic canonical bundle is generated
at the marked points by the residue exact sequence.

If all the marks pair by inverse characters, impose
$u'=\exp(\pi\sqrt{-1}/a_i)u$ on each pair. The product of
values stays at the central value, since the total residue
sum over marks is zero. Take the closure of the finite lift
in the ordered products over $\Gm$. Near the tuple of zeros
of $d\log p$ the chosen coordinates $v_j=A_\nu=1$ are units.
The normalized sections are recovered from their divisors
successively, so the closure introduces no extra branches
there. In the logarithmic coordinates
$\log(p(x)/p(x_0))$ at the critical points and marks, the local
intersection test of Lemma~\ref{r:lem:centraljet} applies. At
$r_i=0$ the free $v_j$ and holomorphic parameters have
dimension $g(D)+n-1$, half the quadratic dimension, and are
isotropic by the product identity. At the marks the last
symmetric coordinate is $r_i$ times a unit with constant term
one using the normalization by $d\log p$. Thus this cycle of
half the ambient dimension has a nonzero local pairing on the
top exterior lines.

For general $V_i$ first use $V_i\oplus Q_i\simeq P'_i$ as in
the sum calculation and consider $A^{(i)}=P'_i\oplus Q_i^\vee$.
The list of nontrivial eigenvalues downstairs is paired while
the list of marks on the intermediate curves may fail to be
paired. The following construction repairs this difference on
a projective line. For every finite orbit with nonempty local
list
\[
            R_e(\alpha)=\{\gamma:\gamma^e=\alpha,\quad
                                    \gamma\ne1\}
\]
choose $\beta$ with $\beta^e=\alpha^{-1}$. Append the cyclic
map $z\mapsto M(z^e)$ with $M$ a fractional linear map taking
$0,\infty$ to distinct points of $\Gm$. Give it the character
pulled back from the target with scalar $\beta$ at $M(0)$,
$\beta^{-1}$ at an ordinary point of $\Gm$ and no other
nontrivial scalar. Its source marks are $\alpha^{-1}$ at zero
and $e$ copies of $\beta^{-1}$ at the ordinary fibre, omitting
every trivial mark. Append one identity map with $e$ copies
of $\beta$ for each orbit, at distinct points of $\Gm$.
This character exists since the product of all the $\beta^e$
is one, by the relation among local characters on each
intermediate curve. All zero and pole fibres are simple.

On the source curves all marks now pair, so the preceding
construction gives the first central cycle for the required
and auxiliary coordinates together. For the auxiliary
coordinates alone the blocks $Q_i,Q_i^\vee$ pair directly.
Decompose each appended cyclic map by its deck characters.
Its target lists are $R_e(\alpha^{-1})$ at $M(0)$,
$R_e(1)$ at $M(\infty)$ and $e$ copies of $\beta^{-1}$ at the
ordinary point. The first lists pair globally by the inversion
hypothesis downstairs, the second lists pair including a
possible sign from each even index, and the last copies pair
against the appended identity map. The total number of signs
from the second lists is even by Riemann--Hurwitz on the
original intermediate curves. All these blocks are now
rank-one characters on the base, so the same central cycle
construction applies to the auxiliary variables alone.
Both decompositions use the finite trace and shuffle rules
above. This proves existence of the two cycles and their duals
with every zero and pole still simple. Their dimensions are
half the respective numbers of coordinates. In particular the
number of auxiliary coordinates is even.

\subsection{Local thimbles at all critical values}

\begin{proof}[Proof of Theorem~\ref{r:thm:multjet}, comparison]
With $B$ the product in the auxiliary coordinates and $C_B$
its centre, take
\begin{align*}
 g_1&=F_{\boldsymbol k}(1-w^N)^\epsilon,\\
 g_2&=\frac{C_\times C_B}{F_{\boldsymbol k'} B}
                                                  (1-v^N)^\epsilon,\\
 g_3&=\frac{C_\times}{F_{\boldsymbol k'}}
                                                  (1-v^N)^\epsilon.
\end{align*}
Use the two central cycles and the same diagonals as for sums.
These are correspondences over $\Gm$. Take a small closed
disc about any finite nonzero critical value, containing no
other critical values of any of the three product maps.
Use the relative thimble spaces over this disc, taking the
appropriate projections. In local logarithms the calculation
is exactly the exterior pairing calculation of
Section~\ref{r:sec:compsum}. In particular the first two
values coincide on a pair of thimbles precisely at the
required product of branch values, and the exterior projection
kills any contribution with noncomplementary multiplicities.
The local intersection calculation also applies when several products agree. The second
pairing uses the diagonal and the dual auxiliary central
cycle. Together these give isomorphisms on the local relative
thimbles at every such critical value.

In a regular fibre let $J$ be the sum of the images of the local
thimbles under the boundary maps, transported by all paths
in the regular locus. Middle homology and cohomology are
identified by Poincar\'e duality. The image is orthogonal to
$B^k$, since the vanishing cycles are represented in Milnor
balls away from the boundary and $B^k$ is a local subsystem.
On the other hand, the orthogonal complement of $J$ is fixed
by every small finite nonzero monodromy and its conjugates.
A class annihilating the local boundary image extends
over the disc by the exact sequence of the pair. Thus this
complement is a system on $\Gm$ and is Kummer by semisimplicity
and quasi-unipotence. We conclude that $J=L$. This argument
does not require the independent thimbles of a local singularity
to have independent images in the projective fibre.

The maps on thimbles commute with the corresponding boundary
maps. Consequently the composite takes the span $J$ onto
its counterpart for $g_3$, by transport along all paths.
The reverse construction with the complementary indices,
dual finite coefficients, opposite exponent and variable
$C_\times/t$ gives a surjection in the other direction.
It follows that the maps are isomorphisms. Use the algebraic
projectors, then normalize inverses by Cayley--Hamilton as
in the sum comparison. The same specialization argument
extends the composite to every common regular parameter.
\end{proof}

\subsection{Deformation from a sum to a product}

The two geometries meet in a family defined, for $q\ne0$, by
\[
  \prod_{i,\ell}(1+q f_i(x_{i,\ell}))
                    (1+\epsilon q w^N)^\epsilon=1+qt .
\]
Subtract one from each side and divide by $q$, clearing the
unit denominator when necessary. The fibre at $q=0$ on this
open is the additive equation. On compact sets the maps
to the $t$-line approach the additive maps smoothly. Near a
critical tuple the logarithm divided by $q$ yields the
corresponding local powers, with coefficients tending to
one. Thus the complement calculation deforms at the level
of the local intersection test. The potential at any one
branch value changes from $b$ to
$q^{-1}\log(1+qb)$ on a fixed bounded neighbourhood.

More precisely, for small $q\ne0$ take a regular reference value
and a system of paths to the finite additive critical values.
The compact vanishing cycles obtained in the affine chart
can be continued using slightly perturbed paths and Milnor
balls. At coincident critical values take disjoint balls and
approach the nearby split values from a common boundary point
of a small disc. The cycles can be represented in a fixed
compact portion of the chart over those discs and paths,
by choosing local transports in compact neighbourhoods of the
original chains. Their projected intersection matrix against
the dual cycles is that at $q=0$, since intersections can be
computed on these compact chains in nearby smooth fibres.
It has full rank $\prod_i\binom{d_i}{k_i}$ by
\eqref{r:eq:cleanjet}. Hence at least this many independent
classes survive in $L$ for these small nonzero parameters.
We do not use this deformation to lift an arbitrary class
from the special fibre. The algebraic cycles for $q\ne0$
were constructed directly on that side.

\begin{proof}[Proof of Theorem~\ref{r:thm:multjet}, coniveau]
For $\epsilon=-1$ write $w^N=1-F_{\boldsymbol k}/t$.
A top form in the $\xi$-part has shape $\omega/w^j$ as above,
where $\omega$ must have at most logarithmic poles above the
poles of the $f_i$ and no other poles on the source product.
The same generic-divisor calculation as for sums proves
necessity. We check sufficiency at corners where some values
tend to zero and others tend to infinity. In those arguments
use $z_i=f_i$ and annuli $R_i\le|z_i|\le2R_i$ with dyadic
$R_i$. Integrating one argument first shows that the integral
of the absolute square on this box is bounded by a constant
times
\[
   \prod_{R_i<1} R_i^2\cdot
                 \min\bigl(1,(\prod_i R_i)^{-2j/N}\bigr).
\]
After scaling to fixed annuli the remaining factor is
$|1-a z|^{-2j/N}$ on a fixed annulus, with $|a|$ comparable
to $\prod_i R_i$. Its integral is uniformly bounded when $a$
is bounded, and is $O(|a|^{-2j/N})$ for large $a$. The dyadic
sum converges by bounding the minimum by its second entry,
since $0<j/N<1$. At an interior branch point regularity follows
from smoothness of the branch. For $\epsilon=1$ invert the
$f_i$ and $t$ and use the same calculation with the zeros in
place of poles. The multiplicities of holomorphic one-forms
with simple poles at the zero fibres are again $h_i$, by
applying the sum result to $1/f_i$.

The $B^k$ part has no holomorphic $k$-forms since its generating
correspondences all have positive Tate shift. Thus the
holomorphic multiplicity of $L_{\boldsymbol k}^\epsilon$ is
$\prod_i\binom{h_i}{k_i}$. The comparison by a cycle of
dimension $h$ gives the asserted support for the other side.
The extreme multiplicity gives sharpness when all $k_i\le h_i$.
\end{proof}

\subsection{Kummer twists and an elliptic surface}
\label{r:sec:multtwist}

For each $i$ independently take roots $r_{i,\ell}^{M_i}=
f_i(x_{i,\ell})$ and a character $\alpha_i$ in that root
coordinate, identical within a block. This replaces the
corresponding factor by its finite Kummer twist. Since the
original covers are unramified at zero and infinity, these
Kummer extensions of their function fields have full degree.
Write $\boldsymbol\alpha$ for this extra list.

\begin{cor}\label{r:cor:multtwist}
The projector assertion and the comparison \eqref{r:eq:multjet}
hold for these twists, using $\boldsymbol\alpha$ on the left
and $\boldsymbol\alpha^{-1}$ on the right. The support assertion
in codimension at least $h-k$ remains valid for $k\le h$.
Write $\alpha_i(\zeta_{M_i})=\zeta_{M_i}^{j_i}$ and let
$a_i\in[0,1)$ represent $-\epsilon j_i/M_i$ modulo one.
At any embedding with $a_i+j/N\le1$ for all $i$, the same
extreme multiplicity holds. This includes arbitrary quadratic
twists with quadratic suspension.
\end{cor}

\begin{proof}
For each $i$ take the central construction separately, including
its own auxiliary coordinates. On its central cycle the product
of the values of all those coordinates together with the original
factors of colour $i$ is constant. Adjoin the same roots for
the auxiliary coordinates. Choose one lift of the product
root of this constant, taking its full inverse image in the
individual roots. Over each tuple this removes the independent
root actions except for the subgroup with product one.
The character on the ordered tuple factors through the product,
so its evaluation on the lift is a nonzero scalar times the
old evaluation. The same choice is made for the separate
central cycle of the auxiliary coordinates. This works over
$\Gm$ where all these additional covers are \'etale. Thus
the opposite-thimble pairing remains perfect. Dualization
on passage to the second positive thimble gives the inverse
characters there.

Two boundary details change. In the toroidal chart the signed
exponents need no longer be primitive. If their greatest common
divisor is $D$, the orbit over each free stratum is a torus
times the cover obtained by taking a $D$-th root of $t$ divided
by the product of free values. Split the primitive
character on the quotient lattice. Parameters at fixed marked
points may be chosen analytically, or \'etale locally, with
their individual maps equal to pure powers, so the units there
are constants on the stratum. After taking $t=s^D$, the cover
of the free stratum is dominated by products of open curves,
by adjoining a $D$-th root in each free argument separately.
Taking a common multiple of the $D$ works on all strata.
Consequently the weight argument still applies, using normalized
finite trace and the graph closures on those product covers.
The boundary is now Kummer. The projector obtained after
base change is the intrinsic orthogonal projector, so averaging
over that finite base change descends it for homological
equivalence. In the open total space each original $f_i$ factor
still has vanishing projected $H^0$. If the new twist cancels
the base Kummer character one uses the absence of trivial
constituents of $V_i$. All remaining steps in the comparison
are unchanged.

To check the forms, invert coordinates first for $\epsilon=1$.
Then in the inverse suspension convention the form has extra
factors $f_i^{-a_i}$, interpreted on the root covers. The
generic zero and pole tests still require a regular downstairs
form at the zeros and at most logarithmic poles at the poles,
since $a_i+j/N\le1$. In the dyadic estimate there is an
additional factor $\prod_i R_i^{-2a_i}$ with the indices now
repeated over the factors. Bound the minimum by
$(\prod_i R_i)^{-2\delta}$ with $0<\delta<j/N$.
This gives summable bounds at both ends since
$0<a_i+\delta<1$. This proves the claimed multiplicity.
\end{proof}

In the elliptic interpretation one of the factors carries a
Kummer twist. Let $F:\PP^1_x\longrightarrow\PP^1$ be a rational function of degree
$n\ge2$ unramified at zero and infinity, with deleted permutation
coefficient $V$ of its Galois closure. Let $a,b$ be distinct
nonzero constants, and use as second map the degree-two projection
from $v^2=(u-a)(u-b)$ to $u$, with sign coefficient $\delta$.
Assume $T\ne0$ and $a/T,b/T$ regular for $F$. Put
\[
  W_T=H^1\bigl(\PP^1_z,j_*(V\otimes R^1\pi_*\Q)\bigr),\qquad
  \pi:\ y^2=(u-a)(u-b)(u-Tz),
\]
where the elliptic curves are completed and the local systems
are taken on the common regular open, with inclusion $j$.
The representation $V$ here is on the $z$-line.

\begin{cor}\label{r:cor:ellipticjet}
Let $f_1=1/F$ and $f_2=u$ on the double cover. Take
$\boldsymbol k=(1,1)$, $\boldsymbol V=(V,\delta)$,
$\epsilon=-1$ and the negative character on both the
suspension and the first Kummer root, leaving the second map
untwisted. Then
\[
  L_{(1,1)}^{-}(\boldsymbol V,\xi,\boldsymbol\alpha,T)
                \simeq W_T .
\]
In particular $\dim W_T=4(n-1)$ and the complementary product
in $(2n-3,1)$ arguments with the opposite suspension
has its non-Kummer part isomorphic to $W_T(-(n-2))$ whenever
both ends are regular. The isomorphisms are by algebraic
correspondences for homological equivalence.
\end{cor}

\begin{proof}
Before removing the constant permutation summand use the
rational source of $F$. The equations are
\[
       r^2=f_1,\qquad v^2=(u-a)(u-b),\qquad
                          w^2=1-f_1u/T.
\]
The three negative characters are obtained by quotienting by the
even sign changes and taking the remaining negative character.
The invariant coordinate $Y=vwr/f_1$ satisfies
\[
            Y^2=(-1/T)(u-a)(u-b)(u-TF(x)).
\]
The constant factor can be removed after extracting a square
root of $-T$. Without the $r$ coordinate one would retain an
extra quadratic twist in $x$.

On the open product the quotient is the corresponding double plane over
$F\ne0,\infty$ and $u\ne0,\infty$. Its singularities are
ordinary double points at the crossings of the branch curves.
Resolution adds no negative classes at these points, since
each exceptional curve is invariant. The relatively minimal
elliptic model over $\PP^1_x$ has fibres $I_2$ over
$F=a/T,b/T$ and $I_2^*$ at the poles of $F$. These are the
usual Legendre fibres under an unramified change of parameter
at the three cusps. Inversion acts trivially on their components.
For $I_2^*$ it fixes the multiplicity-one components since
the component group has exponent two, and then fixes the other
vertices of the graph. The section, fibre and component classes
therefore have no negative part. Over $u=\infty$ there is
the zero section, and $u=0$ gives a single invariant
multisection since $F$ has a simple pole. The other omitted
fibres over $F=0,\infty$ have invariant components too.
Thus on the negative part no degree-two class is lost upon
restriction to the indicated open. Conversely the weight-two
part of the open cohomology is obtained from the smooth
compactification, by the weight exact sequence. These statements
can be applied on the common regular open with the nodes
removed, since removing points of a smooth surface does not
change degree two and the exceptional classes at the nodes
are invariant. Finite quotient maps identify the cohomology
of the quotient with the invariant part over $\Q$. The
identifications on the weight-two images are implemented by
the closures of the quotient graphs and their transposes,
using the projectors already constructed.

By the Leray decomposition for an elliptic surface with section,
the negative part is the parabolic cohomology of the relative
first cohomology over the $x$-line. In fact the degree-zero
direct image gives the fibre class and the degree-two direct
image gives the section and fibre components. In degree one
the stalks are the invariant cycles. Finite pushforward along
$F$ gives the permutation coefficient on the $z$-line, by
taking local invariants at every branch. Its trivial component
has zero parabolic cohomology. The rank-two Legendre
system has defects $1,1,2$ and has no global invariants.
The same reasoning on the $x$-line gives $4n-4$ for the
dimension, since the total defect there is $4n$ and the
pulled-back system still has no invariants. The latter follows
also from the two unipotents with distinct invariant lines,
whose powers lie in the finite-index subgroup. The finite
character projector removes exactly the trivial permutation
component. In particular the weight-two image in question is
$W_T$. Now $d_1=2n-2$, $d_2=2$, so the comparison of the
corollary follows from \eqref{r:eq:multjet}.
\end{proof}

There is an additive realization of precisely the same
elliptic surface. Use the maps $-TF$ and $u$ with a quadratic
suspension and $t=0$. The two negative signs give
$(vw)^2=(u-a)(u-b)(TF-u)$. The preceding quotient argument
applies, with only $F=\infty$ and $u=\infty$ at the boundary.
Hence \eqref{r:eq:mixedadd} and \eqref{r:eq:multjet} give a
correspondence between the additive and multiplicative
complementary summands through the same surface. For the
icosahedral quintic these have eight arguments, rank $16$,
and support of codimension three. The comparison concerns
one copy of $W_T$. It supplies no volume tensor on sixteen
copies by itself.

\section{Signed products and Schur functors}
\label{r:sec:multwords}

Use the words, tensor spaces $D_a$ and group $G_D$ of
Section~\ref{r:sec:words}. Assume as in Section~\ref{r:sec:multjet}
that the covers are unramified at zero and infinity, that the
finite lists are inversion-stable and that the $V_i$ have no
trivial constituent. Fix independent root characters $\alpha_i$
as in Corollary~\ref{r:cor:multtwist}. The character of the
suspension is $\xi$. Write
\[
  C_i=\prod_b b^{m_{i,b}},\qquad r_i=\dim V_i.
\]
For a word $a=((i_\ell,\sigma_\ell))_\ell$ take
\[
    \prod_\ell f_{i_\ell}(x_\ell)^{\sigma_\ell}
                       (1-w^N)^{\epsilon}=t,
       \qquad \epsilon=\pm1 .
\]
Use the coefficient $V_i\otimes\alpha_i$ in positive factors
and its dual in negative factors, always using the root coordinate
of $f_i$ to specify $\alpha_i$. Take no permutations initially.
Let $L_a^\epsilon(t)$ denote the projected non-Kummer part as
defined above. The boundary and projector proofs apply unchanged
to signs, since $1/f_i$ is again unramified at zero and infinity.
Here as for sums the empty word is allowed. Its single
$\xi$-line has monodromy at $t=1$.

\begin{thm}\label{r:thm:multword}
Suppose $s_i(a)-s_i(b)=l_i d_i$ for all colours. Put
$t'=t/\prod_i C_i^{l_i}$ and assume both end fibres regular.
Every map
\[
           D_a\longrightarrow
           D_b\otimes\bigotimes_i(\det D_i)^{l_i}
\]
equivariant for $G_D$ is realized by algebraic correspondences
between $L_a^\epsilon(t)$ and
$L_b^\epsilon(t')((n(b)-n(a))/2)$ with the dual action on
cohomology. The rule respects composition
modulo homological equivalence.

More precisely, give each local summand of $D_i$ the label of
its critical value in $\Gm$, using the reciprocal label on
$D_i^\vee$, and multiply labels in tensor products. The matrix
acts on local thimbles with these labels. Its action on the
projective summands commutes with the maps from those local
thimbles transported along arbitrary common paths. No choice
of a global thimble basis of the projective summand is required.
\end{thm}

\begin{proof}[Realization and compatibility]
The labels give a grading by the multiplicative group. A volume
of colour $i$ has label $C_i$, and evaluation has label one.
Use small discs about the finitely many relevant critical
values, in local coordinates $\log(t/t_0)$ about each centre,
with the same final ray on every positive thimble. Translations
by nonzero multiplicative constants preserve those coordinates.
For one factor choose the local spaces of $f_i$ on that ray and
the dual spaces on the opposite ray. Trivialize the Kummer
coordinates locally there. The critical values are nonzero and
finite, so the additional roots are unramified at all those
points. Use the tensor product of the local identifications at
each ordered tuple. This gives on the direct sum of all the
local relative groups the graded tensor space just described,
with one common suspension line.

The signed geometric permutation realizes each ordinary
permutation. Evaluation and coevaluation are given by the
diagonal between an entry and an opposite entry, including
the root coordinate, over the relation
$f_i(x)f_i(x')^{-1}=1$. They have the claimed local matrices
since the intersection pairing on the diagonal identifies the
dual thimbles. A positive volume is deleted using the two
central cycles of Section~\ref{r:sec:multjet}, unchanged entries
being carried by their diagonals. In detail the intermediate
target, in the original parameter, has potential
\[
            \frac{C_i C_B}{B}\,
            \prod_{\ell\ {\rm unchanged}}
                     f_{i_\ell}^{\sigma_\ell}(1-v^N)^\epsilon,
\]
where the suspension factor occurs just once. The last target
has the factor $C_i$ in place of $C_i C_B/B$. We use the
same chosen lift of the product root throughout this operation.
The exterior and auxiliary line scalars are nonzero and can
be normalized. They do not depend on the unchanged labels
by the diagonal test. Reversing the procedure gives insertion.
For a negative volume use $1/f_i$ and dual coefficients,
replacing $C_i$ by $C_i^{-1}$. These integral diagrams span all
the indicated linear maps by expanding the determinants and
applying Schur--Weyl duality. In particular every matrix is
homogeneous of the required label shift.

The boundary of each local relative group lands in the
non-Kummer part. For a finite diagram calculation transport
along paths avoiding the union of the bad values for the
intermediate maps, with all parameters brought back to the
same base. Removing extra regular points does not change the
span of transported images. The calculation of $J$ in the
proof of Theorem~\ref{r:thm:multjet} therefore shows that every
matrix identity gives an identity on the projective summands.
Inserting the algebraic projector causes no change to these
images. This proves compatibility with linear combinations
and compositions, also when the set of critical products has
collisions. Closures and specialization give the assertion at
all common regular parameters.
\end{proof}

\section{Fermat coefficients in central correspondences}
\label{r:sec:universal}

Two determinant lines can contribute a Hodge class to a tensor
product even if their individual Hodge types are off the diagonal.
To retain the individual Fermat lines in the correspondence, we
use the tautological line over the projectivized cone.

\subsection{The incidence over a Fermat variety}

Use any nontrivial irreducible finite coefficient $V$, with
ordinary infinity, and ordinary zero for products. Put
\[
  \Delta(V)=\mathcal J(A(V))=D_{\PP^1}(V)(-r),\qquad
                   r=\dim V.
\]
It has weight $d$ and
$\Delta(V^\vee)=\Delta(V)^\vee(-d)$.
All equalities of summands in this section are for homological
equivalence.

\begin{lem}\label{r:lem:universalline}
One can insert a full alternating thimble block of $d$ positive
factors of colour $V$ by a correspondence with the extra source
$\Delta(V)$. Deletion has the same line on the target.
A negative block uses $\Delta(V^\vee)$. The changes in the
parameter are those of Theorems~\ref{r:thm:word} and
\ref{r:thm:multword}. The assertion concerns the projected
additive cohomology and the non-Kummer part for products.
For products we restrict here to no extra root characters.
\end{lem}
\begin{proof}
First work with the inducing curves of
$P'\oplus Q^\vee=V\oplus Q\oplus Q^\vee$, using the notation
of Section~\ref{r:sec:conebridge}. Let $I$ be the list on the
inducing curves, $s=|I|$ and $b=d+2d(Q)$ the number of factors.
All poles are simple. For the unmarked quadratic variables
the central calculation gives a maximal isotropic plane
of dimension $(b-s)/2$. For the marks take the incidence
\[
       x\in\A^s,\quad p\in Z=\left\{\sum x_i^m=0\right\}
                 \subset\PP^{s-1},\qquad x\in\text{the line }p .
\]
Thus one uses the total space of $\OO_Z(-1)$, including its
zero section. Take $m$ divisible by all orders $a_i$, and set
$r_i=x_i^m,\ u_i=x_i^{m/a_i}$. Keep the free quadratic
parameters as before. Choose the root lifts over the
affine parameter space after $r_i=u_i^{a_i}$, before restricting
to the incidence. This fixes the phases on all components at
once, including for $s=2$. If $s=0$ omit the incidence and take
the unit. Otherwise the dimension of this cycle in the
central fibre times $Z$ is
\[
                        (b-s)/2+s-1=(b+s-2)/2.
\]
The same construction works for the residue condition in
the multiplicative case. All choices of simple end residues
in that construction are units near the test configuration.

Here the cone calculation is a calculation with a cohomology
input. For $\alpha\in H^{s-2}(Z)_I$, pull $\alpha$ to the
incidence and push with supports to $\A^s$, using properness
of the projection. Off the vertex the result is the pullback
of $\alpha$ on the punctured cone followed by Gysin.
The first pullback is injective on the indicated character by
the Gysin sequence, since $H^{s-4}(Z)_I=0$ by weak Lefschetz.
Support at the vertex has trivial character. The proof
of Lemma~\ref{r:lem:conetest}, which uses only residues and
finite trace, proves nonvanishing for this class without any
parity condition on $s$. It also identifies the character.
Multiplying $x_i$ by $\zeta_m$ multiplies the local marked root
by $\zeta_{a_i}$, hence the retained direction and the output
have the same character for the covariant actions. One can
equivalently test with the dual character on the thimbles.
The transfer over the ordered roots and the weighted rescaling
of Section~\ref{r:sec:conebridge} respect this calculation, keeping
$p$ fixed. The intersection with the resulting local test
is the exterior pairing times a nonzero map of lines.

The line supplied for this block of weight $b$ is
$H^{s-2}(Z)_I(-(b-s+2)/2)=\mathcal J(I)(-(b-s)/2)$.
By the rank-one determinant formula on the inducing curves
this is
\[
          \Delta(V)\otimes K(-d(Q)).
\]
For an individual nontrivial inducing character with
$n$ simple poles of the map and genus $g$, its factor count
is $2g-2+2n+s_{\rm block}$ and the twist of the curve
determinant is $-n$. A trivial inducing character instead
has twist $1-n$. Equivalently, compare the ordinary curve
determinants first and then twist to weight $b$.
The auxiliary blocks $Q,Q^\vee$ alone have a central cycle
with nonzero index by inverse pairing. Their deletion cancels
$K(-d(Q))$ and the auxiliary translation. This is precisely
the two-step calculation with auxiliary variables above,
now with the constant projective factor $Z$ carried along.
On homology it uses the relative K\"unneth formula with
$H_{s-2}(Z)$, and on cohomology the middle pairing with the
dual coefficients. Products with unchanged factors use the
diagonal as before.

The reverse maps are constructed with the opposite relative
pairings and the dual character on $Z$. Their composites on
the selected lines are nonzero scalars. Normalizing these
scalars gives inverse maps, by the additive thimble bases or
the span of transported thimble boundaries for products.
\end{proof}
\section{The tensor formula for the multiplicative fibre functor}
\label{r:sec:fibrefunctor}

For a root of unity $\lambda$, let $\mathscr L_\lambda$ denote the
Kummer system with monodromy $\lambda$ at zero. For a constructible
complex $\mathscr P$ on $\Gm$ set
\[
     \Omega_\lambda(\mathscr P)=
       R\Gamma(\A^1,j_{0!}(\mathscr P\otimes\mathscr L_\lambda)).
\]
Here $j_0$ includes the punctured line into the line. Equivalently
we extend by zero at zero and by derived direct image at infinity
before taking cohomology of the projective line. We work with
the mixed Hodge structures of these operations. We use Saito's pure direct image and nearby cycle theorems
\cite{SaitoPure,SaitoMixed}, in the conventions of Schnell \cite{Schnell}.
The functor $\Omega_\lambda$ kills every Kummer local system,
including its shifts. This follows by the relative cohomology
of a disc and its centre for the trivial character and by
acyclicity on $\Gm$ for every nontrivial character.

Let $L$ be a simple non-Kummer local system
of weight $n$ on an open subset of $\Gm$, with pure
intersection complex $\mathscr P$ of weight $n+1$. The group
$\Omega_\lambda(\mathscr P)$ is concentrated in degree zero.
Its pieces below weight $n+1$ are the invariant bottoms of
the local Jordan blocks at zero with eigenvalue $\lambda^{-1}$.
Its pieces above weight $n+1$ are the coinvariant tops at
infinity with eigenvalue $\lambda$, twisted by $(-1)$.
A block of length $\ell$ contributes at weight $n+1-\ell$
or $n+1+\ell$ respectively.

Extend the twisted intersection complex first
by middle extension at both ends. Its cohomology is pure of
weight $n+1$ in degree zero, with the other degrees zero since
there are no global invariants or coinvariants. Replacing the
middle extension by extension by zero at zero adds the kernel
of the local logarithm on the unipotent nearby cycles in degree
zero of the global cohomology. This kernel is the
degree $-1$ stalk of the middle extension. Replacing the middle
extension at infinity by derived direct image adds the cokernel
of the logarithm with target twisted by $(-1)$, also in degree
zero. These are the two exact triangles for the end points,
or equivalently the kernel and cokernel description from
nearby cycles on a curve. The limit weight filtration is the
monodromy filtration centred at $n$. Thus in a length $\ell$
string the kernel is in weight $n-\ell+1$ and the twisted
cokernel in weight $n+\ell+1$. A punctual summand of weight
$n+1$ contributes only at the centre.

\subsection{Comparison with the tensor product}

Consider first the whole ordered word. Let $s=n+1$ be the
number of positions including the suspension. Use on each
value coordinate the finite direct image in the required
coefficient, denoted $\mathscr F_i$ in degree zero, with the last one
from the suspension. Put
\[
  \mathscr F=R\overline\pi_* K[s]
\]
in the projected coefficients on the projective product
family $\overline\pi$ over $\Gm$, including the critical
fibres. Its total space is smooth. By the projective
decomposition theorem its summands with strict support the
base are middle extensions up to shift. Apart from Kummer
systems they come from the weight $n$ variation $L_a^\epsilon$
in perverse degree zero, as proved above. Point-supported
summands can occur only in this same perverse degree. 
Vanishing cycles are concentrated in perverse degree zero
because all singularities over $\Gm$ are isolated in the
interior, and the shifted vanishing cycle functor is exact
for perverse sheaves. A point-supported summand survives
that functor at its supporting point.
Hence $\Omega_\lambda(\mathscr F)$ is concentrated in degree
zero and its off-centre weights come precisely from
$L_a^\epsilon$ by the preceding calculation.

We verify the natural mixed Hodge isomorphism
\begin{equation}\label{r:eq:tensoromega}
          \Omega_\lambda(\mathscr F)
                    \simeq \bigotimes_{i=1}^{s}
                                  \Omega_\lambda(\mathscr F_i[1]).
\end{equation}
This is the argument of Deligne and Katz for the fibre functor
with the projective boundary included. Absorb the common
Kummer character into every factor by the product rule and
write $\mathscr F_i$ for the resulting factors temporarily. Extend each
on $\PP^1$ by $!$ at zero and $*$ in the derived sense at
infinity. Let $A$ be their external product on $(\PP^1)^s$,
with the total shift $[s]$. Delete from this product all
corners having both a zero and a pole, obtaining $U$ on
which multiplication $\pi:U\to\PP^1$ is defined. The
restriction to the deleted locus of $A$ and of its Verdier
dual is zero, using respectively the zero and the pole.
Consequently
\[
            R\Gamma_c(U,A)\longrightarrow R\Gamma(U,A)
\]
is an isomorphism, and either side is the right hand side of
\eqref{r:eq:tensoromega} by K\"unneth.

This map factors through the left hand side. In detail let
$A_!=R\pi_!A$ and $A_*=R\pi_*A$ on $\PP^1$. The first has
zero stalk at zero by base change. The second has zero
costalk at infinity by duality. Hence by adjunction the map
$A_!\to A_*$ is recovered uniquely from its restriction to
$\Gm$. There it factors by the open inclusion in the
projective family through
$\mathscr F\otimes\mathscr L_\lambda$. Extend this middle
term by $!$ at zero and derived $*$ at infinity. The first
map of the factorization extends by the zero stalk property
and adjunction at infinity, the second by the zero costalk
property and adjunction at zero. This proves the claimed
factorization, with the stated mixed Hodge structures.

Finally both groups have dimension $\prod_{\ell=1}^n d_{i_\ell}$.
For the right hand side this follows from Euler characteristics
on the individual punctured lines and concentration in degree
zero after the shifts. For the left hand side the contribution
from the projective boundary vanishes under $\Omega_\lambda$,
by its relative stratification and the Kummer calculation.
The Euler characteristic is therefore computed on the open
product, where compactly supported Euler characteristic is
multiplicative. In using this identity one can replace
$\chi(\A^1,j_{0!}H)$ by $\chi_c(\Gm,H)$ for a constructible
complex $H$ since the local cohomology term of a punctured
disc has Euler characteristic zero. The same calculation gives
the individual dimensions $d_i$ and suspension dimension one.
The factorization of an isomorphism through a space of the same
dimension proves \eqref{r:eq:tensoromega}. Every step is natural
under simultaneous permutations of factors, including the
usual sign from exchanging degree-one cohomology factors.

\section{The determinant formula with arbitrary ramification at zero and infinity}
\label{r:sec:ends}

The product construction admits ramification over zero and infinity.
One must compare the two lists of inertia eigenvalues \emph{before}
deleting the eigenvalue one. A common eigenvalue disappears by a
geometric operation on residues. An unpaired eigenvalue costs a
rank-one factor with one finite nonzero singularity.

Let $V$ be a finite local system on an open subset of $\PP^1$.
Let $T_b$ be positive local monodromy at $b$. Use additive
notation in $\Q/\Z$ for exponents and put
\[
  I(V)=\{\text{nonzero inertia exponents over }\Gm\},\qquad
  d=|I(V)|,\qquad
  C(V)=\prod_{b\in\Gm} b^{\rk(T_b-1)} .
\]
Let $A_0,A_\infty$ be the lists of exponents of $T_0,T_\infty^{-1}$
respectively. Cancel the multiset intersection and pair the remaining
entries in any order, writing them as
$(\rho_j,\sigma_j)_{j=1}^s$. Define
\[
  H_j=[x]^{\rho_j}[x-1]^{\sigma_j-\rho_j},\qquad
  I^+=I(V)\sqcup\{\rho_j-\sigma_j:1\le j\le s\}.
\]
Thus $H_j$ has end lists $(\rho_j),(\sigma_j)$ and one nontrivial
interior exponent. The sum of $I^+$ is zero.

For a word of finite coefficients use the product construction of
Section~\ref{r:sec:multjet} on the corresponding finite Galois covers
with one suspension $(1-w^N)^\epsilon$ carrying a nontrivial character.
Write $L$ for the non-Kummer part in middle degree. A Kummer
constituent of an individual coefficient may be dropped before taking
its determinant since it has no thimble. We use $L_{\det V}(t)$ for
the $d$ factors of $V$ with geometric permutation invariants, and
$L_{H_1,\ldots,H_s}(t)$ for one factor of each $H_j$. We may take the
product of the two systems below with any common list of further
factors, keeping a single suspension. Singular values in the
statements refer to the product presentations, before projection.

\begin{thm}\label{r:thm:endformula}
For all common regular parameters one has an isomorphism by algebraic
correspondences
\begin{equation}\label{r:eq:endformula}
       L_{\det V}(t)\simeq
       L_{H_1,\ldots,H_s}(t/C(V))\otimes\mathcal J(I^+)(s).
\end{equation}
It holds also in the presence of the common list of further factors, without
changing the constant line or the shift of $t$. All comparisons are
relative on the common regular locus, modulo homological equivalence.
If $A_0=A_\infty$, the right hand side without other factors is the
degree-zero suspension line tensored with $\mathcal J(I(V))$.
\end{thm}

The formula removes a determinant of local thimbles from a product
even when the cover ramifies at both zero and infinity. The finite
monodromy group and the multiplicities at other singularities
are arbitrary.

\subsection{The boundary with arbitrary orders}
\label{r:subsec:end-boundary}

We extend the argument of Appendix~\ref{r:subsec:mult-boundary}
to arbitrary orders at zero and infinity. For an individual coefficient keep only
the non-Kummer constituents. Realize these on a finite cover of the
line. After an arbitrary Kummer twist the degree-zero cohomology
of the open curve in this coefficient vanishes, by the absence of
a trivial constituent of the twist. For the suspension the same
conclusion follows from the interior monodromy at one. Thus the
global invariant cycle argument applies without change.

In a boundary chart the specified coordinates now have signed
orders $l_1,\ldots,l_b$, with both signs present to meet the fibre
over $\Gm$. Take local uniformizers and absorb the units from these
coordinates in an \'etale chart. In the toroidal graph a stratum
over $\Gm$ corresponds to a cone in the kernel of this linear
form. The character on the quotient torus has divisibility
$g=\gcd(l_1,\ldots,l_b)$, since the lattice of the span of the cone
is saturated and the functional already vanishes there. In suitable
coordinates the equation over the open stratum reads
\[
              v^g=t\,c\prod_{\ell\ {\rm free}} p_\ell(x_\ell)^{-1}
                  \quad(c\ne0)
\]
times a split torus. Here we include the suspension among the
functions $p_\ell$ if present. The same description follows by
trivializing the normal lines at the specified points. Their leading
coefficients are constants, and the remaining unit is the product
of the free functions. This proves smoothness on the boundary and
shows that its strata, after a power base change, are dominated
by products of fixed open curves and tori. More explicitly take
a $g$-th root on each free curve and of $t$, and allow all choices
of a constant root. The resulting map onto the stratum is a finite
\'etale surjection, permitting disconnected sources.

Consequently the boundary images are Kummer, generated after base
change by graph correspondences from products of curves. For the
lowest homology weight use finite pullback and trace on the stratum
before taking closures of the graphs. The polarization argument
for the algebraic projector and the proof by transported boundaries
of local thimbles now apply verbatim. The projector descends by
averaging, as the orthogonal projection is canonical. These arguments
apply to the direct sums of coefficient spaces used below.
If an intermediate expression contains a Kummer constituent in
one variable, that constituent has no finite nonzero thimble.
By isolated vanishing cycles, its entire word has only Kummer
projective monodromy and contributes zero to $L$. In expanding a
direct sum one discards every such word, without shortening an
individual word by deleting a spectator.

\subsection{Residues on a connected graph}

Consider a list of maps $p_v:D_v\to\PP^1$ from smooth projective
connected curves with a finite character $\chi_v$ on each source.
Use one vertex for each map. A point above zero or infinity will be
called an end. Suppose we can join all ends in pairs to make a
connected graph, with loops allowed, subject to the following rule.
Each edge joins a zero to a pole of the same order $e$ and the
two local characters are inverse. Let $I'$ be the list of nonzero
source exponents at the remaining marks, over $\Gm$. Its sum is
zero by the rule at the ends. For the direct sum $W$ of the induced
systems one then has equal end lists, since an end of order $e$
with local scalar $\lambda$ contributes all $e$-th roots of
$\lambda$ to positive inertia.

\begin{lem}\label{r:lem:endgraph}
For such a graph the central product construction inserts or deletes
the full exterior blocks of $W$, with multiplier $C(W)$ on the
parameter and constant cohomology line $\mathcal J(I(W))$.
\end{lem}
\begin{proof}
Write $b$ for the number of edges, $v_0$ for the number of vertices,
$g=\sum g(D_v)$ and $p=|I'|$. Use differentials $\omega_v$ with
at most simple poles at the ends and the marks. Their zero divisors
as sections of the logarithmic canonical bundles have total length
\[
                        d(W)=2g+2b-2v_0+p.
\]
An interior point of ramification index $e$ contributes
$e-1$ if unmarked and $e$ if marked to the defect of the direct
image. Prescribe residues $u_l,-u_l$ at the two ends of edge
$l$, in that order. At a mark put the residue $r_i$. The equations
at the vertices are
\[
       \sum_{\text{zeros at }v}u_l-
       \sum_{\text{poles at }v}u_l+
       \sum_{i\text{ at }v}r_i=0 .
\]
The only condition on the $r_i$ is $\sum r_i=0$. In fact the
incidence matrix has rank $v_0-1$, by elimination on a spanning
tree. At $r_i=0$ we have the solution $u_l=e_l$ and
$\omega_v=d\log p_v$. Fix one $u_l=e_l$ to remove the common
scale, which is possible since this particular kernel vector
has every coordinate nonzero. We retain the open with all
$u_l\ne0$. At given residues at the marks, the free parameters
are $g$ holomorphic coordinates and $b-v_0$ flow coordinates.
The residue exact sequence supplies the differentials.

Divide the product of values over the divisors by its value
for $d\log p_v$. Weil reciprocity applied to $p_v$
and $\omega_v/d\log p_v$ gives the quotient
\[
 \prod_{l=1}^b
        \left(\frac{u_l}{e_l}\right)^{e_l}
        \left(\frac{-u_l}{-e_l}\right)^{-e_l}=1 .
\]
The reference divisor is the interior ramification divisor plus
all the marks, hence the reference product is $C(W)$. Individual
vertices need not have constant products.

Before taking finite lifts we check that a general divisor is
reduced. Allow the common scale to vary. The space of tuples
generates the logarithmic canonical bundle on each vertex.
At an end use $d\log p_v$. At a mark vary the residues with
total sum zero. A single mark is impossible by the product
of the characters. Away from the ends and marks one can use
holomorphic differentials in positive genus. In genus zero
orient each edge from the zero to the pole. Every edge is
on a directed cycle, since the strictly positive integral
flow $(e_l)$ is a circulation. Take a simple cycle through
the vertex. Unit flow on it gives there a differential with
two simple poles and no zeros away from them, including for
a loop. Bertini on each curve proves the assertion. Fixing
the common scale and requiring the edge variables to be
nonzero preserve this dense open. With the convention of
empty divisors on degree-zero vertices this gives a locus
of free orderings, away from all end and mark hyperplanes.

The finite lifts use the \emph{joint} product character. On the full
affine spaces of sections the meridians of the end and mark
evaluation hyperplanes act by the corresponding local characters,
by the zero divisor calculation of Lemma~\ref{r:lem:centraljet}.
This assertion also follows by mapping the line of sections
to the symmetric product and recording the multiplicity with
which the universal zero divisor meets a marked point. If several
hyperplanes agree their characters multiply. Thus the product
character on the hyperplane complement is the product of Kummer
characters of the linear evaluations. These meridians
generate its first homology. Pull back this description to the
incidence of residues. The two characters on each edge cancel
on the same variable $u_l$. At the marks use $r_i=x_i^m$ for
a common multiple of all character orders. Each component
of this cover dominates the residue hyperplane. This follows
by finiteness and dimension, and includes the separate lines
for two marks. This gives a
trivialization even when the locus $\sum x_i^m=0$ has
nontrivial topology. Fix the character identification on the
hyperplane complement before this pullback. The product root is
then a fixed constant times a monomial in the $x_i$ and $u_l$,
since the total exponent of each $u_l$ is integral. Use the same
constant on every component, also for $p=2$. Retain the direction
$[x]\in F_{I',m}$ by the tautological line incidence of
Section~\ref{r:sec:universal}, with the unit convention for $p=0$.
Take finite transfer to the ordered covers and close. A vertex
of degree zero in the logarithmic linear system simply has empty
divisor. Its two residues are opposite, and its two finite
characters cancel on this one evaluation variable.

In a neighbourhood of the reference tuple the individual divisors determine the
sections up to scalar, since two sections with the same divisor
on a complete connected curve differ by a constant. This is
also a closed immersion of the projective linear system in the
symmetric power. Propagating the fixed edge residue along a tree
recovers all scales regularly. Thus no extra branch appears at
the reference tuple on closing the incidence. In the case
$p>0$ the projective direction over the vertex is retained,
exactly as in Lemma~\ref{r:lem:universalline}.

The final cyclic quotient of the product may be singular at a
multiple point. The following intermediate chart uses the ordered
cover.
At an unmarked point of index $e$ use the symmetric quotient
on $e-1$ coordinates. At a mark of index $e$ and character
order $a$, choose a parameter with
$\log(p_v/p_v(0))=w^e$. On a fixed choice of local sheets
write $w_j=z_j^a$. Use the intermediate chart
\[
  (z_1,\ldots,z_e)\longmapsto
  \big(\sigma_1(w),\ldots,\sigma_{e-1}(w),U\big),
  \qquad U=c\prod_j z_j,\qquad c^a=(-1)^e e .
\]
This is the quotient by permutations and by rotations of
product one. It is finite flat, by smoothness of both
spaces. The last term of the power sum is $-U^a$. Factoring
$w\omega_v/dw$ as the local monic polynomial times a unit
whose reference value is $e$, one obtains $U^a=r_i$ times
a unit with constant term one.

In the product of these smooth charts the ordered transfer
is therefore the flat pullback of a sum of translates of
a parametrization
\[
               U_i=\zeta_i x_i^{m/a_i}\cdot(\text{unit}),
                      \qquad \text{unit}(0)=1.
\]
To see this, compare the chosen trivialization with the
local one on the full complement of the evaluation
hyperplanes, before imposing the graph equations. Their
ratio after taking the local unit roots is locally constant
on a connected complement. This fixes the phases $\zeta_i$
simultaneously. The translates are by the kernel of
$\prod_i\mu_{a_i}\to\C^\times$, $(g_i)\mapsto
\prod_i\alpha_i(g_i)$, where $\alpha_i$ is the character
at the mark. On the chosen joint character all translates
have the same action. Other choices of unramified sheets
are obtained by finite induction, equivalently by testing
against a contragredient thimble on the chosen chart and
applying the projection formula. This computation agrees
on the free locus with finite transfer and hence on the
closures, by flatness of the intermediate maps. In particular
it uses no flat pullback from the final cyclic quotient.

At zero mark residues the tangent map from the $g+b-v_0$ free coordinates
is injective by recovery of the scales. It is isotropic for the
nondegenerate quadratic part on the $d(W)-p$ symmetric coordinates
other than the marked top coefficients by the product identity. Thus it is maximal isotropic.
Scale the quadratic and free coordinates by $\epsilon$, the
$x_i$ by $\epsilon^{2/m}$ and the $U_i$ by $\epsilon^{2/a_i}$,
keeping the projective direction fixed. The limit consists of
that maximal isotropic plane and the tautological Fermat
incidence followed by the power maps. On the compact outer
boundary of a truncated source the limit avoids the origin,
by injectivity on free variables and finiteness of the power
maps. Excision therefore gives the same local test as on the
limit. By Lemma~\ref{r:lem:conetest} and the incidence argument
of Lemma~\ref{r:lem:universalline} one caps the relative class
with the selected Fermat cohomology. The power maps are
finite quotients on the Milnor fibres with kernel acting
trivially in the chosen character. The local index is
nonzero by trace and the join calculation. For $p=0$ only
the quadratic test is needed. This supplies
the exterior line with coefficient
\[
                     \mathcal J(I')\bigl(-(g+b-v_0)\bigr).
\]
To identify it, take the determinant of parabolic cohomology
of $W$ on the complete line. By finite direct image it is the
product of the curve determinants of the $\chi_v$. Apply
Theorem~\ref{r:thm:mellin} on both sides. All nontrivial end
exponents on both sides occur in inverse pairs, whose Fermat
lines are Tate by the join formula. The two remaining lists
are $I(W)$ and $I'$. Correcting the weights to $d(W)$ gives
the stated isomorphism by algebraic correspondences. To describe the insertion correspondence, write $P$ for the
product of the factors in the block and $S$ for the product of the
spectator factors, including the suspension when present. Put
$C=C(W)$. Take the central incidence over $P=C$ and the graph of
the identity on $S=t/C$, with its character projectors. Their
product maps to $PS=t$ and gives a correspondence after closure
on the projective carriers. Lemma~\ref{r:lem:cap-product} identifies the induced map on
local vanishing cycles with the block cap tensored with the
identity on the remaining factors. It gives the dual map for
the transposed incidence. When
several centres have the same product, the top exterior
projection still requires the full multiplicity in each block
at each centre. Both maps respect the summands in the local
relative group. The span of their transports is the non-Kummer
part by the spanning argument in Section~\ref{r:sec:multjet}.
Dividing the reverse map by the nonzero local index gives
inverse maps on that part, as in Theorem~\ref{r:thm:multword}.
\end{proof}

\subsection{Balancing the end characters}

Put $W^\star(x)=W^\vee(1/x)$ for a coefficient $W$.
This exchanges its end lists, negates its interior exponents
and inverts its central value. In particular
$W\oplus W^\star$ always has equal end lists.

\begin{lem}\label{r:lem:endaux}
If $B$ has equal end lists and is presented as a direct sum
of systems induced by characters, one can add a finite
coefficient $R$ such that both $B\oplus R$ and $R$ have
presentations as in Lemma~\ref{r:lem:endgraph}.
\end{lem}
\begin{proof}
For each source end of a block of $B$ attach one copy of
the rational line. If the end is a zero of order $e$, use
$1-z^e$ on the new line, and for a pole use its reciprocal.
Join the original end to the end at $z=\infty$ of the new
line. Give the new line the pullback of a Kummer character
on the target whose local character at the joined end
is the prescribed inverse. This requires only taking an
$e$-th root. Each new line has $e$ simple ends still free.

The free simple zeros can be matched with the free simple
poles so that the graph obtained is connected. Every
original vertex together with its attached lines supplies
the same positive number of zeros and poles. First connect
the vertices in cyclic order, then pair those left. On each
matching edge interpose two further lines mapping identically
to the base. At each outer end of this path of three edges
choose the required inverse character. At the middle edge put
trivial characters, using one interior mark on each interposed
line if necessary to make its character product one. This
gives the connected graph for $B\oplus R$, where $R$ consists
of all the attached and interposed lines.

To see the second graph, decompose each cyclic map in $R$
by its deck characters. This gives $e$ rank-one systems on
the base with the same exponent at their simple end and the
full list of $e$ roots at the other. The projections are
finite group averages. The two end lists of $R$ agree by
subtraction. Regard each rank-one system now as a directed
arrow between its two end exponents, taking the inverse
convention at infinity. At every exponent the numbers of
incoming and outgoing arrows agree. Every arrow from the
cyclic decomposition is incident to a vertex joined to the
trivial exponent by an interposed arrow. Thus this directed
graph is connected on the vertices in use. An Euler circuit
pairs the simple ends in a single cycle and proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:thm:endformula}]
First suppose the end lists of $V$ agree. By Brauer induction
write $V\oplus Q=P'$ with $P'$ and $Q$ sums of induced
characters. Use
\[
           B=P'\oplus Q^\star\simeq V\oplus Q\oplus Q^\star .
\]
This choice of the inverse map in the dual block ensures equality
of the end lists of $B$. The required coefficient identifications
are finite correspondences after passage to the common Galois
cover.

Apply Lemma~\ref{r:lem:endgraph} to $B\oplus R$ and $R$ of
Lemma~\ref{r:lem:endaux}. For clarity, for a direct sum of
coefficients the top exterior projection is identified with the
product of the top projections in separate blocks. This is obtained
by assigning the indicated numbers of variables and then summing
over shuffles. The inverse uses projection to the given ordering
with the multinomial normalization. These are geometric operations
on the covers. Their identities hold on all the local relative
groups, hence on the projective $L$ by transport.

Insert the auxiliary block $R$ in the word with determinant $B$,
then delete $B\oplus R$. The parameter multipliers on $R$ cancel.
The same is true of its constant line, since
\[
  \mathcal J(I(B\oplus R))
      \simeq\mathcal J(I(B))\otimes\mathcal J(I(R)).
\]
A line can be cancelled by tensoring with its dual and using the
algebraic inverse pairing. In this calculation one uses the join
on complete lists of sum zero. Finally the factors of $Q,Q^\star$
are removed by pairing identical points on their curves with
inverse functions. On exterior lines this is the determinant of
the perfect thimble pairing. Its scalar can be normalized and its
constant factor is $K(-d(Q))$, also given by the paired exponents
in $I(Q)\sqcup I(Q^\star)$. This proves the balanced case.

In general let $W=\bigoplus_j H_j$. Apply the balanced case to
$V\oplus W^\star$. Its list is $I^+$ and its central value is
$C(V)$ since every $H_j$ is singular inside $\Gm$ only at one.
Insert the coevaluation for the $s$ lines $H_j,H_j^\star$,
provided by their diagonals. Remove $V\oplus W^\star$ by the
balanced comparison. The unpaired $H_j$ remain. The coevaluation
accounts for the twist $(s)$ in \eqref{r:eq:endformula}.
Equivalently the two sides have weights $d$ and $s+d+s-2s$,
respectively, apart from the common word. Reversing the operations
gives the inverse on local thimbles, after normalizing a nonzero
constant. The transported images prove the inverse identities on
the projective summands. Over a regular parameter where an
intermediate presentation acquires a singularity use the closures
of the composed correspondences on the two smooth families.
Their maps are flat on the common regular base, so the inverse
identities persist.
\end{proof}

\begin{lem}\label{r:lem:cap-product}
Let $p:B\to\C$ and $q:S\to\C$ be germs on smooth complex
spaces, with isolated critical points $b$ and $s$ over zero.
Let $F$ be smooth and projective. Consider a cycle $\Gamma$ of
codimension $c$ on $F\times B$ supported over $p=0$. On a
regular fibre of $p+q$, use the correspondence from
$F\times q^{-1}(\tau)$ defined by $\Gamma\times q^{-1}(\tau)$.
On local vanishing cycles at $(b,s)$ its map is the map of
$\Gamma$ on the local vanishing cycles of $p$, tensored with the
identity on the local vanishing cycles of $q$. The assertion
includes the reduced degree-zero vanishing cohomology. The
transpose acts by the dual maps for the local pairings.
\end{lem}
\begin{proof}
We use the underlying constructible complexes and write
$\Phi_f=\phi_f[-1]$. It suffices to do the calculation for
one irreducible component with its multiplicity. For its
closed inclusion $i:\Gamma\hookrightarrow F\times B$ the
fundamental class gives the morphism
\[
        u_\Gamma:i_*\Q_\Gamma\longrightarrow
                        \Q_{F\times B}[2c].
\]
For singular $\Gamma$ this is obtained by mapping the constant
sheaf to the shifted dualizing complex by its fundamental
class and then using the closed-inclusion trace. Compose with
restriction to $\Gamma$ and trace along $F$ to obtain the usual
cycle action on cohomology. For the function pulled back from
$p$, the source is supported over zero. Its nearby cycles
vanish, so $\Phi_p(i_*\Q_\Gamma)=i_*\Q_\Gamma$. Consequently
$\Phi_p(u_\Gamma)$ is the supported cycle map to
$\Q_F\boxtimes\Phi_p(\Q_B)[2c]$. At $F\times\{b\}$, after
restriction and trace in the $F$ variable, this is the local
block map. In the description by the relative cohomology of
$(B,B\cap p^{-1}(\delta))$ it is the cap with the class with
supports of $\Gamma$. The degree shift of $\Phi_p$
identifies it with the cone of restriction to the nearby
fibre shifted by $-1$. The morphism on relative cohomology
comes from the same supported cycle class. Thus the local
thimble intersection number evaluates this morphism.

The cycle for the product with the remaining factors is represented
on $F\times B\times S$ by $u_\Gamma\boxtimes 1_{\Q_S}$.
Its restriction to a regular fibre $p+q=\tau$ is the stated
cycle class, by restriction of fundamental classes along the
regular value of $q$. The natural Thom--Sebastiani
isomorphism for constructible complexes
\cite[Theorem~4.30]{MaximSchuermann} takes
$\Phi_{p+q}(u_\Gamma\boxtimes 1_{\Q_S})$ over
$F\times\{b\}\times\{s\}$ to
\[
        \Phi_p(u_\Gamma)\boxtimes 1_{\Phi_q(\Q_S)}.
\]
Restriction to the cycle and the proper trace along $F$ are
compatible with this product calculation. This proves the
claimed identity, with the usual shifts of both local
factors. The use of $\Phi_q$ also gives the reduced
cohomology when $q$ is a one-variable germ. Verdier duality
commutes with shifted vanishing cycles
\cite[Theorem~4.21]{MaximSchuermann}. Applying it to the
supported cycle morphism gives the transpose assertion, or
equivalently the duality of thimbles on opposite rays.
\end{proof}

\subsection{The comparison without a suspension}

Write $\widetilde L$ for the non-Kummer part of a product
without the factor $(1-w^N)^\epsilon$. A product of $k>0$
factors has fibre dimension $k-1$, and $\widetilde L$ is taken
in this cohomological degree.

\begin{prop}\label{r:prop:endformula-nosusp}
Use the notation of Theorem~\ref{r:thm:endformula}. Suppose
there are $l$ further common factors, with the Kummer
constituents of each coefficient deleted, and that $d+l>0$
and $s+l>0$. Over the common regular locus there are relative
algebraic correspondences giving inverse isomorphisms
modulo homological equivalence
\begin{equation}\label{r:eq:endformula-nosusp}
 \widetilde L_{\det V}(t)\simeq
 \widetilde L_{H_1,\ldots,H_s}\bigl(t/C(V)\bigr)
                      \otimes\mathcal J(I^+)(s).
\end{equation}
The common factors are implicit on both sides of this formula.
\end{prop}

\begin{proof}
Use the finite covers of the coefficient curves and retain all
points over $\Gm$, including the points above the finite nonzero
branch values. The open total space of a word is their product and
the map is the product of the factor maps. After $t=u^m$ its cohomology
is the direct sum, over the characters of $\mu_m$, of the cohomology
of this product with the pullback of a Kummer character. The latter
is an exterior product of the pullbacks to the individual curves.
In each factor the prescribed coefficient has zero $H^0$ after every
such twist. In fact a degree-zero class in that coefficient would
give a trivial constituent of the twisted coefficient, or equivalently
a Kummer constituent of the original coefficient. K\"unneth therefore
gives zero in degrees $j<k$ on the projected open total space.

Use the toroidal compactification of Appendix~\ref{r:subsec:end-boundary}.
There is a positive and a negative order in each boundary chart
that meets a fibre over $\Gm$. The orbit equation there is
$v^g=t c\prod_i p_i(x_i)^{-1}$ in a torus coordinate transverse to
the boundary strata, where $g>0$ is the greatest common divisor
of the specified orders. Thus the boundary strata are smooth over
the base. After taking a $g$-th root on the base and on each free
curve they are dominated by products of fixed curves and tori.
Their images in the projective cohomology are Kummer, and the graph
closures, trace and source degree projectors in the boundary
argument give algebraic correspondences onto these images.
Conversely the global invariant cycle theorem after a power base
change makes each Kummer class the restriction of a class on a
smooth projective compactification of the total space. The
vanishing just proved forces its restriction to the open fibre to
be zero in degrees $j\leq k-1$. There are only isolated hypersurface
singularities in the interior, so outside middle degree the local
systems extend across the finite nonzero critical values and are
Kummer by semisimplicity and quasi-unipotence. In upper degrees
use hard Lefschetz. The graph and polarization argument in
Appendix~\ref{r:subsec:mult-boundary} therefore gives the algebraic
projector, now in degree $k-1$.

The transported local vanishing cycles span its image. Their
span is orthogonal to the boundary classes, and the quotient by
their span has trivial local monodromy about every finite nonzero
critical value. The latter assertion follows from the vanishing
cycle exact sequence in disjoint Milnor balls, which puts the image
of $T-1$ in the span of their boundary cycles. A semisimple quotient
with this property extends to $\Gm$ and is Kummer again. For a
one-factor word the Milnor fibre is a finite set and the relevant
group is reduced $H_0$. Its inclusion into the regular projective
fibre sends each reduced class to the corresponding difference of
points. The same argument applies in degree zero.

For the local compatibility, write $P$ for the block product,
$C$ for its central value, $S$ for the product of the remaining
factors, and $S_0$ for the chosen critical value of that product. Near
a critical tuple use $p=\log(P/C)$, $q=\log(S/S_0)$ and
$\tau=\log(t/(CS_0))$. The equation is $p+q=\tau$. The
correspondence on the two projective carriers is obtained by
closing the product of the central incidence with the graph
of the identity on the fibre of the remaining factors. Its restriction to
each of these Milnor neighbourhoods is precisely the cycle
of Lemma~\ref{r:lem:cap-product}. Finite trace and the
character projectors commute with this calculation. The
local map is the block cap tensored with the identity even
if the Milnor cycle of the remaining factors is of degree zero. Different
critical tuples over the same base value are treated in their
separate neighbourhoods.

The top exterior projection of the block takes the full
multiplicity at each of its centres. On the resulting
one-dimensional local factor the cap is nonzero by
Lemma~\ref{r:lem:endgraph}. Apply the same calculation to the
transpose with the dual character and the opposite thimbles.
The two nonzero maps on the block factors compose to a
nonzero scalar, independent of the remaining factors. Normalize by
that scalar. Proper projections commute with nearby and
vanishing cycles, including the variation maps. Hence the
composites act as the identity on the images of the local
vanishing cycles. Those images and their transports span
the projective non-Kummer parts, so the identities hold
there. The argument for evaluation and coevaluation along
a factor and its inverse is the same, using their diagonal
incidence. The interchange sign comes from permuting the
shifted vanishing cycles before projection.

The product comparison requires a factor beside the block being
inserted or deleted. In the balanced construction retain the
common factors while inserting
$R$, deleting $B\oplus R$, and contracting $Q,Q^\star$. An
auxiliary coefficient with no defects has no factors and requires
no operation. If $s>0$, start by inserting the $H_j,H_j^\star$
pairs while retaining all the original factors. During the balanced
deletion of $V\oplus W^\star$ keep the $H_j$ and the further
common factors unchanged. If $s=0$, the further common word
is nonempty by hypothesis. This accounts for each deletion and
insertion in the proof of Theorem~\ref{r:thm:endformula} without
ever using an empty projective product fibre. The finite root and
central choices are independent of $t$. The correspondences
descend and extend to common regular parameters as in that proof.
The two middle degrees decrease by one relative to the suspended
comparison, so its Tate shift is unchanged.
\end{proof}

\begin{ex}
The non-Kummer part can vanish after adding a suspension. Take one
factor with coefficient $[x]^\delta[x-1]^{-\delta}$ and the
positive suspension with exponent $\delta\ne0$. At product $t$
the coefficient in the value coordinate $u$ of the suspension
is $[u-1]^\delta[t-u]^{-\delta}$ up to a constant character.
It has just two nontrivial punctures and zero parabolic
cohomology. In Section~\ref{r:sec:hgconverse} we apply
\eqref{r:eq:endformula-nosusp}, where for $s>0$ the
hypergeometric character cohomology has rank $s$.
\end{ex}
\section*{AI use disclosure}

The core mathematical constructions in this article were developed with
GPT~6.3~Astra and GPT~6.2~sol, which also assisted with drafting and editing
the manuscript.


\begin{thebibliography}{99}
\bibitem{ABLP} H. Awada, M. Bolognesi, R. Laterveer and C. Pedrini,
\emph{K3 surfaces and cubic fourfolds with Abelian motive}, Ann. Mat. Pura Appl. (4)
205 (2026), no.~5, 2857--2878.
\href{https://doi.org/10.1007/s10231-026-01689-x}{DOI}.
\bibitem{AG} A. Abdelraouf and G. Gugiatti,
\emph{Geometric realisation of hypergeometric local systems}, preprint (2026).
\href{https://arxiv.org/abs/2602.14204}{arXiv:2602.14204}.
\bibitem{AndreFinite} Y. Andr\'e, \emph{Motifs de dimension finie (d'apr\`es S.-I. Kimura, P. O'Sullivan, \ldots)}, S\'eminaire Bourbaki, Exp. 929, Ast\'erisque 299 (2005), 115--145.
\href{https://www.numdam.org/book-part/SB_2003-2004__46__115_0/}{Article}.
\bibitem{Arapura} D. Arapura, \emph{Hodge cycles on some moduli spaces}, \href{https://arxiv.org/abs/math/0102070}{arXiv:math/0102070v5}.
\bibitem{BCM} F. Beukers, H. Cohen and A. Mellit,
\emph{Finite hypergeometric functions}, Pure Appl. Math. Q.
11 (2015), no.~4, 559--589.
\href{https://doi.org/10.4310/PAMQ.2015.v11.n4.a2}{DOI}.
\bibitem{BH} F. Beukers and G. Heckman, Monodromy for the hypergeometric
function $ {}_n F_{n-1}$, Invent. Math. 95 (1989), 325--354.
\bibitem{BiniDelsarte} G. Bini, \emph{Quotients of hypersurfaces in weighted projective space}, Adv. Geom. 11 (2011), no.~4, 653--667. \href{https://doi.org/10.1515/ADVGEOM.2011.029}{DOI}.
\bibitem{BiniGeemenKelly} G. Bini, B. van Geemen and T. L. Kelly, \emph{Mirror quintics, discrete symmetries and Shioda maps}, J. Algebraic Geom. 21 (2012), no.~2, 401--412. \href{https://doi.org/10.1090/S1056-3911-2011-00544-4}{DOI}.
\bibitem{BLP} G. Bini, R. Laterveer and G. Pacienza, Voisin's
conjecture for zero-cycles on Calabi--Yau varieties and their
mirrors, Adv. Geom. 20 (2020), 91--108,
\href{https://arxiv.org/abs/1706.00472}{arXiv:1706.00472}.
\bibitem{BM} E. Bierstone and P. D. Milman,
\emph{Functoriality in resolution of singularities}, Publ. Res. Inst. Math. Sci.
44 (2008), no.~2, 609--639.
\href{https://doi.org/10.2977/PRIMS/1210167338}{DOI}.
\bibitem{BolognesiLaterveer} M. Bolognesi and R. Laterveer, \emph{A 9-dimensional family of K3 surfaces with finite-dimensional motive}, Rend. Circ. Mat. Palermo (2) 73 (2024), 2313--2331. \href{https://doi.org/10.1007/s12215-024-01036-0}{DOI}.
\bibitem{Bondarko} M. V. Bondarko, Weight structures vs.\
$t$-structures: weight filtrations, spectral sequences, and
complexes (for motives and in general),
\href{https://arxiv.org/abs/0704.4003}{arXiv:0704.4003} (2007).
\bibitem{Buskin} N. Buskin,
\emph{Every rational Hodge isometry between two K3 surfaces is algebraic},
J. Reine Angew. Math. 755 (2019), 127--150.
\href{https://doi.org/10.1515/crelle-2017-0027}{DOI}.
\bibitem{CD} D.-C. Cisinski and F. D\'eglise, Triangulated
categories of mixed motives, Springer Monographs in Mathematics,
Springer, 2019.
\bibitem{CDK} E. Cattani, P. Deligne and A. Kaplan, \emph{On the locus of Hodge classes},
J. Amer. Math. Soc. 8 (1995), no.~2, 483--506.
\href{https://doi.org/10.1090/S0894-0347-1995-1273413-2}{DOI}.
\bibitem{Chatz} A. Chatzistamatiou, First coniveau notch of the
Dwork family and its mirror, Math. Res. Lett. 16 (2009), 563--575,
\href{https://arxiv.org/abs/0804.2472}{arXiv:0804.2472}.
\bibitem{Clausen} T. Clausen,
\emph{Ueber die F\"alle, wenn die Reihe von der Form $y=1+\cdots$
ein Quadrat von der Form $z=1+\cdots$ hat},
J. Reine Angew. Math. 3 (1828), 89--91.
\href{https://doi.org/10.1515/crll.1828.3.89}{DOI}.
\bibitem{COGP} P. Candelas, X. C. de la Ossa, P. S. Green, and L. Parkes, \emph{A pair of Calabi--Yau manifolds as an exactly soluble superconformal theory}, Nucl. Phys. B \textbf{359} (1991), 21--74. \href{https://doi.org/10.1016/0550-3213(91)90292-6}{DOI}.
\bibitem{CORV} P. Candelas, X. de la Ossa, and F. Rodriguez-Villegas,
\emph{Calabi--Yau manifolds over finite fields, II}, in Calabi--Yau Varieties and Mirror Symmetry, Fields Inst. Commun. 38, AMS, Providence, RI, 2003, 121--157.
\href{https://arxiv.org/abs/hep-th/0402133}{arXiv:hep-th/0402133}.
\bibitem{DR} M. Dettweiler and S. Reiter,
\emph{Rigid local systems and motives of type $G_2$},
with an appendix by M. Dettweiler and N. M. Katz,
Compos. Math. 146 (2010), no.~4, 929--963.
\href{https://doi.org/10.1112/S0010437X10004641}{DOI}.
\bibitem{DeligneK3} P. Deligne, \emph{La conjecture de Weil pour les surfaces K3}, Invent. Math. 15 (1972), 206--226. \href{https://doi.org/10.1007/BF01404126}{DOI}.
\bibitem{DiazFano} H. D\'iaz, \emph{The motive of the Fano surface of lines}, C. R. Math. Acad. Sci. Paris 354 (2016), no.~9, 925--930. \href{https://doi.org/10.1016/j.crma.2016.07.003}{DOI}.
\bibitem{DoranAlternate} C. F. Doran, T. L. Kelly, A. Salerno, S. Sperber, J. Voight and U. Whitcher, \emph{Zeta functions of alternate mirror Calabi--Yau families}, Israel J. Math. 228 (2018), no.~2, 665--705. \href{https://doi.org/10.1007/s11856-018-1783-0}{DOI}.
\bibitem{DworkDeformation} B. Dwork, \emph{A deformation theory for the zeta function of a hypersurface}, Proc. Internat. Congr. Mathematicians (Stockholm, 1962), Institut Mittag-Leffler, Djursholm, 1963, 247--259.
\href{https://www.mathunion.org/icm/proceedings}{IMU proceedings archive}.
\bibitem{Fedorov} R. Fedorov,
\emph{Variations of Hodge structures for hypergeometric differential operators and parabolic Higgs bundles},
Int. Math. Res. Not. IMRN 2018, no.~18, 5583--5608.
\href{https://doi.org/10.1093/imrn/rnx044}{DOI}.
\bibitem{Fulton} W. Fulton, Intersection Theory, second edition,
Ergebnisse der Mathematik 2, Springer, 1998.
\bibitem{GiventalMirror} A. B. Givental, \emph{Equivariant Gromov--Witten invariants}, Int. Math. Res. Not. 1996 (1996), no.~13, 613--663.
\href{https://doi.org/10.1155/S1073792896000414}{DOI}.
\bibitem{GoutetQuintic} P. Goutet, \emph{On the zeta function of a family of quintics}, J. Number Theory 130 (2010), no.~3, 478--492.
\href{https://doi.org/10.1016/j.jnt.2009.11.001}{DOI}.
\bibitem{GreenePlesser} B. R. Greene and M. R. Plesser, \emph{Duality in Calabi--Yau moduli space}, Nucl. Phys. B 338 (1990), no.~1, 15--37.
\href{https://doi.org/10.1016/0550-3213(90)90622-K}{DOI}.
\bibitem{KadirYui} S. Kadir and N. Yui, \emph{Motives and mirror symmetry for Calabi--Yau orbifolds}, in Modular Forms and String Duality, Fields Inst. Commun. 54, AMS, Providence, RI, 2008, 3--46.
\href{https://arxiv.org/abs/math/0606707}{arXiv:math/0606707}.
\bibitem{Katz} N. M. Katz, Another look at the Dwork family,
in Algebra, Arithmetic, and Geometry, Vol.~II, Progr. Math.
270, Birkh\"auser, 2009, 89--126,
\href{https://web.math.princeton.edu/~nmk/dworkfam64.pdf}{author's version}.
\bibitem{KatzClausen} N. M. Katz,
\emph{From Clausen to Carlitz: Low-dimensional spin groups and identities among character sums},
Mosc. Math. J. 9 (2009), no.~1, 57--89.
\href{https://doi.org/10.17323/1609-4514-2009-9-1-57-89}{DOI}.
\bibitem{Kimura} S.-I. Kimura, Chow groups are finite dimensional,
in some sense, Math. Ann. 331 (2005), no.~1, 173--201. \href{https://doi.org/10.1007/s00208-004-0577-3}{DOI}.
\bibitem{KloostermanDelsarte} R. Kloosterman, \emph{Zeta functions of monomial deformations of Delsarte hypersurfaces}, SIGMA Symmetry Integrability Geom. Methods Appl. 13 (2017), 087, 22 pp. \href{https://doi.org/10.3842/SIGMA.2017.087}{DOI}.
\bibitem{KY} M. Kamgarpour and L. Yi,
\emph{Geometric Langlands for hypergeometric sheaves},
Trans. Amer. Math. Soc. 374 (2021), no.~12, 8435--8481.
\href{https://doi.org/10.1090/tran/8509}{DOI}.
\bibitem{Laterveer} R. Laterveer,
\emph{Questions on the Chow ring of complete intersections},
J. Math. Soc. Japan 78 (2026), no.~4, 1363--1377.
\href{https://doi.org/10.2969/jmsj/94569456}{DOI}.
\bibitem{MaximSchuermann} L. G. Maxim and J. Sch\"urmann,
\emph{Constructible sheaf complexes in complex geometry and applications},
in Handbook of Geometry and Topology of Singularities III, Springer,
2022, 679--791. \href{https://doi.org/10.1007/978-3-030-95760-5_10}{DOI}.
\bibitem{MirkovicVilonen} I. Mirkovi\'c and K. Vilonen, \emph{Geometric Langlands duality and representations of algebraic groups over commutative rings}, Ann. of Math. (2) 166 (2007), no.~1, 95--143. \href{https://doi.org/10.4007/annals.2007.166.95}{DOI}.
\bibitem{MirrorPrinciple} B. H. Lian, K. Liu, and S.-T. Yau, \emph{Mirror principle I}, Asian J. Math. 1 (1997), no.~4, 729--763.
\href{https://doi.org/10.4310/AJM.1997.v1.n4.a5}{DOI}.
\bibitem{MMRV} M. Miranda, H. Movasati, L. Rufino and R. Villaflor,
\emph{Lengths of Hodge characters in Fermat varieties}, preprint (2026).
\href{https://arxiv.org/abs/2609.27301v2}{arXiv:2609.27301v2}.
\bibitem{OpenAICM} OpenAI, \emph{The rational Hodge conjecture for CM abelian varieties}, preprint, 6 October 2026. \href{https://github.com/openai/math/tree/main/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026}{Preprint}.
\bibitem{OpenAIGale} OpenAI,
\emph{Abelian covers, Gale correspondences, and the Hodge conjecture for powers},
preprint, 6 October 2026.
\href{https://github.com/openai/math/tree/main/preprints/Abelian-covers-Gale-correspondences-and-the-Hodge-conjecture-for-powers-October-6-2026}{Preprint}.
\bibitem{OY} N. Otsubo and T. Yamazaki,
\emph{Motivic Gauss and Jacobi sums},
Ann. Fac. Sci. Toulouse Math. (6) 35 (2026), no.~1, 95--135.
\href{https://doi.org/10.5802/afst.1842}{DOI}.
\bibitem{PedriniK3} C. Pedrini, \emph{On the finite dimensionality of a K3 surface}, Manuscripta Math. 138 (2012), 59--72.
\href{https://arxiv.org/abs/1106.1115}{arXiv:1106.1115}.
\bibitem{PinedaZero} S. Pineda Montoya, \emph{Zero-cycles, coniveau and torsion on quintic threefolds}, preprint, Hexagon 2612.03730v1 (2026). \href{https://hexagonmath.org/2612.03730v1}{Preprint}.
\bibitem{PZ} D. Patel and Y. Zhang,
\emph{Algebraicity of Hodge classes on some generalized Prym varieties},
J. Algebra 712 (2027), 101--122.
\href{https://doi.org/10.1016/j.jalgebra.2026.07.007}{DOI}.
\bibitem{RicharzScholbach} T. Richarz and J. Scholbach, \emph{The motivic Satake equivalence}, Math. Ann. 380 (2021), 1595--1653. \href{https://doi.org/10.1007/s00208-021-02176-9}{DOI}.
\bibitem{Roitman} A. A. Roitman, \emph{The torsion of the group of 0-cycles modulo rational equivalence}, Ann. of Math. \textbf{111} (1980), 553--569. \href{https://annals.math.princeton.edu/1980/111-3/p08}{Article}.
\bibitem{RRV} D. P. Roberts and F. Rodriguez Villegas,
\emph{Hypergeometric motives}, Notices Amer. Math. Soc.
69 (2022), no.~6, 914--929.
\href{https://doi.org/10.1090/noti2491}{DOI}.
\bibitem{SaitoMixed} M. Saito, \emph{Mixed Hodge modules},
Publ. Res. Inst. Math. Sci. 26 (1990), no.~2, 221--333.
\href{https://doi.org/10.2977/PRIMS/1195171082}{DOI}.
\bibitem{SaitoPure} M. Saito, \emph{Modules de Hodge polarisables},
Publ. Res. Inst. Math. Sci. 24 (1988), no.~6, 849--995.
\href{https://doi.org/10.2977/PRIMS/1195173930}{DOI}.
\bibitem{Schnell} C. Schnell,
\emph{An overview of Morihiko Saito's theory of mixed Hodge modules},
in Representation Theory, Automorphic Forms, and Complex Geometry:
A Tribute to Wilfried Schmid, S. D. Miller and S.-T. Yau (eds.),
International Press, 2020, 27--80.
\href{https://arxiv.org/abs/1405.3096}{arXiv:1405.3096}.
\bibitem{Schoen} C. Schoen,
\emph{Hodge classes on self-products of a variety with an automorphism},
Compos. Math. 65 (1988), no.~1, 3--32.
\href{https://www.numdam.org/item/CM_1988__65_1_3_0/}{Article}.
\bibitem{SebastianiThom} M. Sebastiani and R. Thom,
\emph{Un r\'esultat sur la monodromie}, Invent. Math. 13 (1971),
90--96. \href{https://doi.org/10.1007/BF01390095}{DOI}.
\bibitem{SK} T. Shioda and T. Katsura, On Fermat varieties,
Tohoku Math. J. (2) 31 (1979), 97--115.
\bibitem{Terasoma} T. Terasoma, Multiplication formula for
hypergeometric functions, in Algebraic cycles and related topics
(Kitasakado, 1994), World Scientific, 1995, 83--91.
\bibitem{vHS} P. van Hoften and J. Sempliner, \emph{The Hodge conjecture for CM abelian varieties}, Hexagon 2610.00259v2, 15 October 2026. \href{https://hexagonmath.org/2610.00259v2}{Preprint}.
\bibitem{Voevodsky} V. Voevodsky, Triangulated categories of motives
over a field, in Cycles, transfers, and motivic homology theories,
Ann. of Math. Stud. 143, Princeton University Press, 2000, 188--238.
\bibitem{Voisin} C. Voisin, Remarks on zero-cycles of self-products
of varieties, in Moduli of Vector Bundles, M. Maruyama (ed.),
Marcel Dekker, 1994.
\bibitem{VoisinGenHodge} C. Voisin, \emph{The generalized Hodge and Bloch conjectures are equivalent for general complete intersections},
Ann. Sci. \'Ec. Norm. Sup\'er. (4) 46 (2013), no.~3, 449--475.
\href{https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/genhodgebloch.pdf}{Author's version}.
\end{thebibliography}
\end{document}